\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=29mm,top=27mm,bottom=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\definecolor{ink}{HTML}{123952}
\definecolor{crossref}{HTML}{155B64}
\usepackage[colorlinks=true,urlcolor=crossref,linkcolor=ink,citecolor=crossref,
            bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Kottwitz-valued Weil cohomology, arithmetic approximation and monodromy},
            pdfauthor={Willy Nilsson},
            pdfsubject={A conditional comparison for Scholze's Conjecture 9.5 and local results}}
\makeatletter
\def\ps@manuscript{%
    \def\@oddhead{\small{Willy Nilsson}\hfil
      \textit{Kottwitz-valued Weil cohomology}\hfil\thepage}%
    \let\@evenhead\@oddhead
    \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\rr}{https://github.com/WillyNilsson/ResearchReplay/blob/fb33daab4bd0d0f50320ce165c5dcadb07ac56b1/gln-research/hodge}
\newcommand{\cc}{\rr/independent-cuts}
\newcommand{\pp}{\rr/primitive-positivity}
\newcommand{\ar}{https://github.com/openai/math/blob/a2bbc6fd79ca59f967fa6599169d1e688ca75185/preprints/The-arithmetic-tensor-curve-December-30-2026}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\spc}{\operatorname{sp}}

\newcommand{\wt}{\mathrm{wt}}

\newcommand{\unit}{\mathbf 1}
\newcommand{\kt}{\mathrm{Kt}_{\Q}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{inputbridge}{Arithmetic input proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\calB}{\mathcal B}
\newcommand{\calC}{\mathcal C}
\newcommand{\calA}{\mathcal A}
\newcommand{\calY}{\mathcal Y}
\newcommand{\calS}{\mathcal S}
\newcommand{\calP}{\mathcal P}
\newcommand{\calU}{\mathcal U}
\newcommand{\calK}{\mathcal K}
\newcommand{\calL}{\mathcal L}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\HH}{\underline{\Hom}}
\newcommand{\cok}{\operatorname{coker}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\PP}{\mathbf P}
\newcommand{\TT}{\mathbf T}
\newcommand{\Gm}{\mathbf G_m}
\newcommand{\Dcris}{D_{\mathrm{cris}}}
\newcommand{\Dst}{D_{\mathrm{st}}}

\newcommand{\C}{\mathbf C}
\newcommand{\A}{\mathbf A}
\newcommand{\ph}{\varphi}
\newcommand{\op}{\mathrm{op}}
\newcommand{\et}{\text{\upshape\'et}}

\newcommand{\rg}{\mathrm{rig}}
\newcommand{\Kbar}{\breve{\Q}_p}

\newcommand{\secname}[1]{\S\ref{#1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Kottwitz-valued Weil cohomology,\\[4pt]
arithmetic approximation and monodromy\par}
\vspace{11pt}
{\large Willy Nilsson\par}
\vspace{4pt}
{\small 4 January 2027\par}
\end{center}
\begin{abstract}
We reduce Scholze's Conjecture 9.5 on Kottwitz-valued Weil
cohomology over $\overline{\mathbf{F}}_p$ to simultaneous rational
structures on local invariants in characteristic zero and a
nondegenerate trace pairing at one auxiliary prime. We identify
statements in OpenAI's arithmetic tensor curve preprints that
would supply both hypotheses. A test on products of primitive
factors, calibrated by a known intersection number, recovers
the tensor comparisons even for varieties without a smooth lift.
We obtain the comparison at $p$ by specializing a diagram of
pairs into crystalline periods.

Independently, using K. Ito's uniform local constancy theorem,
we construct one number-field model of a finite diagram over a
$p$-adic field preserving the integral cohomological Galois actions
at all $\ell\ne p$, unfiltered periods at $p$ and prescribed finite
precision at $p$. We determine the sharp precision for recovering
the first digit of scaled monodromy after ramification.
Of two conditional routes to torsion weight--monodromy, the
arithmetic one assumes rational weight--monodromy and a rank
condition. For principally polarized abelian varieties with good
reduction we characterize when agreement of the paired Tate
modules at every prime forces an isogeny.
\end{abstract}

\section{The coefficient problem and the hypotheses}\label{s:intro}

The rational endomorphism algebra of a supersingular elliptic
curve over $\overline{\F}_p$ is a quaternion division algebra.
It cannot act faithfully on $\Q^2$. Scholze
\cite[Conj.\ 9.5]{Sch} proposes instead to use one global
category which admits localizations at all places.

Write $\kt$ for the category of representations of the global Kottwitz
gerbe, with its localization functors as in \cite{Kot,Iak,Sch}. We use
ordinary tensor symmetry on coefficients and the cohomological sign on
graded objects. A Weil theory here is on smooth projectives over
$\overline{\F}_p$, with rational cycle classes. By an actual comparison
we mean a comparison of functors compatible with the products, pullbacks,
traces and classes, including the Tate object. We fix prolongations for
local comparisons throughout.

\begin{theorem}[Conditional global realization]\label{main}
Assume \textup{(I)}, \textup{(T)} and \textup{(S)} below.
Then there is a Weil cohomology $H^*_{\kt}$ as
in \cite[Conj.\ 9.5]{Sch}. Its localizations are
\begin{enumerate}
\item the usual $H^*_{\et}(-,\Q_\ell)$ in the slope-zero subcategory at
every $\ell\ne p$,
\item rational crystalline cohomology with its semilinear Frobenius over
$\Kbar=\operatorname{Frac}W(\overline{\F}_p)$ at $p$,
\item a real Kottwitz-valued Weil theory, in degree $i$ with an
antilinear operator squaring to $(-1)^i$, at infinity.
\end{enumerate}
The first two identifications are actual comparisons.
Moreover on every finite field of definition the linear Frobenius powers
on the individual cohomology groups are semisimple.
\end{theorem}

\paragraph{The two-input form.}
The conclusions of Theorem~\ref{main} hold under (I) and (T)
alone. Indeed, Sections~\ref{s:tower}--\ref{s:odd} give the
implication with (S) explicit. Proposition~\ref{close} in
\secname{s:period} supplies (S) independently of both arithmetic
hypotheses. The stronger period identification in
Appendix~\ref{s:logextra} is unnecessary for either step.

For the last assertion at $p$ one takes the power on the finite
unramified model. Extending the Witt field changes which powers are
linear. We make no assertion that all vectors of a given label are
algebraic or that cycle classes span the morphisms of a coefficient category.

\paragraph{(I) Rational local invariants.}
Fix the tower of fields $F_j$ in \secname{s:tower}. Define the
diagram $\mathcal D_p$ of geometric coefficient systems over
$\Q$ by the following rules. We take all stages $j$, viewing
$F_j$-schemes as $\Q$-schemes, and all choices in the constructions
of Sections~\ref{s:ref}--\ref{s:prod} and~\ref{s:branch}. This
quantifies over the varieties, polarizations and cycles, the
models and centres of modification, the cuts and their
intersections, and all common enlargements of the field of
definition in the tower.
\begin{itemize}
\item Take the ordinary cohomology of the smooth proper generic
fibres, including the products and resolutions, the Artin
algebras $\calA_j=H^0(\Spec F_j)$ and the Tate objects. Form
proper words by finite sums, tensors, duals, twists and images
of global geometric idempotents. Include the geometric maps,
cup and exterior products, duality and trace, and the algebra
and module maps for changes of field. Tensors and internal Hom
over $\calA_j$ use its global separability projector.
\item Include the cohomology $C$ of the generic algebraic pairs,
the maps of pairs and the maps $a:C\to V'$ to proper words.
For each proper source $U$ include $\HH_{\calA_j}(U,C)$,
precomposition on the source, postcomposition by $a$ and
extension of scalars along the tower. We use $C$ only as a
target. We impose no rigid tensor comparison on relative
groups.
\end{itemize}
For every $H$ in this diagram require one rational vector space
$I(H)$ with simultaneous natural identifications
\begin{align}
 I(H)\otimes\Q_\ell&=H_\ell^{G_{\Q_p}} &&(\ell\ne p),\label{invs}\\
 I(H)\otimes\Q_p&=D_{\mathrm{cris},\Q_p}(H_p)^{\ph=1}. \notag
\end{align}
Here the subscript after $\Dcris$ specifies the base field.
There is no filtration condition. The identifications must give
one rational diagram, compatible with the indicated global
maps and field transitions. On proper words require the unit,
addition, tensoring of invariant vectors, evaluations and
coevaluations with their ordinary actions. Tensoring invariants
need not be onto the invariants of the tensor. Require also
the induced compositions on the internal Hom spaces, including
precomposition on the relative targets. We never require an
individual marked embedding to be a global summand.

\paragraph{(T) One trace test.}
For a single $\ell_0\ne p$ take each normalized middle representation
$V=H^{2m}(S)(m)$ of a proper first model in \secname{s:model}, in its
chosen local coordinate. Require that
\begin{equation}\label{traceinput}
 (u,v)\longmapsto\tr_V(uv)
 \quad\text{on}\quad
 \bigcup_j\End_{G_{K_j}}(V_{\ell_0})
\end{equation}
be nondegenerate. The fields $K_j$ are the unramified levels of
\secname{s:tower}. This is the ordinary trace on one copy of the
cohomology. No trace condition on a relative group is imposed.

\paragraph{(S) Geometric specialization.}
At $p$ we need multiplicative specialization on proper classes and an
equivariant lift of certain special classes vanishing on the horizontal
divisors to the arithmetic relative group. We state this precisely in
\secname{s:spec}. Proposition~\ref{close} in \secname{s:period}
supplies this geometric step. Thus the dependence on (S) can also
be read separately from the other arguments. At $\ell\ne p$ the corresponding
facts follow from the specialization and localization triangles.

\paragraph{What is assumed.}
Theorem~\ref{main} is an implication. Section~\ref{s:dep}
identifies statements in the OpenAI arithmetic tensor curve
preprints \cite{OA} that would supply (I) and (T). We use their
stated conclusions conditionally and do not verify that series.
The proof of the implication does not require the Tate conjecture,
the algebraicity of inverse Lefschetz maps, a real positivity
input, or an integral comparison theorem.

The strength of (I) is already visible in good reduction.
For proper words $U,V$ coming from smooth proper lifts,
apply (I) to their internal Hom. At the marked coordinate,
smooth proper base change and crystalline comparison
identify the resulting spaces with Frobenius intertwiners
between the reductions, using semilinear Frobenius at $p$.
Thus much of the rational comparison for a given lift is
already in the input. The problem is to recover the spaces
and cycle maps on arbitrary special fibres and to make
these recoveries compatible with products.

\paragraph{Strategy.}
Take a list of polarized varieties in even dimensions. We first
recover their primitive middle groups with the middle Tate twist.
Here is the difficulty with products. On a given variety one may
compare two cycles by a numerical pairing. To construct a tensor
functor we need a cycle $z$ on a product to act on a tensor of
\emph{independently constructed} factors. Those factors may have
nontrivial Frobenius eigenvalues even when their tensor is fixed.
We need the functional itself, including its scale, in every realization.

We enlarge each primitive group by one algebraic class $\eta_i$.
The degeneration in \secname{s:model} and the cuts in \secname{s:prod}
give an equivariant lifting test. At one auxiliary prime this test
recovers a kernel. At every other prime we prove just one inclusion.
If $b_z=\int z\cdot\boxtimes_i\eta_i$ is nonzero, replace a test
vector $x$ by
\[
  x-\frac{\int z\cdot x}{b_z}\,(\boxtimes_i\eta_i).
\]
The new vector lies in the kernel. A specified rational vector
calibrates the test on the generic side. Subtraction treats $b_z=0$.
Taking two copies of a factor and using the diagonal then gives an
isometry onto the required quotient. Diagonals with grouped slots
identify the construction on a product with the construction on its
factors. The common character group and the compatible local
functors determine the coefficients. A supersingular elliptic curve
recovers odd degrees.

\paragraph{Relation to previous work.}
Scholze \cite[pp.\ 24--25]{Sch} describes an implication from
the standard and Tate conjectures and the Hodge conjecture for CM
abelian varieties, via Langlands--Rapoport \cite{LR}.
See also Milne \cite[\S3]{MilF} for motives over finite fields.
In a comparison under the Tate conjecture, Iakovenko
\cite[\S14]{Iak} computes the homomorphism on characters and
the local classes of the associated gerbe. We use that character
map. Our starting category comes from invariant spaces in
characteristic zero. We compare its fibre functors, including
the compatibility of choices at infinitely many levels.

The geometric starting point is Chen \cite[Thms.\ 1.1 and 1.3]{Chen}.
That work uses a degeneration, horizontal divisors and a second
modification to test the orthogonal hyperplane of a primitive
cycle. It also recovers the normalization of individual functionals
by a known value and subtraction, and compares pairings on
Lefschetz summands away from $p$
\cite[Lemma 6.6, Cor.\ 6.7 and Prop.\ 6.8]{Chen}.
Here the extra directions are themselves primitive. The separate
polarizations in the product test retain all the required
multidegrees. We pass from the resulting functionals to a tensor
comparison, including the crystalline place.
The distinction between the two kinds of product is essential
already for two surfaces (\secname{s:prod}).

For good reduction Long \cite[especially \S7]{Long} obtains
comparisons for specified special-fibre cycles, including
independence of relations and ranks. See also the joint orbit
results for maps of special fibres, rigid motives and nearby
arrows in \cite[XXVIII, \S53]{OA}. Our input variety need not
have a smooth lift. We use an auxiliary degeneration and require
compatible tensor realizations on all smooth projectives.
Away from $p$, see Chen \cite[\S7.5]{Chen} and Henriksson
\cite[Thm.\ 1 and \S2]{Hen} for semisimplicity, and Ma
\cite{Ma} for a deduction using positivity and treating proper
morphisms. Here semisimplicity accompanies the comparison of
functors at all finite places. Our trace test is on the auxiliary
models and uses no positivity assumption.

\paragraph{Guide to the implications.}
Sections~\ref{s:tower}--\ref{s:odd} prove Theorem~\ref{main}
using (S). Section~\ref{s:period} proves (S) using a finite diagram
of crystalline period maps. Theorem~\ref{branches} recovers
the whole middle-weight specialization on the first models.
Theorem~\ref{positive} adds the real comparison (H).
Theorem~\ref{integral} and Corollary~\ref{milne} use the lattice
input (L). Goodness and uniqueness also use CM Hodge.

The second part starts with a problem about quantifiers.
Suppose one wants to discard finitely many bad coefficient
primes, but the exceptional set depends on the number-field
model. Choosing a new model for each prime gives no bound
on their union. Theorem~\ref{onemodel} allows a single choice.
Its proof in Sections~\ref{s:disc}--\ref{s:number} is independent
of the first part. Sections~\ref{s:digits}--\ref{s:small} are
also independent. Theorem~\ref{digit} gives the cost of
ramification at large primes. For the first digit see the
elliptic test in Corollary~\ref{jtest} and the exact rank
threshold in Theorem~\ref{firstcost}. Theorem~\ref{deeper}
gives the exact vanishing threshold at every depth in rank two.
Theorem~\ref{abelsharp} realizes the sharp denominator
on abelian varieties. Equation~\eqref{explicitjac} gives
a curve of minimum genus for each odd prime power.

The two parts meet in Theorem~\ref{torsion}. One route uses
the arithmetic model and an additional assertion on arithmetic
ranks. The other passes from the global coefficient theory
to ranks of geometric maps on the strata of a semistable
model. Corollary~\ref{detect} explains when a single digit
then recovers the rational Jordan type. Theorems~\ref{stringsformula}
and~\ref{allfields} treat fixed vectors over finite extensions.
None of these applications enters the proof of Theorem~\ref{main}.
Appendix~\ref{s:logextra} gives a stronger period comparison
than that proof needs.

Appendix~\ref{s:fullprime} returns to what happens at $p$.
Using the uniform neighbourhood of Theorem~\ref{disc}, it
identifies the local fibre preserving the paired Tate modules
of a principally polarized abelian variety at \emph{every}
prime. The isogeny criterion is Theorem~\ref{isogeny}. For the
size of the locus admitting a number-field model see
Theorem~\ref{matchdimension}. Corollary~\ref{qmany} and
Example~\ref{explicitfamily} exhibit the distinction between
local agreement and geometric isogeny over number fields.
These results require none of the arithmetic hypotheses of
the first part.

\clearpage
\begingroup\small\setlength{\parskip}{0pt}
\makeatletter
\renewcommand*\l@section{\vskip 4pt plus .2pt\@dottedtocline{1}{0pt}{2em}}
\makeatother
\tableofcontents
\endgroup

\vfill
\medskip
\noindent\textbf{Dependencies of the main results.}
Proposition~\ref{close} supplies (S). The table records the
extra arithmetic inputs in addition to the local hypotheses.

\smallskip
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}l@{}}
\hline
\textbf{Conclusion} & \textbf{Inputs} \\
\hline
Global comparison (Thms.~\ref{main}, \ref{branches})
  & (I), (T) \\
Primitive signs (Thm.~\ref{positive})
  & (I), (T), (H) \\
Integral ranks (Thm.~\ref{integral})
  & (I) away from $p$, (T), (L) \\
Rational Tate classes (Cor.~\ref{milne})
  & (I), (T), (L) \\
Goodness and uniqueness (Cor.~\ref{milne})
  & (I), (T), (L), CM Hodge \\
Approximation and precision (\S\S\ref{s:disc}--\ref{s:small})
  & None of the listed inputs \\
Torsion (Thm.~\ref{torsion}(a))
  & Rational weight--monodromy and (B) \\
Torsion (Thm.~\ref{torsion}(b))
  & (I), (T) and either (H) or both (L) and (W) \\
Paired Tate modules (Appendix~\ref{s:fullprime})
  & None of the listed inputs \\
\hline
\end{tabular*}\par
\endgroup
\clearpage

\section{Local arrows from one tower of number fields}\label{s:tower}

Choose a nested tower $F_j/\Q$ of degree $f_j=j!$, starting with
$F_1=\Q$, in which $p$ has a single place, unramified of full residue
degree. Given $F_j$, lift any monic irreducible polynomial of degree
$j+1$ over its residue field to that local ring. It remains irreducible
over the completion and gives the required next field. Fix compatible
embeddings. The completions $K_j$ are cofinal in the finite unramified
extensions and their residue fields exhaust $\overline{\F}_p$. All
special varieties, cycles and finite sets of choices below are defined at
some such level. The choices in characteristic zero will be lifts over
these local rings, as verified in \secname{s:model}.

Write $\calA_j=H^0(\Spec F_j)$ for the Artin algebra over $\Q$. An
algebraic cohomology group over $F_j$ regarded over $\Q$ is induced,
with a module structure over $\calA_j$. This operation takes a direct
sum over embeddings, unlike taking the cohomology of a Weil restriction.
For base change from $j$ to $j'$ it sends $V_j$ to
$\calA_{j'}\otimes_{\calA_j}V_j$. Form tensor products and internal
Hom over $\calA_j$ using the diagonal of the finite \'etale scheme.
In geometric coordinates the corresponding separability projector
selects equal pairs of embeddings. Its whole sum is global, even though
an individual coordinate need not be.

For two such objects, with names $V,Z$ independent of level, use the
rational arrows
\begin{equation}\label{J}
 J(V,Z)=\varinjlim_j I\left(\HH_{\calA_j}(V_j,Z_j)\right).
\end{equation}
All limits here start at a common level of definition. The transitions
are extension of linear maps along the algebra maps. These are global
coefficient operations. Composition and tensor product follow from (I).
The unit corresponds to $\calA_j$, with $I(\calA_j)=\Q$ by transitivity
and the unit map. The relative dual uses ordinary duality on each
coordinate. In particular the categorical trace is relative to $\calA_j$.

\paragraph{Proper sources and relative targets.}
Call an ambient word a sum of tensor products of the proper
cohomologies used below and their duals, with Tate twists,
Artin coordinates and global summands. We only use words whose
chosen local representations have unipotent inertia away from $p$
and are semistable at $p$. For the smooth proper generic fibres
of strict semistable models these are the semistable reduction
theorems \cite{RZ,Beil}, in the latter case
\cite[\S\S2.6 and 3.3(ii)]{Beil}. Both properties persist under
the indicated operations on the marked coordinate.
A relative cohomology group $C$ will be used only as a target
of the arrows in \eqref{J}, followed by its given geometric map
$a:C\to V'$ to an ambient word. We use $J(-,C)$ with
precomposition by arrows of ambient words and the map $a_*$
given by postcomposition. We do not need a tensor comparison on
a category generated by relative groups.

\begin{lemma}[The marked coordinate]\label{coord}
Let $V$ be an ambient word and $Z$ an ambient word or one of
the relative targets. At level $j$, extension of the scalars
of the space in \eqref{J} to the coefficient field, followed
by evaluation at the marked embedding, identifies it with
\[
 \begin{cases}
 \Hom_{G_{K_j}}(V_{*,\ell},Z_{*,\ell}) & (\ell\ne p),\\
 \Hom_{K_j,\ph,N}(\Dst{}_{K_j} V_{*,p},\Dst{}_{K_j} Z_{*,p})
        & (\ell=p).
 \end{cases}
\]
Here $*$ denotes a single coordinate. These identifications
respect composition and tensor operations on ambient words,
the relative trace, precomposition and $a_*$. The rational
spaces stabilize as $j$ increases.
\end{lemma}

\begin{proof}
The decomposition group acts transitively on the coordinates
with stabilizer $G_{K_j}$. Evaluation of invariants has inverse
given by translates in the distinct coordinates. At $p$ first
tensor with $B_{\rm cris}$, then evaluate the Galois invariants,
and finally take $\ph$-fixed vectors. The Galois action commutes
with the Frobenius of the period ring. The result is
\[
 D_{\mathrm{cris},K_j}(V_{*,p}^{\vee}\otimes Z_{*,p})^{\ph=1}.
\]
Write $E=V_{*,p}$, $C=Z_{*,p}$ and $K=K_j$. The comparison
isomorphism for $E^\vee$ alone gives
\[
 \Dst{}_K(E^\vee\otimes C)
   =\Dst{}_K(E)^\vee\otimes_K\Dst{}_K(C).
\]
Indeed, over $B_{\rm st}$ replace $E^\vee$ by its semistable
module, then pull this finite-dimensional $K$-space with trivial
Galois action out of the invariants. This comparison respects
both operators and is natural in $C$. Since
$B_{\rm st}^{N=0}=B_{\rm cris}$, the remaining equations on a
linear map $h$ are $N_Ch=hN_E$ and $\ph_C h=h\ph_E$. We use
neither a filtration on these maps nor a full-rank assertion
for $\Dst{}_K(C)$.

Evaluation takes the relative coevaluation to the identity
matrix and the relative trace to the ordinary trace on this
coordinate. The absolute trace would multiply it by $f_j$.
The transitions evaluate to restriction of representations or
unramified extension of modules. For an arbitrary $C$ the latter
assertion follows by finite Galois descent on
$(C\otimes B_{\rm st})^{G_{K_{j'}}}$ over $K_{j'}/K_j$.
The transitions are injective and at $\ell_0$ the dimensions
are bounded by the product of the two ranks. This proves
stabilization over $\Q$.
\end{proof}

After extending to an algebraically closed coefficient field, the
arrows in \eqref{J} between a fixed finite list are precisely the maps
commuting with a sufficiently divisible ordinary linear Frobenius power
$F$ and $N$. Away from $p$ this follows from unipotent inertia and
geometric Frobenius. At $p$ first take the $K_j$-space of maps commuting
with $\ph^{f_j}$ and $N$. It is stable under
$h\mapsto\ph_Zh\ph_V^{-1}$, since $\ph$ scales $N$ by the same factor
on both modules. This semilinear operation has $f_j$-th power the
identity there. Cyclic descent gives the $\Q_p$-form in the lemma.
Only now do we extend the scalars. At the next level the equations
use the corresponding higher power. This proves the assertion, including
for maps to mixed targets. In applying it, a map constructed after a
further enlargement is allowed. Holding a fixed original system and
averaging in its old coordinate would fail even for two unramified
lines with eigenvalues $1,-1$.

Take the rational rigid tensor category of ambient words with
these arrows, adjoining finite sums and images of idempotents.
Each local evaluation of this category is faithful. At $p$
extend the modules from their finite levels to $\Kbar$.
For a formal summand cut out by $e\in J(V,V)$ use
$J((V,e),C)=J(V,C)e$. On the realized modules a map on the
image of $e$ extends by precomposition with $e$. Thus the
calculation above holds for these summands as sources.
We do not infer a subrepresentation of $V_{*,p}$ from an
idempotent on its unfiltered module. For instance, projection
onto the first factor of a diagonal Frobenius module with
eigenvalues $1,p$ and $N=0$ need not preserve a filtration
with first step $\langle e_1+e_2\rangle$.

\section{A trace projector and a lifting criterion}\label{s:trace}

Use $V$ as in (T). Its rational algebra $B=J(V,V)$ carries the trace
of Lemma~\ref{coord}. We use two consequences of the trace form.
\begin{lemma}\label{block}
At every coefficient $F$ is semisimple on $V$. There is a rational
central idempotent $w$ in $B$ whose image $W$, over geometric scalars,
is the sum of all one-dimensional direct summands as an $(F,N)$-space.
In particular $N$ vanishes there.
\end{lemma}
\begin{proof}
The determinant of the trace form is nonzero over $\Q$ by (T). This
remains true after any field extension. A radical element multiplied
by any element gives a nilpotent, of trace zero in the representation.
Thus the geometric algebra is a product of matrix algebras.
Its description as the commutant of $F,N$ also detects semisimplicity
of $F$. Indeed the unipotent factor $F_u$ of $F$ is a polynomial in
$F$. It commutes with $N$ because $N$ is an eigenvector of conjugation
by $F$ when nonzero, and hence is fixed by the unipotent factor of
that conjugation. Thus $F_u$ is central in the commutant. A product
of fields has no nonidentity unipotents. The semisimplicity of a
nonzero power implies the assertion for the original invertible linear
operator in characteristic zero.

Split $B$ over $\overline{\Q}$. Keep precisely the simple blocks in
which a primitive idempotent has categorical trace one. All primitive
idempotents in a block are conjugate. The sum of the identities of
the retained blocks descends because the test is Galois invariant.
After geometric realization, each retained primitive idempotent has
ordinary rank one. Conversely the projector onto any one-dimensional
direct summand has rank one, hence is primitive and in a retained block.
Decomposing the block identities into primitive idempotents proves
the lemma. In this argument one must split before testing primitivity.
A division algebra over $\Q$ need not have a primitive rational
idempotent of trace one.
\end{proof}

Use the full subcategory of tensor words in all the $W$, allowing
duals, finite sums and direct summands. On this subcategory $N=0$ and
the geometric Hom spaces are all maps preserving the eigenvalues of
a sufficiently divisible power. In particular every geometric
endomorphism algebra is a product of matrix algebras. This implies
semisimplicity rationally. For instance, for an arrow $u$ the equation
$u v u=u$ has a solution on the geometric eigenspaces, hence a rational
one by linearity. The resulting idempotents give images and kernels.
The category is Tannakian, with ordinary symmetry and a fibre functor
over $\Q_{\ell_0}$. We will use the weight-zero interpretation of $W$
only at $\ell_0$, where it is proved geometrically below.

\paragraph{Reflection of isomorphisms.}
Faithfulness alone tests equalities. In this semisimple category it
also reflects isomorphisms. Given an arrow $u$ that is invertible
after realization, take a generalized inverse $v$ as above. Both
$uv$ and $vu$ realize to identities, so are identities. This
applies also to an arrow to a dual representing a pairing.
In the Kottwitz category one can equally use exactness and
faithfulness after extension to a splitting field. We do not use
any such assertion for the mixed target of a lifting test.

\begin{lemma}[A rational test for equivariant lifts]\label{lift}
Let $U$ be in this subcategory, let $\iota:U\to V'$ be an injective
arrow into a proper absolute term, and let $a:C\to V'$ be the
map from a relative term. Define
\begin{equation}\label{ideal}
 \calL(U,a)=\{b\in J(U,U)\mid \iota b=a h\ \text{for some }h\in J(U,C)\},
 \qquad K(U,a)=\sum_{b\in\calL(U,a)}\im b .
\end{equation}
This subobject commutes with scalar extension. At a geometric coefficient
one has
\begin{enumerate}
\item $\iota K(U,a)\subset a(\ker N_C)$. If $U$ has weight zero, the
image lies in the weight-zero part.
\item Suppose $M$ has $N=0$ and semisimple linear Frobenius. Given maps
$s:M\to U$ and $t:M\to\ker N_C$ commuting with a common Frobenius
power and satisfying $\iota s=a t$, one has $s(M)\subset K(U,a)$.
\end{enumerate}
\end{lemma}
\begin{proof}
The right ideal is a projection of the kernel of one rational linear map.
Use a finite basis to form its sum of images in the semisimple category.
This proves the base-change statement. The first inclusion follows by
applying the lifts of the basis. For the second, split $M\to s(M)$ and
$s(M)\subset U$ equivariantly for the chosen power. Compose $t$ with
the section and projection to obtain a lift of the projection of $U$
onto $s(M)$. The geometric Hom calculation after Lemma~\ref{coord}
puts this projection in the extended ideal.
\end{proof}

The distinction between the two parts matters. A fixed vector can be
the image of a generalized eigenvector and have no fixed preimage.
For example a size-two Jordan block of eigenvalue one surjects onto its
one-dimensional quotient, with zero map on the fixed line. We will
construct the map $t$ on an entire kernel. We never split the mixed term.

\section{One extra primitive direction}\label{s:ref}

All special cohomologies below are geometric, either rational \'etale
or rational rigid, the latter crystalline on smooth proper varieties.
Use hard Lefschetz, weak Lefschetz and Poincar\'e duality in these
theories \cite{Del,Caro,KM}. For the weak Lefschetz maps on
smooth crystalline strata it also suffices to compose restriction
with Gysin. This is ample multiplication and hence injective below
the ambient middle degree. Equality of Betti numbers with the
\'etale theory gives surjectivity below the middle of the cut. We suppress twists in intersection
calculations. For a polarized smooth connected $n=2m$ dimensional
variety $(X,h)$, write
\[
 P_X=\ker\big(h:H^{2m}(X)(m)\to H^{2m+2}(X)(m+1)\big).
\]
Its middle pairing is perfect. For the constructions let $m\ge1$.
Working componentwise is understood throughout.

We shall need a specified rational algebraic vector of nonzero square
in every primitive factor. This is a question about scale. Knowing a
kernel alone cannot distinguish a pairing from twice that pairing.

\begin{proposition}\label{ref}
For every smooth connected projective polarized $2m$-fold $(Y,h)$ with $m\ge1$ there is a
smooth projective birational model $B:X\to Y$, a very ample class
$A$ on $X$ and a polynomial $\eta$ in divisor classes with rational
coefficients such that for every coefficient theory
\begin{equation}\label{eqref}
 P_{X,A}=B^*P_{Y,h}\ \perp\ \langle\eta\rangle,\qquad
                  (-1)^m\int_X\eta^2>0 .
\end{equation}
One point blowup suffices for $m=1$. For $m\ge2$ two blowups suffice.
\end{proposition}
\begin{proof}
Use a very ample multiple of $h$. For $m=1$ blow up a point with
exceptional divisor $e$. Put $\delta_0=\int_Yh^2$, $A=aB^*h-e$
and $\eta=B^*h-a\delta_0 e$ for sufficiently large $a$. Then
$A\eta=0$ in cohomology and $\int_X\eta^2=\delta_0(1-a^2\delta_0)$.
Pullback preserves primitives since the exceptional divisor kills
positive-degree pullbacks. The middle Betti number increases by one.

For $m\ge2$ blow up a point, then blow up a linear
$\PP^{m-1}$ in the first exceptional $\PP^{2m-1}$. Write $e$ for
the total pullback of the first exceptional divisor and $t$ for the
second exceptional divisor. Take
\[
 A=k(aB^*h-e)-t
\]
with $a$ sufficiently large and then $k>1$ sufficiently large.
Both exceptional classes kill positive-degree pullbacks from $Y$.
In the Chow ring,
\[
                 e^m t=0,\qquad (t-e)(t+e)^m=0.
\]
Indeed $e$ restricts on the second exceptional divisor from its
$(m-1)$-dimensional base. The strict transform $e-t$ of the first
exceptional divisor is the blowup of $\PP^{2m-1}$ along the linear
centre. On it $-(e+t)$ is the hyperplane minus the exceptional divisor.
It gives the resolved projection to $\PP^{m-1}$ and has zero $m$-th power.

The following quotient is an integral homogeneous polynomial, since
its numerator vanishes at $T=-kE$ before imposing either relation.
\[
 P_{m,k}(T,E)=
 \frac{k(T-E)(T+E)^m-(k+1)(1-k)^m E^m T}{T+kE}.
\]
Put $\eta=P_{m,k}(t,e)$. The relations give $(t+ke)\eta=0$, so that
$A\eta=0$. The coefficient of $E^m$ is $-1$. As $\int_X e^{2m}=-1$,
we obtain $\int_X e^m\eta=1$. In products with $\eta$ one may replace
$t$ by $-ke$. Differentiating the numerator as a polynomial in $T$
at $(-k,1)$ thus gives
\[
 \int_X\eta^2=P_{m,k}(-k,1)
  =(-1)^m(k-1)^{m-1}\big(1-k+mk(k+1)\big).
\]
For example in dimension four the polynomial at $k=2$ gives
$2t^2-2et-e^2$ of square $11$, independently of very ampleness.
These are intersection numbers of integral cycles even in characteristic
dividing $k$.

The point blowup adds one to both $b_{2m}$ and $b_{2m-2}$. The second
blowup adds $m$ and $m-1$ respectively by the blowup formula. Thus
$b_{2m}-b_{2m-2}$ increases by one. The new class is orthogonal to
the pullback of the old primitives. Pullback has degree one and preserves
their pairing and primitivity, so hard Lefschetz proves \eqref{eqref}.
\end{proof}

All these choices descend to a finite field. We will apply the product
tests to $X$ with the extra direction present. Only after calibrating
the tests will we project orthogonally to the old primitives. Projecting
first would kill their sole calibration vector.

\section{The first degeneration and its two cuts}\label{s:model}

We now denote a variety with a reference class by $(X,h,\eta)$, with
$n=2m$. Here $h$ is its chosen polarization. We give construction
details to track the fields of definition and the cycle used to fix
the scale. Compare \cite[\S2 and Lemma 6.4]{Chen} and \cite{Notes}.

\subsection{Ambient extension}

Embed $i:X\hookrightarrow P$ in a smooth projective ambient over the
residue field obtained from a model over $\Z$, of arbitrarily large
codimension $c>n+2$ subject to the following conditions.
\begin{enumerate}
\item $i^*H=s h$ for a very ample $H$ and positive $s$,
and $[N_{X/P}]=c[\mathcal O_X]$ in $K_0(X)$.
\item The ambient has zero odd cohomology and a rational intersection
table generated by extending cycles. An extending rational cycle $y$
of codimension $m$ restricts to $\eta$ in cohomology and satisfies
$H^{c+1}y=0$.
\end{enumerate}
Here and below the same letters denote extending classes and their
restrictions when unambiguous.

For completeness choose quotient Grassmannians for the bundles
$B(ah),B^\vee(ah)$, with $a$ large, where the finite list includes
$T_X$ and all line bundles needed for $\eta$. Include the projective
embedding by a very ample multiple of $h$, taken as $h$, and use
the graph in their product $P_0$. The determinants in a pair contribute
$2a\rk(B)h$ to the product polarization. The tautological bundles and
the projective hyperplane realize the bundles on the list, in particular
an ambient $B_0$ restricting to $T_X$.

The infinitesimal general linear actions on the factors give
$\mathcal O^b\twoheadrightarrow T_{P_0}$ over $\Z$, with kernel $G_0$.
Indeed a map from a subspace to the quotient lifts to a matrix in
every characteristic. Add zero columns at will. Use the trivial-line
section of the projective bundle of lines
\[
 P^\circ=\PP_{P_0}(\mathcal O\oplus G_0\oplus B_0),
 \qquad P=P^\circ\times\PP^m ,
\]
using a point in the last factor. The section contributes normal
directions $G_0\oplus B_0$. The tangent sequence proves the first
$K_0$ assertion with $c=b+m$. Take $H^\circ$ to be the tautological
dual plus a sufficiently large multiple of the product polarization
and $H=H^\circ+u$, with $u$ the last hyperplane. This also proves
the assertion on $i^*H$. Schubert calculus and the projective bundle
formula give the asserted rational tables on every fibre.

Lift $\eta$ by its polynomial in the given divisors to $P^\circ$.
Decompose this ambient class in Lefschetz strings for $H^\circ$,
over $\Q$ by the rational tables. For a summand $(H^\circ)^k z$
with $z$ primitive of degree $2m-2k$ and string length
$l=c-m+2k$, replace the summand on $P$ by
\begin{equation}\label{lower}
 z\sum_{a=0}^k C_a(H^\circ)^{k-a}u^a,\qquad
 C_0=1,\quad
 C_{a+1}=-\frac{(k-a)(l-k+a+1)}{(a+1)(m-a)}\,C_a\quad (a<k).
\end{equation}
On a string of length $l$ the lowering operator has coefficient
$j(l-j+1)$ at step $j$. For the product the two lowering operators
add, by the tensor product of the two $\mathfrak{sl}_2$ actions.
The recurrence kills that sum, giving $H^{c+1}y=0$ for the sum $y$
of the replacements. Pullback to $X$ retains exactly the terms at
$a=0$.

\subsection{A model over the prescribed trait}

Take the ambient $\calP$ over the local ring of a level $F_j$ at $p$.
Blow up $X$ in its special fibre. The exceptional component $\calU$
is a projective bundle of relative dimension $c$ over $X$. Its defining
normal bundle has an exact sequence with subbundle $N_{X/P}$ and
quotient a trivial line. Its total Chern class is one. The other
component is $\operatorname{Bl}_X P$, and the common divisor is
$\PP(N_{X/P})$ with class $\xi=c_1(\mathcal O_{\calU}(1))$ on
$\calU$. The model is strict semistable by the regular-centre charts.

Take $c$ horizontal cuts of class $d_0H-\calU$ for large $d_0$, giving
a model $\calS$ with generic fibre $S$ and special branches $D,E$
on the two preceding components. Write $F_0=D\cap E$, with inclusions
$j_D,j_E$, and $b:D\to X$ for the projection. On $\calS$ use two
more horizontal cuts of classes
\[
 L_1=d_0H-\calU,\qquad L_2=2d_0H-\calU.
\]
Their union on the generic fibre is denoted by $B$. On $D$ the classes
are $\xi+\delta h,\xi+2\delta h$, where $\delta=d_0s$. On $E$
they are $d_0H-[F_0],2d_0H-[F_0]$.

All cuts can be chosen over this tower and transverse on the strata
of every preceding intersection. For the blowup map $g$,
$g_*\mathcal O(-\calU)$ is the ideal of $X$ and its higher direct
images vanish. This follows from the regular-centre formula for
$\mathcal O$ and restriction to the projective bundle. Thus Serre
vanishing on the ambient and the uniformizer sequence give surjective
reduction of sections for these single exceptional twists. The bundles
are relatively very ample for large $d_0$. Choose the reductions by
successive Bertini over the algebraic closure, then descend all the
choices to a finite residue field. Each set of lifts contains a translate
of a full lattice over an infinite local ring and is Zariski dense in
the generic system. This permits the required generic transversality.
On later models with high powers the same argument uses ordinary
relative Serre vanishing. All operations can be repeated after extension.
The branches and $F_0$ are geometrically connected by connectedness of
positive-dimensional ample sections. The generic $S$ is a smooth
complete intersection in the ambient of zero odd cohomology. Weak
Lefschetz and duality, since $n$ is even, give $H^{\rm odd}(S)=0$.
The projective bundles over products of Grassmannians used
here need not be toric. This construction therefore does
not by itself give the toric complete-intersection hypothesis
of Scholze \cite[Thm.\ 9.6]{SchTor}.

\subsection{The middle classes}

By the projective bundle formula, with pullbacks suppressed,
\begin{equation}\label{bpush}
 b_*\xi^j=\binom cj\delta^j h^j .
\end{equation}
Indeed this is the coefficient of $\xi^c$ in
$\xi^j(\xi+\delta h)^c$ upstairs. In particular $b$ has degree one.
The map $H^{n-2}(D)\to H^{n-2}(F_0)$ is an isomorphism by weak
Lefschetz on the two projective bundles and their bundle formulas.
Thus $j_{D*}$ on $H^n(F_0)$ is injective. The same computation
spans $H^{n-2}(F_0)$ by monomials in $\xi$ times classes from $X$.
Also $H^{n-2}(E)$ is spanned by the ambient restrictions and
$j_{E*}H^{n-4}(F_0)$ by the blowup formula and weak Lefschetz.
Negative groups are always zero.

For $x\in P_X$, the class $b^*x$ restricts to zero on $F_0$. Pair
there with the spanning monomials. Each test on $D$ introduces at
least one $\xi$, hence after \eqref{bpush} a positive power of $h$
against $x$. This gives $\xi b^*x=0$ as well. Call a tuple on $D,E$
matching if it has equal restrictions to $F_0$. We shall use the
matching tuples
\begin{equation}\label{tuples}
        (b^*x,0),\qquad (b^*\eta,y|_E).
\end{equation}
Each has zero boundary restrictions and is killed componentwise
by both cut classes. For the second tuple it remains to test $Hy|_E$.
Exceptional tests vanish by the boundary condition. For an ambient test
multiply on the total space and compare degrees in the two fibres.
The generic term vanishes by $H^{c+1}y=0$ since $S$ has $c$ ambient
cuts. The contribution on $D$ vanishes by $h\eta=0$. The spanning
assertion for $E$ proves the claim. In particular the second tuple
extends from the specified ambient cycle, a fact used to fix its
specialization.

\section{Specialization on selected classes}\label{s:spec}

Consider a projective regular strict semistable model $\calY$ of even
relative dimension $d$ and a union $\calB$ of smooth horizontal cuts
transverse on all vertical strata, including the intersections of the
cuts. Here smoothness of a cut is understood on the generic fibre and
stratum by stratum on the special fibre. Write $Y,B$ for the generic
pair and $Y_0,B_0$ for the special pair. In this section put
\[
 V_Y=H^d(Y)(d/2),\qquad C_Y=H^d(Y,B)(d/2),\qquad a_Y:C_Y\to V_Y .
\]

The relative group is ordinary algebraic relative cohomology, equivalently
compact cohomology of the open. On the arithmetic side at $p$ use
$\Dst$ of the geometric \'etale groups. For relative terms
we use only the target calculation of Lemma~\ref{coord}. Away from $p$
their inertia is unipotent, by proper strict semistability on every
intersection, the closed cover and the exact sequence of the pair.

Over a finite residue field the weight summands used below are sums
of generalized eigenspaces of linear Frobenius, grouped by the absolute
values of algebraic eigenvalues. They are exact on the groups in question.
One may work over a splitting field and descend the canonical groups.
At $p$ the semilinear Frobenius preserves the weight groups for the
linear power. The proper closed-cover spectral sequence and purity of
the smooth projective strata imply, with twists omitted,
\begin{align}
 H^d(Y_0)_d
    &=\{\text{matching degree-$d$ tuples on the components}\},\label{match}\\
 H^d(Y_0,B_0)_d
    &\xrightarrow{\ \sim\ }
       \ker\big(H^d(Y_0)_d\to H^d(B_0)_d\big).\label{weightrel}
\end{align}
Subscripts are weights. For \eqref{match} the first differential is the
difference of restrictions, and higher differentials across weights
vanish. For \eqref{weightrel} use that $H^{d-1}(B_0)$ has weights
at most $d-1$. Vanishing on the individual cut components suffices,
since their multiple intersections can contribute in degree $d$ away
from the first column only with smaller weights.

\paragraph{(S) The specialization property at $p$.}
Assume the proper arithmetic groups above are semistable and the following
hold for the first models, products, modifications and cuts constructed
here.
\begin{enumerate}
\item Proper specialization to $\ker N$ in the arithmetic module
commutes with Frobenius, products, model pullbacks and unramified
extension, and carries the extending classes used here to their generic
classes. We use degrees $d$, $2d$ and the auxiliary degrees in products.
\item On the kernel in \eqref{weightrel}, after twisting, there is
a linear Frobenius-equivariant map to $\ker N_{C_Y}$ whose composite
with $a_Y$ is the proper specialization.
\end{enumerate}
The first part includes the normalization on the hyperplane of the
model projective line. All maps at finite level are $K_j$-linear.
In particular fix the proper map of each first model once and for
all, using its scalar extension at every later test. In the second
part it suffices to have the
map on the subspaces used below, after a common unramified extension.
The lift must be an equivariant linear map on the whole tested
subspace. Separate lifts of individual vectors would not provide
one. For the proper first models use semilinear equivariance before extension
to $\Kbar$. An independent construction of the second part for each
test is sufficient. There is no surjectivity assumption at $p$.

For $\ell\ne p$ use the natural special-to-nearby map followed by
the inertia edge, both on absolute groups and on the pair. One takes
the fibre of restriction to the closed union. Proper base change and
multiplicativity give the first part, and the lift \eqref{weightrel}
gives the second. For both types of coefficients the inclusion of
the weight part of special cohomology into all its cohomology is
canonical at finite level.

\begin{lemma}\label{top}
On the first model the top specialization takes the sum of the traces
on the two branches. Consequently
\[
 u_X:P_X\to V,\qquad x\mapsto\spc(b^*x,0)
\]
is an isometry onto a nondegenerate subspace contained in $W$ at
every coefficient. The ambient vector $w_X=y|_S$ is a rational arrow
from the unit and is the specialization of the second tuple
of \eqref{tuples}.
\end{lemma}
\begin{proof}
Multiply the first Chern class of the vertical line bundle
$\mathcal O(D)$ by the $(n-1)$st power of a relatively very ample
class $L$. Its branch traces are $(-b_0,b_0)$, where
$b_0=\int_{F_0}L^{n-1}>0$. The generic class vanishes. Thus the
two top specialization coefficients coincide. Applying the same map
to $L^n$, whose total degree is constant in the flat family and
nonzero, fixes each coefficient at one. This argument uses first Chern
classes of extending bundles. They follow from hyperplane classes by
pullback and differences of relatively very ample bundles.

For the pairing of the first tuples use multiplicativity and the
degree of $b$. The primitive pairing is perfect. The image is
Frobenius stable and killed by $N$. Its orthogonal complement
is stable too, by Poincar\'e duality and skew adjointness of $N$
on the normalized group. Thus it is a direct summand. By
Lemma~\ref{block} it splits into lines over geometric scalars and
is contained in $W$. This also proves semisimplicity of the linear
Frobenius power on $P_X$ without assuming it there.
The last assertion follows by extension of the ambient cycles and
\eqref{invs}.
\end{proof}

Define, as rational subobjects of $W$ for the first model,
\[
 R_X=K(W,a_S),\qquad a_S:H^n(S,B)(m)\to H^n(S)(m).
\]
The map $u_X$ lands in $R_X$. Indeed, the first tuples vanish on the
cuts. To see the equivalence between vanishing on a cut of a smooth
component and annihilation by its divisor class, pair the restriction
with all classes of degree $n-2$ on the cut. Weak Lefschetz supplies
all such classes from the component. Now apply \eqref{weightrel},
specialization and Lemma~\ref{lift}(2). The same holds for $w_X$.
At the auxiliary prime this vector belongs to $W$ since the normalized
ambient vector is fixed and its nondegenerate weight space will be
identified in Lemma~\ref{wt0} below. Alternatively, its image is a
trivial subrepresentation in the normalized complete-intersection
cohomology coming from the ambient Lefschetz summand. That summand has
perfect pairing by ambient hard Lefschetz. Membership in $W$ and $R_X$
can be checked on the rational arrow at one faithful realization.
In particular at every coefficient there are maps
\begin{equation}\label{Ms}
 \begin{split}
 M_X=P_X\oplus k'e_X,\qquad
 t_X(x,c)&=x+c\eta,\qquad
 s_X(x,c)=u_X(x)+c w_X\in R_X .
 \end{split}
\end{equation}
Here $k'$ is the local coefficient field, with finite unramified
scalars for the crystalline computation, and $e_X$ is a unit vector
of weight zero. These maps are represented on the special side by
$(b^*t_X(x,c),c\,y|_E)$. For clarity, $e_X$ is a formal vector and
need not map to a vector independent of $u_X(P_X)$.

\section{The auxiliary prime}\label{s:aux}

We give the weight calculation used at $\ell_0$ only. Write $U_s$
for ordinary special cohomology, $D^!$ for cohomology supported
on the special fibre of the regular model and $\chi$ for the derived
inertia invariants of the geometric generic cohomology. We use the
localization triangle $D^!\to U_s\to\chi$ over the strict henselian
trait, with its Frobenius action. See also \cite[\S3]{Chen}.
Throughout this section leave the middle twist out of the weight
indices.

\subsection{The boundary pairing}
On the first model, multiplication by $\xi$ induces an isomorphism
\begin{equation}\label{boundary}
             H^{n-1}(D)\longrightarrow H^{n+1}(D).
\end{equation}
Here a Tate twist on the target is implicit. This is worth checking
since we do not assume that $\xi$ is ample.
Put $T=\PP(N_{X/P})\subset\calU$ and $A=\xi+\delta h$.
The two restrictions
\[
  H^{n-1}(D)\ \longleftarrow\ H^{n-1}(\calU)\
                       \longrightarrow\ H^{n-1}(T)
\]
are isomorphisms by weak Lefschetz and the bundle formula,
respectively. The latter uses $n-1<2c$. For lifts $x,y$ to
$\calU$ one has
\[
  \int_D \xi xy=\int_{\calU}\xi A^c xy=\int_T A^c xy .
\]
Here $A$ is ample and $\dim T=n+c-1$. Hard Lefschetz on $T$
makes the last pairing perfect. This proves \eqref{boundary},
also for alternating pairings.

\subsection{Which lines are detected?}

\begin{lemma}\label{wt0}
For each first model at $\ell_0$,
$W=(\ker N_V)_{\wt=0}$ in the normalized degree.
\end{lemma}
\begin{proof}
Before twisting, $H^n\chi=H^n(S)^I$ since $H^{n-1}(S)=0$.
Here $I$ in a superscript denotes inertia. We show that
$H^{n+1}(D^!)\to H^{n+1}(U_s)$ is injective.
The support spectral sequence is the Mayer--Vietoris sequence for
supports in $D,E$ with absolute purity. The weight $n+2$ part is the
kernel of the two signed Gysins from $H^{n-2}(F_0)(-2)$ to the degree
$n$ component groups twisted by $-1$. The Gysin to $D$ is injective.
Indeed, pair against $L_1$ times classes of degree $n-2$ on $D$ and
use surjectivity of restriction in that degree and hard Lefschetz on
the $(n-1)$-fold $F_0$.

The weight $n+1$ part is the cokernel of
\[
 H^{n-3}(F_0)(-2)\longrightarrow
           \big(H^{n-1}(D)\oplus H^{n-1}(E)\big)(-1).
\]
Its map to the second factor is surjective. Every odd class in degree
$n-1$ on the ambient blowup comes from the exceptional divisor by
the blowup formula. Restriction to $E$ is onto by weak Lefschetz,
and the transverse Gysin square gives the assertion. Thus one may
represent a class by $(u,0)$. Its image on $D$ is $-\xi u$ by the
self-intersection formula and principality of the whole fibre.
Equation~\eqref{boundary} proves injectivity. This includes $n=2$,
when the negative-degree source is zero.

It follows that $H^n(U_s)\to H^n(S)^I$ is onto. In particular its
target has weights at most $n$. After twisting, every direct line
summand of the $(F,N)$-space has weight at most zero. Its dual is
also a direct summand, by self-duality of $V$, so its weight is zero.

Conversely the weight $n$ part of $H^n(S)^I$ before twisting has a
perfect pairing. In the sum of the two middle groups let $L$ be the
image of the opposite boundary Gysins on $H^{n-2}(F_0)(-1)$. Matching
is $L^\perp$ by duality. The image of weight $n$ support is exactly
$L$, by the self-intersection formula and surjectivity of restriction
from $D$ in degree $n-2$. The opposite normal bundles imply $L\subset
L^\perp$. Thus the group is $L^\perp/L$ with the induced pairing,
by Lemma~\ref{top}. Its orthogonal projector commutes with $F,N$,
so semisimplicity of $F$ and $N=0$ on this summand put the entire
group in the geometric sum of lines. Lemma~\ref{block} now gives
the stated equality.
\end{proof}

\subsection{A relative lift forces a special representative}

\begin{lemma}\label{nec}
Let $\calY,\calB$ be as in \secname{s:spec}, with ample horizontal
cuts on all components and strata of their intersections. A weight
$d$ generic inertia invariant which is the image of an inertia
invariant of $H^d(Y,B)$ at $\ell_0$ has a matching representative
$(a_C)$ on the special components for which
\begin{equation}\label{primall}
          [\calB_j]|_C\,a_C=0\qquad\text{for every cut and component}.
\end{equation}
Conversely any such tuple specializes from the relative invariants.
\end{lemma}
\begin{proof}
Lift the relative invariant to $H^d\chi(Y,B)$ by cohomological
dimension one of inertia. One can first take the weight $d$ parts
by exactness on generalized eigenspaces. Its absolute image restricts
to zero in $H^d\chi(B)$. It lifts to $H^d(U_s)_d$ because support
in degree $d+1$ has weights at least $d+1$. This lower weight bound is used on the regular model, not on the
union of horizontal cuts. Indeed the term from
an intersection of $r$ vertical components in support degree $k$
comes from ordinary degree $k-r-1$ with twist $-r$, hence has weight
$k+r-1$. Consequently weight $d$ support in degree $d$ has presentation
\begin{equation}\label{supp}
 \cok\left(\bigoplus_{C<C'}H^{d-4}(C\cap C')(-2)
       \longrightarrow\bigoplus_C H^{d-2}(C)(-1)\right),
\end{equation}
using signed Gysins.

By localization the restriction of the chosen special class to the
horizontal union comes from support on that union. Compute this
triangle by the proper closed cover on horizontal intersections, each
with its induced semistable model. In particular the individual support
classes obtained by restriction agree on every double cut.
The map from \eqref{supp} to its analogue on a single cut is an
isomorphism by weak Lefschetz. To a double cut it is injective,
since on the right degree $d-2$ maps injectively and on the left
degree $d-4$ maps surjectively. Thus a relation there lifts.
These statements include the empty low-dimensional terms. Hence all
the support classes lift to one on $\calY$. Subtract its image from
the chosen special representative. The new representative restricts
to zero on each cut. By weak Lefschetz and duality on each component
this is \eqref{primall}. The converse is \eqref{weightrel} followed
by specialization. We have only used surjectivity of the relative
edge map, with no injectivity assumption on the absolute edge.
\end{proof}

For the first model such a representative is unique. Indeed a
difference is a support image since $H^{n-1}(S)=0$, so is
$(j_{D*}v,-j_{E*}v)$ up to signs. The first equation on $D$ gives
$j_{D*}((L_1|_{F_0})v)=0$. Injectivity of $j_{D*}$ on $H^n(F_0)$
and hard Lefschetz on $F_0$ force $v=0$. The two cut equations imply
$\xi a_D=h a_D=H a_E=0$. Thus $a_D$ restricts to zero on $F_0$ by
the same injectivity, and matching gives the other vanishing.
By Lemmas~\ref{lift} and \ref{wt0} this applies to $R_X$ at $\ell_0$.
The unique representative depends linearly and Frobenius equivariantly
on its argument. It defines
\begin{equation}\label{Taux}
 T_X:R_{X,\ell_0}\longrightarrow P_{X,\ell_0},\qquad
             T_X(a)=b_*a_D,\qquad T_X u_X=1,\quad T_Xw_X=\eta .
\end{equation}
The projection formula gives primitivity, and \eqref{tuples} gives
the last two assertions. Uniqueness has been used only for the
individual factors. We do not need an analogue of \eqref{Taux}
constructed from representatives at the other primes.

\section{Encoding a cycle on a product}\label{s:prod}

Fix $r\ge1$ independent factors $X_i$ from \secname{s:model}, allowing
repetitions. Put $X=\prod_i X_i$, $Y=\prod_i S_i$,
$d=\sum_i n_i=2m$, and take a rational cycle $z\in\CH^m(X)_\Q$.
Set $U=\bigotimes_i R_{X_i}$, viewed by K\"unneth as a subobject of
$H^d(Y)(m)$. All the slots are retained, even for a tensor of
nontrivial eigenvalues whose product is a root of unity.

\subsection{The resolution and the centre}

There is a projective strictly semistable resolution $\calY$ of the
product of the first models with one component birational to each
product of branches and no further vertical components. To see the
inductive step, order the old components and multiply by a two-branch
model. Locally the equation is $\pi=x_1\cdots x_s=uv$. Blow up in
order the strict transforms of the products of the old components
with the branch $u=0$. In the first active chart blow up $(x_1,u)$.
The chart $u=x_1u'$ leaves $x_2\cdots x_s=u'v$, with $x_1$ retained
in $\pi$. The chart $x_1=ux_1'$ gives $v=x_1'x_2\cdots x_s$ and is
already strict semistable, with subsequent strict centres absent.
Continue in the first chart. The final coordinates are distinct
vertical parameters, indexed by the incident products of components,
as seen on their dense open parts off all double loci. Thus every
double stratum maps to the boundary of some factor. The successive
tautological bundles give a relatively ample class for the resolution
supported on the special fibre. Adding a sufficiently large multiple
of the sum of the $L_{1,i}$ gives a very ample class $L$ relative to
the trait.

Let $C$ be the component over $\prod_i D_i$ and $b:C\to X$ the
degree-one map. Multiplying pullbacks of the unique factor
representatives of \eqref{Taux} gives a matching tuple $a$ for
$u\in U_{\ell_0}$. Its restriction to every double stratum vanishes.
Thus every vertical component kills it componentwise, including on
itself by principality of the fibre. In particular $L$ and the
ambient pullbacks $H_i$ kill it. Proper pushforward and the projection
formula give
\begin{equation}\label{pushprod}
             b_*a_C=(\bigotimes_i T_{X_i})u.
\end{equation}
At any other coefficient, using the tuples in \eqref{Ms} gives
the same statements with $u$ replaced by an argument of
$\bigotimes_i M_{X_i}$, its generic image by $\bigotimes_i s_{X_i}$
and the right side by $\bigotimes_i t_{X_i}$ applied to the argument.

\begin{lemma}\label{center}
There is a smooth geometrically connected centre $Z\subset C$ of
dimension $m$, transverse to all deeper strata in $C$, satisfying
\[
           [Z]=c_0 b^*z+c_1(L|_C)^m,\qquad c_0\in\Q^\times .
\]
\end{lemma}
\begin{proof}
Work geometrically and use the rational Chern character \cite{Ful} on the smooth
projective $C$, as in \cite[Lem.\ 4.1]{Chen}. Choose a rank-zero
virtual bundle $F-G$ with character $D b^*z$ and all other terms zero,
for a positive integer $D$. Choose a surjection
$(L^{-t})^R\to G$ with kernel $G'$ for large $t$, increasing $R$
to at least $m$. Put $E_a=(F\oplus G')\otimes L^a$. Below degree $m$
its character has the terms of $R\exp((a-t)L)$ and in degree $m$
the additional term $D b^*z$. Newton's identities give
\[
 c_m(E_a)=(-1)^{m-1}(m-1)!D b^*z+c_1 L^m .
\]
We use the same letter $L$ for a bundle and its divisor class.

Set $N_0=R-m$ and take $N_0+1$ general sections of $E_a$ for $a$
large. The first rank drop costs $m$ conditions and the next costs
$2(m+1)$, so the latter is avoided. On a smooth stratum of dimension
$t'\ge m$, failure to be transverse to the first rank stratum costs
at least $t'-m+1$ further conditions, by the rank test on the
differential to its $m$-dimensional normal space. For $t'<m$ the
rank drop is avoided. A sufficiently large twist generates all first
jets, so the incidence dimension count works in every characteristic
and on the finite list of strata at once.

The resulting locus is smooth of the expected dimension or empty.
It is the zero scheme of the relation section of
$E_a\boxtimes\mathcal O(1)$ on $C\times\PP^{N_0}$, by the unique
relation line. Scheme-theoretic equality follows by inverting a
nonzero $N_0$-minor, including the empty-minor case. In the Koszul
resolution the term of degree $-j<0$ is
\[
 \left(\bigwedge^j(F\oplus G')^\vee\otimes L^{-aj}\right)
                 \boxtimes\mathcal O(-j).
\]
Its cohomology vanishes below $2m+N_0=R+m$ by Serre duality, Serre
vanishing, K\"unneth and the cohomology of projective space.
Consequently these terms contribute in total degree at least $m$,
and the degree-zero edge from the structure sheaf is an isomorphism.
Hence $Z$ is nonempty and connected. The incidence top class pushes
to $c_m(E_a)$ by the projective bundle formula, proving the result.
All choices descend to a finite residue extension.
\end{proof}

Blow up $\calY$ in $Z$, with map $f:\calY'\to\calY$, exceptional
component $Q$, and strict transform $C'$ of $C$. Locally $Z$ is cut
out by $x_1,z_1,\ldots,z_m$ where $\pi=x_1\cdots x_s$, $x_1=0$
defines $C$ and the $z_i$ are additional parameters. A $z_j$ chart
replaces $x_1$ by $z_jx'_1$ and the $x_1$ chart leaves the vertical
equation unchanged. Thus the blowup is regular strict semistable, with
\[
 Q=\PP(N_{Z/\calY}),\qquad C'=\operatorname{Bl}_Z C,\qquad
             C'\cap Q=\PP(N_{Z/C}).
\]
For $k$ sufficiently large put $M=k f^*L-Q$. Take transverse
horizontal cuts in high positive multiples of the $r+2$ classes
\begin{equation}\label{multi}
        M,\qquad M+f^*L,\qquad M+f^*H_i\quad(1\le i\le r).
\end{equation}
They are relatively ample since the $H_i$ are globally generated.
Call their generic union $B_z$. The generic fibre is still $Y$.
Write
\[
       a_z:H^d(Y,B_z)(m)\to H^d(Y)(m),\qquad K_z=K(U,a_z).
\]

\subsection{The two tests of membership}

Write $L_z(x)=\int_X z\cdot x$ on the tensor product of primitive
middles. Define $\lambda_z=L_z\circ\bigotimes_i T_{X_i}$ at $\ell_0$.
\begin{proposition}\label{test}
At the auxiliary prime $K_{z,\ell_0}=\ker\lambda_z$.
At every coefficient one has
\begin{equation}\label{oneway}
 (\bigotimes_i s_{X_i})
 \left(\ker\big(L_z\circ\bigotimes_i t_{X_i}\big)\right)
                              \ \subseteq\ K_z
\end{equation}
in the corresponding realization.
\end{proposition}
\begin{proof}
First suppose the evaluation in \eqref{pushprod} is zero against $z$.
Since $La_C=0$, Lemma~\ref{center} gives $\int_Z a_C|_Z=0$.
This is top degree on the connected $Z$, so $a_C|_Z=0$. Pull the
tuple back to $\calY'$. Its entry on $Q$ is zero and its restrictions
along every intersection with $Q$ vanish by matching. Thus $Q$ kills
the tuple componentwise. So do $f^*L$ and the $f^*H_i$. It follows
that the cuts \eqref{multi} give a vanishing special class on the
horizontal union. This works linearly on the \emph{whole} kernel
of $\lambda_z$, and on the kernel in \eqref{oneway} for the selected
tuples at every coefficient. Each is Frobenius stable once the
geometric choices have been defined over a common field, and each
is semisimple for that linear power. Equation~\eqref{weightrel} and
specialization give an equivariant relative lift on the respective
kernel. Lemma~\ref{lift}(2) yields both forward inclusions.

For necessity at $\ell_0$, start with $u\in K_{z,\ell_0}$. By
Lemma~\ref{lift}(1), Lemma~\ref{wt0} and Lemma~\ref{nec}, it has
some matching representative $a'$ on $\calY'$ killed by all the
classes \eqref{multi}. Subtraction gives separate annihilation by
$Q,f^*L$ and the $f^*H_i$. Set $\xi_Q=-Q|_Q$ and write $q:Q\to Z$.
The projective bundle expansion gives
\[
 a'_Q=\sum_{s=0}^m \xi_Q^s q^*u_s,\qquad u_m\in H^0(Z).
\]
The coefficient of $\xi_Q^m$ in $f^*L\,a'_Q$ is $L|_Z\,u_m$.
It forces $u_m=0$ since $L|_Z$ is ample and $m>0$. Now
$\xi_Q a'_Q=0$ contains no power beyond the bundle basis. All
coefficients vanish. Using only the equation with $\xi_Q$ could
fail, as the top fibre power on a trivial projective bundle shows.

The restriction of $a'_{C'}$ to $F'=C'\cap Q$ is therefore zero.
Let $f_C:C'\to C$, $j:F'\hookrightarrow C'$ and $q':F'\to Z$.
Writing the blowup formula and then restricting gives
\begin{align*}
 a'_{C'}&=f_C^*\tilde a+
       \sum_{s=1}^{m-1}j_*(\xi_Q^{s-1}q'^*v_s),\\
 0&=q'^*(\tilde a|_Z)-\sum_{s=1}^{m-1}\xi_Q^s q'^*v_s.
\end{align*}
The bundle basis of $F'$ has $m$ terms, hence $\tilde a|_Z=0$
and $a'_{C'}=f_C^*\tilde a$. This includes $m=1$. Injectivity of
degree-one pullback gives $L\tilde a=H_i\tilde a=0$ for every $i$.

It remains to show $v=b_*(\tilde a-a_C)=0$. By the projection
formula $v$ is killed by all $h_i$. In total degree $d$ this
intersection of kernels is exactly $\bigotimes_i P_{X_i}$.
Multiplication by $h_i$ takes distinct multidegrees to distinct
multidegrees and is injective below $n_i$. Hence all surviving
entries have degree at least $n_i$, and their sum forces equality.

For $\gamma=\boxtimes_i x_i$, $x_i\in P_{X_i}$, the tuple equal
to $b^*\gamma$ on $C$ and zero elsewhere is matching by the boundary
vanishing of \secname{s:model}. Pull it back to $\calY'$ and pair
it with $a'-f^*a$. The sum of the component traces is zero. Indeed
the latter difference specializes to zero, and top specialization
at $\ell_0$ sums the traces on every component. For this last fact
take a section through a smooth point on each component, after
unramified extension, and use transverse purity for its cycle class
of degree one. The specialization and product are natural. Only
$C',Q$ can contribute to the sum. On $Q$ the term with $a'_Q$
vanishes, and the other pairing pulls back from $Z$ in degree above
its top degree. The $C'$ contribution is $\int_X v\gamma$. Thus $v$
pairs to zero with every primitive tensor. This pairing is perfect,
as a product of perfect pairings, and $v=0$.

Finally
\[
   0=\int_Z\tilde a|_Z=c_0\int_X z\, b_*\tilde a
                        =c_0\lambda_z(u).
\]
No uniqueness of a representative on the product has been assumed.
\end{proof}

\paragraph{Why separate cuts matter.}
On two copies of $\PP^1\times\PP^1$, write $h_i$ for the sum of
the hyperplane classes on the $i$-th copy. The class
$v=h_1^2-h_1h_2+h_2^2$ is killed by $h_1+h_2$ and orthogonal to
the tensor of the two primitive middles, yet $\int v^2=12$.
It is not killed by $h_1$. Thus total primitivity alone would not
justify the last orthogonality inference.

\section{Recovering normalized even cohomology}\label{s:recover}

For a cycle test put
\[
 b_z=\int_X z\cdot\boxtimes_i\eta_i,\qquad
                  w_*=\bigotimes_i w_{X_i}.
\]
This is a rational intersection number independent of the coefficient.
For the calibration by subtraction compare \cite[Cor.\ 6.7]{Chen}.
If $b_z\ne0$, Proposition~\ref{test} implies that $w_*$ induces an
isomorphism $\unit\to U/K_z$ at $\ell_0$ and hence in the rational
category. Compose its inverse with the quotient and multiply by $b_z$.
This gives a functional $F_z:U\to\unit$ with kernel $K_z$ and value
$b_z$ at $w_*$. If $b_z=0$, use $z+\boxtimes_i\eta_i$ and
$\boxtimes_i\eta_i$, and subtract. Both evaluations are then nonzero
by Proposition~\ref{ref}. The first models and their $w_{X_i}$ have
not changed. At $\ell_0$ the functional obtained is exactly $\lambda_z$.

Take the diagonal of $X_i$ in two slots with the same model. The
resulting rational bilinear form has radical $\ker T_{X_i}$ at $\ell_0$
by \eqref{Taux} and perfectness of the primitive pairing. Define
\[
       q_i:R_{X_i}\twoheadrightarrow
       A_i=R_{X_i}/\rad F_{\Delta_{X_i}} .
\]
Each functional descends through the $q_i$ to $\overline F_z$ by
checking at $\ell_0$. Write $\beta_i$ for the resulting perfect form
on $A_i$. These operations are internal to the semisimple subcategory.

\begin{proposition}[Transfer by a diagonal]\label{transfer}
At every coefficient the map $g_i=q_i u_{X_i}:P_{X_i}\to A_i$
is an isometry and an isomorphism. It is an isomorphism of isocrystals
at $p$. Moreover
\[
            \overline F_z\circ\bigotimes_i g_i=L_z .
\]
\end{proposition}
\begin{proof}
For $b_z\ne0$ the two linear forms on $\bigotimes_i M_{X_i}$
given by $L_z\circ\bigotimes_i t_{X_i}$ and
$F_z\circ\bigotimes_i s_{X_i}$ have the same nonzero value $b_z$
at the tensor of the formal vectors $e_{X_i}$. The first kernel is
contained in the second by \eqref{oneway}. Hence the forms agree.
In fact subtract from any vector its first value divided by $b_z$
times that reference tensor. The result lies in both kernels.
Subtraction of tests covers $b_z=0$.

Restrict to the primitive summands. For the diagonal the equality
just proved gives $\beta_i(g_i x,g_i y)=\int_{X_i}xy$.
It proves injectivity. The dimension of $A_i$ is the primitive
dimension at $\ell_0$ and has that value in every realization.
The primitive dimensions agree by hard Lefschetz and equality of
Betti numbers for smooth projectives over finite fields \cite{KM,Caro}.
This proves surjectivity. Both $q_i$ and $u_{X_i}$ commute with the
semilinear Frobenius at $p$ by Lemma~\ref{coord} and (S). The equality
for all tests follows from the same restriction.
\end{proof}

Thus at $p$ we have used the forward implication on selected classes
only. We did not identify all generic invariants, prove a converse to
\eqref{oneway}, or compare the ranks of the support differentials
there. Nonzero evaluations fix the scale, and diagonal rank fills the
entire space.

\subsection{The removal of the extra directions}

The vector $q_i w_{X_i}$ equals $g_i\eta_i$ in each realization.
This follows by pairing with $g_i(P_{X_i})$ in the diagonal test.
Its orthogonal complement is rational by the rank-one projector
$v\mapsto (q_iw_{X_i})\,\beta_i(q_iw_{X_i},v)/\int\eta_i^2$.
Proposition~\ref{ref} recovers the original primitives via the
degree-one pullbacks. To test them against a cycle on an original
product use the pullback of that cycle along the product of blowup
maps, then the projection formula. This explains the order of the
two operations in \secname{s:ref}.

\subsection{All even slots}

Let $Y$ now be any smooth projective $e$-fold and let $2i\le e$,
$s=e-2i$. With $h$ an ample class, use the primitive middle of
$Y\times\PP^s$ for $h+t$ with hyperplane $t$. There is an isomorphism
\begin{equation}\label{pad}
 \ker(h^{s+1}:H^{2i}(Y)\to H^{2i+2s+2}(Y))
 \ \longrightarrow\ P_{Y\times\PP^s},\qquad
 x\mapsto\sum_{j=0}^s(-1)^j h^j x\,t^{s-j}.
\end{equation}
We suppress the twists $i$ and $i+s$ on the two sides. Indeed the
coefficients of the product with $h+t$ determine every term from
the coefficient of $t^s$ and leave precisely $h^{s+1}x=0$. Integration
against a pulled-back cycle selects that coefficient. If the padded
variety is a point use the unit. Degree zero on disconnected varieties
is the direct sum over components.

It follows that any cycle functional on a list of even degrees,
restricted to primitive factors, is recovered with the correct
scale. For a Lefschetz summand $h^j x$ multiply the testing cycle
by $h^j$ in that slot before pulling it back in \eqref{pad}. Use the
direct sum of these primitive objects for the ordinary Lefschetz
decomposition. This defines the normalized objects $H^{2i}(Y)(i)$
in the category, including degrees above the middle. To see the
codimension explicitly, if the inputs have degrees $2a_i$ on
$e_i$-folds, test against a cycle of codimension $\sum(e_i-a_i)$.
Replacing $a_i$ by $a_i-j_i$ on the primitive inputs raises this
codimension by $\sum j_i$. After padding it equals half the dimension
of the padded product. Thus every such pairing is among our tests.

The diagonal pairing between complementary degrees is perfect as
seen in one realization, so duality converts these functionals into
cycle tensors in every list of normalized even slots. Explicitly put
$C_{Y,a}=H^{2a}(Y)(a)$ and $e_i=\dim Y_i$. For a cycle on
$\prod_i Y_i$ of codimension $\sum_i a_i$, apply the recovered
functional to $\bigotimes_i C_{Y_i,e_i-a_i}$. Its dual under
the complementary diagonal pairings is a vector
$\unit\to\bigotimes_i C_{Y_i,a_i}$. Pairing with every complementary
tensor identifies the vector with the prescribed K\"unneth component
at each prime. All legs are even. This includes
diagonals with two different choices of model and diagonals with
one side viewed as a single variety and the other as several slots.
Consequently the comparisons between choices exist and satisfy the
cocycle identities by faithfulness. This statement concerns even
slots only. A product variety in even degree can have odd factors
in its K\"unneth decomposition, which we recover in \secname{s:odd}.

\section{Recovering the marked characters}\label{s:band}

Let $\calC_0$ be the full rigid subcategory generated by the normalized
even objects just recovered, with direct sums and summands. We identify
the band of its gerbe of fibre functors, including the maps on bands
at every place. Put $\Lambda$ equal to the group, written additively,
of algebraic numbers of absolute value one in every complex embedding
and units away from $p$, modulo roots of unity. This group is torsion
free and uniquely divisible. An eigenvalue $\alpha$ over residue
degree $f$ defines the germ $[\alpha^{1/f}]$. This convention is
unchanged by finite extension.

\subsection{Rational Frobenius operators}

The geometric arrows after Lemma~\ref{coord} on each finite family
in $\calC_0$ are all maps preserving these germs. Indeed $N=0$ and
the normalized powers are semisimple. The eigenvalues have the indicated
absolute values and unit conditions by purity and duality on smooth
projective special varieties. We now check the rational identification
of the labels. For a common model over $\F_{p^f}$ take the graph of its
$p^f$-power Frobenius, in the pullback convention. Its degree $2a$
action, multiplied by $p^{-fa}$, is a rational endomorphism of the
normalized object by \secname{s:recover}. The scalar matters because
a graph acting on a constant Tate twist by itself does not apply the
Tate Frobenius. At $\ell_0$ the normalized action is that of geometric
Frobenius. At $p$ it is the linear $\ph^f$ on the finite unramified
model of the twisted module, extended linearly afterwards. Both
identifications agree with the stabilized powers on the constructed
objects by equivariance of $g_i$ and \eqref{pad}.

Take a higher common power so that equal germs on the finite family
have equal eigenvalues. On tensor products and duals use products
and inverse transposes, and increase the power for a summand until
its projector commutes. The spectral projectors on each object over
$\overline{\Q}$ are polynomials in a rational categorical endomorphism.
They separate the germs, so $\sigma$ sends the projector at $\lambda$
to that at $\sigma\lambda$. In particular a Galois-stable subset of
a finite support gives a rational projector.

Over $\overline{\Q}$ there is a simple line for each occurring label.
Indeed the endomorphism algebras split there, and after extension
to an algebraically closed local coefficient field their primitive
idempotents have rank one by the full geometric Hom calculation.
The same calculation identifies isomorphisms of lines and their
products. One may choose a fibre on any finitely generated group
of labels by choosing the lines on a free basis and using ordinary
symmetry and duality. Along a countable exhaustion the choices can
be made compatible, since comparisons of fibres at each finite stage
form torus torsors over an algebraically closed field and characters
into its multiplicative group extend from subgroups. The geometric
automorphisms of the fibre thus have the group of occurring labels
as character module, with the Galois action just computed.

\subsection{Every weight-zero germ occurs}

\begin{lemma}\label{realizelabel}
Every $\nu\in\Lambda$ occurs in the normalized primitive middle
of a smooth projective even-dimensional variety with an integral
ample polarization.
\end{lemma}
\begin{proof}
Represent $\nu$ by $\gamma$. Choose $b>0$ with
$\pi=p^b\gamma$ integral. Such an integer exists since $\gamma$
is a unit away from $p$. All conjugates of $\pi$ have absolute
value $p^b$. By Honda--Tate \cite{HT}, $\pi$ occurs as a
Frobenius eigenvalue on $H^1$ of an abelian variety $A$ over
$\F_q$ with $q=p^{2b}$. Use pullback by the $q$-power
endomorphism, the transpose of its action on the Tate module.
Take a nonzero eigenvector $u$ at the auxiliary prime over
geometric coefficients.

Let $B=A^{2b}$ and $g=\dim A$. Then $y=u^{\boxtimes 2b}$ is
nonzero on $B$ by K\"unneth since the copies are on separate factors.
In $H^{2b}(B)(b)$ its eigenvalue is
$q^{-b}\pi^{2b}=\gamma^{2b}$, so its label is precisely $\nu$.
For the sum polarization $h$ put $s=2b(g-1)$. Each term in
$h^{s+1}y$ has a factor with at least $g$ powers of its ample
class and hence vanishes. Thus $y$ is primitive. Apply
\eqref{pad} with $B\times\PP^s$ to get a nonzero primitive
middle class with the same label. The rational normalized
Frobenius and its geometric projectors transport the occurrence
to the split category. Only the even groups of the product have
been used globally, so no construction of odd cohomology has
been assumed.
\end{proof}

Consequently the band of $\calC_0$ has character module $\Lambda$.
For the valuation description, place any representative in
a Galois CM field $L$ containing an imaginary quadratic field
split at $p$. Complex conjugation acts on every conjugate of
the representative by inversion, hence centrally on their normal
closure. One may adjoin a root of $T^2-T+p$, which provides
the required imaginary quadratic field even at $p=2$.
The valuations $s_w$ at $w\mid p$ normalized by $v_w(p)=1$
satisfy $s_{\bar w}=-s_w$ with distinct conjugate places. They
determine the germ, since an algebraic unit all of whose complex
absolute values are one is a root of unity.

\subsection{Localizations and the real fibre}

For a germ of weight $a$ represented by $\alpha$ over residue degree
$f$, the character on a sufficiently large Galois CM layer $L$
of the global Kottwitz protorus is
\begin{equation}\label{character}
 \sum_{w\mid p}[L_w:\Q_p]\frac{v_w(\alpha)}{f}\,[w]
        -a\sum_{w\mid\infty}[w] .
\end{equation}
This is the convention of \cite[(14.11)]{Iak}. The sum of the
coefficients is zero by the product formula. Enlargement, for instance
by a suitable extension of local degrees, makes them integral. The
transition rule multiplies by local degrees above each place.
At a finite place the corresponding slope is the coefficient divided
by the local degree, in the isocrystal convention of \cite[\S7]{Iak}.
At infinity we index the character $-a$ by the degree $a$.

\paragraph{A convention check.}
Here is a direct check of both local normalizations. In the local
band prescription of \cite[(12.18)--(12.20)]{Iak}, evaluation
first takes the coefficient at the marked place. The transition
on finite unramified layers then identifies the character $m$
at degree $n$ with $m/n$. Take arithmetic Frobenius $\sigma$
on such a layer at $p$ and the character $\chi(\sigma)=1/n$
in $\Q/\Z$. With the invariant normalized as in
\cite[III, Prop.\ 3.6 and Lemma 3.7]{CFT},
$\operatorname{inv}(p\cup\delta\chi)=1/n$. This is the local
fundamental class. The carry cocycle of $\delta\chi$ gives a
lift with $\widetilde\sigma^{\,n}=p$. A different lift changes
this power by a norm, so the equality is a choice of lift.
In the weight-$m$ representation the semilinear operator has
$n$-th power $p^m$ on the finite model, giving slope $+m/n$.
This also computes the restriction from a ramified layer by the
common rational character coordinate. Over the reals the analogous
fundamental extension is generated over $\C^\times$ by a lift of
conjugation acting by conjugation and squaring to $-1$. Thus
character $-a$ gives square $(-1)^a$. We use the grading by $a$,
as allowed by the description in \cite[Constr.\ 9.3]{Sch}.

On our side let $A$ be the linear extension of $\ph^f$ from an
unramified model of degree $f$. In model coordinates on $\Kbar$
we have $\ph^f=A\sigma^f$. The linear $A$ commutes with $\ph$,
so preserves the slope summands, as then does $\sigma^f$.
On a slope-$s$ summand the isocrystal normal form bounds the
operator norms of $\ph^{fr}$ and $\ph^{-fr}$ by constants times
$p^{-frs}$ and $p^{frs}$ for sufficiently divisible positive $r$.
Use any fixed sup norm in model coordinates. Since $\sigma^{fr}$
is isometric and preserves the summand, these are also bounds
for $A^r$ and $A^{-r}$. Hence each eigenvalue $\alpha$ there has
$v_p(\alpha)=fs$. The geometric projector for $\alpha$ therefore
lies in this one slope. We have not treated a projector with
arbitrary scalar coefficients as a map already defined over the
finite unramified model.

Take the full Kottwitz subcategory $\calK_0$ supported on the image
of the weight-zero characters \eqref{character}. Its band is
identified with that of $\calC_0$ since these characters inject and
give the character group of the quotient band. At $p$, on the chosen
embedding, the slope calculated in $\calC_0$ is $v_p(\alpha)/f$
on the specific spectral projector, by the comparison with the
linear power on the finite unramified model. Thus it agrees on each
character with the map for $\calK_0$. An unordered slope list would
not suffice. For example take $p=5$, $f=3$ and
$\alpha=(2+\sqrt{-1})/(2-\sqrt{-1})$. The two slopes are
$1/3,-1/3$. Adjoining the real cubic subfield of the seventh
cyclotomic field supplies degree three at these places, since $5$
has order three modulo sign modulo seven. The two coefficients in
\eqref{character} are $1,-1$. Interchanging them preserves the slope
list while changing the map on the marked characters. Indeed $5$
and $5^{-1}$ are distinct modulo norms from the unramified cubic
extension, by valuation. At other finite
places both local functors have zero band map.

For infinity choose a complex graded fibre of $\calC_0$. There is
a tensor antilinear comparison $J_0$ with its conjugate, first for
finite free groups of labels, then compatibly along the exhaustion by
extension of characters into $\C^\times$. It interchanges $\lambda$
and $-\lambda$. The character $a=J_0^2$ satisfies
$a(-\lambda)=\overline{a(\lambda)}=a(\lambda)^{-1}$. Set
$b(\lambda)=a(\lambda/2)^{-1}$ by unique divisibility. Then on the
$\lambda$-summand
\[
  (bJ_0)^2=b(\lambda)\overline{b(-\lambda)}a(\lambda)=1 .
\]
This gives a real fibre and hence the zero local band map also at
infinity on this normalized subcategory.

\section{Global comparison with compatible local functors}\label{s:glue}

The classification of the gerbes is classical. Our task is to
choose a comparison inducing the prescribed local functors on
the union of the finite levels. For the distinction between
finite-level equality and a compatible family, see Milne
\cite[Thm.\ 6.3, Rem.\ 6.4 and pp.\ 37--38]{Mil}, including
the inverse-limit issue for cohomology in degree two.
We give the argument for the particular character lattices
and local isomorphisms here. Use the usual comparison of
gerbes with commutative band \cite[\S\S5--6]{Mil}.
At a finite level the group
of classes is $H^2$ of the band. When two maps have the same band
map, the sheaf of their isomorphisms is a torsor under the target
band. This follows after local trivialization, with descent since
that band is commutative.

Take a cofinal increasing sequence of Galois CM fields $L_j$ containing
the fixed imaginary quadratic field split at $p$. This tower is separate
from the fields $F_j$ used for geometry. In the valuation description
take the finite free lattices
\[
  \Lambda_j=\{s:\{w\mid p\text{ in }L_j\}\to (2^j j!)^{-1}\Z
                                      \mid s_{\bar w}=-s_w\}.
\]
Every such pattern occurs in $\Lambda$. Principalize a multiple of
the corresponding fractional ideal, divide its generator by its
conjugate and extract an appropriate root. The result has the required
valuations and absolute values. The union is $\Lambda$. The subcategories
supported on $\Lambda_j$ exhaust the two categories and have full
character group $\Lambda_j$ by the rational support projectors of
\secname{s:band} and the same description of the split Kottwitz
category.

Let $T_j$ be the torus of character group $\Lambda_j$. Let $D_j$ be
the fixed field of a $p$-adic decomposition group in $L_j$. It is
CM since central conjugation is not in this subgroup. Its embeddings
index the $p$-adic places of $L_j$. The quotient of the integral
functions on these embeddings by the functions constant on conjugate
pairs identifies with the antisymmetric functions by $u\mapsto
u-\bar u$. On rescaling the lattice this gives
\[
 T_j\simeq\ker\left(\operatorname{Res}_{D_j/\Q}\Gm
              \xrightarrow{\mathrm{Norm}}
                     \operatorname{Res}_{D_j^+/\Q}\Gm\right).
\]
There are three consequences.
\begin{enumerate}
\item $H^2(\Q,T_j)$ injects into the product over all completions.
Indeed by Hilbert 90 it embeds into the Brauer group of $D_j$, for
which the assertion is the Brauer local-global theorem.
\item Globally and locally $H^1(-,T_j)$ is killed by two, by the
norm sequence. The transition $r_j:T_{j+1}\to T_j$ factors through
multiplication by two, because the inclusion on characters does.
Thus its induced maps on these $H^1$ groups are zero.
\item $C_j=T_j(\A)/T_j(\Q)$ is compact Hausdorff. The map
$x\mapsto x/\bar x$ is onto on adeles by local Hilbert 90, using
unit lifts at almost all places. The idele norm of a lift can be made
one by multiplying by an idele from $D_j^+$ at infinity. Therefore
the compact norm-one idele class group of $D_j$ maps onto $C_j$.
The rational points are closed by the embedding in the ideles.
\end{enumerate}

At every place each of the two finite gerbes has a map to it from
the same local coefficient gerbe, with identical band map by
\secname{s:band}. Their two local classes are pushouts of the same
class. The first consequence gives global equality, hence a
band-preserving equivalence at level $j$. Its possible isomorphism
classes form a torsor under $H^1(\Q,T_j)$ and its automorphisms are
$T_j(\Q)$. The image of the choices one level higher consists of a
single class by the second consequence. Choose $E_j$ from that image
at every level. The restrictions of $E_{j+1}$ are then isomorphic
to $E_j$. Choose adjacent transition isomorphisms. The local difference
class for each $E_j$ is likewise the image of the difference class one
level higher, hence zero. Choose provisional local comparisons.

Write their transition discrepancies at place $v$ as
$d_{v,j}\in T_j(\Q_v)$, with orientation such that modifying global
transitions by $t_j$ and local comparisons by $u_{v,j}$ requires
\begin{equation}\label{adjust}
          d_{v,j}=t_j u_{v,j}\,r_j(u_{v,j+1})^{-1}.
\end{equation}
We are free to change \emph{both} collections of choices.
First arrange trivial discrepancies through a level $N_v$ at each
finite place, with $N_v$ tending to infinity with $v$. Choose the
comparison at $N_v+1$ and proceed downwards. This requires no
surjectivity on local points. Each resulting $d_j$ is an adele
trivial outside a finite set.

In the product of the compact spaces $C_j$ impose
\[
                  \bar d_j=\bar u_j\,r_j(\bar u_{j+1})^{-1}.
\]
These are closed conditions. Every finite set is solvable by downward
recursion, so all are simultaneously solvable. Lift the solutions
to adelic points and absorb the remaining discrepancies in
$t_j\in T_j(\Q)$. This solves \eqref{adjust}. Adjacent isomorphisms
compose along the sequence. Taking the union, with the corrected
comparisons, gives a tensor equivalence
\[
                 \calC_0 \simeq \calK_0
\]
with the specified local functors up to tensor isomorphism. The
argument does not fix a preassigned sequence of global transitions
or separately prescribed integral structures.

\section{The Tate line and odd cohomology}\label{s:odd}

The germ of $\sqrt p$ of weight one is Galois invariant. Its
character \eqref{character} pushes the Kottwitz gerbe to a
$\Gm$-gerbe with local invariants $1/2$ at $p$ and infinity and
zero elsewhere \cite[Prop.\ 12.1 and \S12.6]{Iak}. This is the
Brauer class of the endomorphism algebra of a supersingular elliptic
curve $E$ over $\overline{\F}_p$. Let $W_E$ be the corresponding
rank-two simple object and choose its action by
$D=\End^0(E)^{\op}$, using pullback. The opposite algebra has the
same Brauer class. Define
\[
       \TT=\bigwedge\nolimits^2 W_E,\qquad
       \beta:W_E\otimes W_E\to\TT
\]
with the ordinary coefficient symmetry. At every finite place
identify $W_E$ with $H^1(E)$ respecting $D$. Away from $p$ this is
the two-dimensional matrix module. At $p$ it is the simple slope
$1/2$ isocrystal and one adjusts the action by Skolem--Noether.
The elliptic trace identifies $\TT$ with the cohomological Tate
line $\Q(-1)$. At infinity $W_E$ is quaternionic in odd degree.

Undo the normalization on every even degree $2i$ by tensoring with
$\TT^i$. Denote the resulting objects by $H^{2i}(X)$. Every
even-to-even algebraic correspondence is available using the diagonal
pairings. Let $U$ be the summand of $H^{2i}(X\times E)$ cut out
by the elliptic middle projector, the diagonal minus the two point
projectors for the origin. Its local identifications are
$H^{2i-1}(X)\otimes H^1(E)$ and its $D$-action is defined by the
even correspondences on this product. Put
\begin{equation}\label{morita}
          H^{2i-1}(X)=\HH_D(W_E,U).
\end{equation}
Use the equalizer for a rational basis of $D$. Evaluation gives an
isomorphism $H^{2i-1}(X)\otimes W_E\simeq U$ by matrix units after
one faithful splitting realization. At each finite place, the map
$x\mapsto (w\mapsto x\otimes w)$ after the chosen identification
of $W_E$ supplies the actual identification of the odd term.
Thus no odd projector of $X$ has been assumed.

\subsection{Signs and contraction}

Use the inverse pairing tensor $c:\TT\to W_E\otimes W_E$ with the
convention that contracting an input with the first leg gives that
input on the second leg. In a split basis $e,f$ with $t=e\wedge f$
this gives
\begin{equation}\label{contraction}
          c(t)=f\otimes e-e\otimes f,\qquad \beta c=-2\,1_{\TT}.
\end{equation}
This is the actual middle component of the elliptic diagonal, since
$p_{2*}(p_1^*x\cup[\Delta_E])=x$. The transforms $(d\otimes1)c$
for a basis $d$ of $D$ span the four coordinates after splitting.
Their separate contractions are $-\operatorname{Trd}(d)$ by the
same formula. A nonzero trace-zero quaternion therefore cannot be
inserted and cancelled by just dividing by $-2$. We use only the
identity tensor in \eqref{contraction} for cancellation.

At $p$, \eqref{morita} uses the internal Hom, with Frobenius
$f\mapsto\ph_U f\ph_{W_E}^{-1}$, before taking the equalizer for
the $D$-action. The underlying vectors are all $D$-linear maps.
One must not take just the Frobenius-fixed maps here.

\paragraph{Consistency on the auxiliary curve.}
Let $O$ denote \eqref{morita} for $X=E$, $i=1$, and $U_E$
the corresponding summand. The projected diagonal of $E$, a
class on the single variety $E\times E$, already gives a rational
map $\delta:\TT\to U_E$. The isomorphism
\[
  \Hom(W_E,O)\longrightarrow\Hom(\TT,U_E),\qquad
           b\longmapsto {\rm ev}\,(b\otimes 1)c
\]
is the combination of the perfect alternating pairing and
Morita evaluation. The preimage of $\delta$ is the chosen elliptic
identification at every finite place. Indeed, in the local comparisons both
$\delta$ and $c$ are the middle diagonal, and contraction with the
first leg determines the map uniquely. Hence this preimage is an
isomorphism. The use of $E$ in constructing its own odd cohomology
is consistent with all comparisons, including the Tate determinant.

Take a cycle of codimension $q$ on $\prod_i X_i$ and a multidegree
$(r_i)$ of total $2q$. Pair its $2h$ odd slots in their order.
Use an auxiliary elliptic factor in each odd slot, and take the
external product with $h$ projected elliptic diagonals on the
successive auxiliary pairs. Group each auxiliary factor next to
its original slot. The desired component now has even degrees
$r_i+(r_i\bmod 2)$ on the resulting factors. It is an available
even-slot cycle tensor of codimension $q+h$. The elliptic bidegrees
$(1,1)$ force the residual degrees on the original slots. Each
enlarged term lies in its summand $U$ by faithful realization.
Undo evaluation in \eqref{morita} and undo the grouping with graded
interchanges. For this order the interleaving sign is
$(-1)^{\binom{2h}{2}}=(-1)^h$ and the inverse permutation contributes
the same sign. The result at every finite place is exactly the original
component tensored with $c^{\otimes h}$. Contract the auxiliary pairs
with $\beta^{\otimes h}$, divide by $(-2)^h$ and cancel the invertible
factor $\TT^h$. This gives the desired arrow
\[
               \TT^q\longrightarrow\bigotimes_i H^{r_i}(X_i).
\]
All divisions are in characteristic zero, including when $p=2$.

\begin{proof}[Conclusion of Theorem~\ref{main} under (S)]
Explicitly, the component of the diagonal
$\TT^d\to H^{2d-i}(X)\otimes H^i(X)$ is invertible when read
as a map $H^{2d-i}(X)^\vee\otimes\TT^d\to H^i(X)$. Its inverse
determines the pairing $P_i$ in the order
\[
 \Delta_{2d-i,i}(t)=\sum_j a_j\otimes b_j
    \quad\Longrightarrow\quad
 \sum_j P_i(x,a_j)\otimes b_j=t\otimes x.
\]
Thus a codimension-$q$ correspondence on $X\times Y$ induces
$\TT^{q-d}\otimes H^i(X)\to H^{i+2(q-d)}(Y)$.
For K\"unneth use the diagonal of $X\times Y$ in the three
slots $X,Y,X\times Y$. With inputs of degrees $r,s$ the second
input crosses the first complementary leg, giving the factor
$(-1)^{s(2d-r)}=(-1)^{rs}$. This is exactly the product sign
in the usual K\"unneth formula. Pulling back along the diagonal
gives cup product.

The diagonal components yield perfect pairings in every degree by
faithfulness. Graphs, diagonals with grouped slots, small diagonals
and cycle classes now give pullbacks, K\"unneth maps, products, traces
and units. The corresponding identities, including graded commutativity,
can all be checked in one faithful realization. The comparisons at
the finite places were constructed for the actual tensors, so all
these maps have the required localizations. At infinity the normalized
even part has the real fibre above. Tensoring by $\TT^i$ gives
degree $2i$, and \eqref{morita} gives degree $2i-1$ with antilinear
square $-1$. Thus restriction is a real Kottwitz-valued Weil theory.
Semisimplicity of the linear powers on even cohomology follows by
Lemma~\ref{top}, \eqref{pad} and Lefschetz decomposition. For odd
degrees the product with the elliptic middle is an even summand.
An invertible operator with a nontrivial unipotent Jordan part cannot
become semisimple by tensoring with a nonzero invertible operator,
as is seen on a tensor with an eigenline of the latter. This proves
the remaining assertion.
\end{proof}

\section{Specialization into crystalline periods}\label{s:period}

For the absolute specialization problem compare Chiarellotto
\cite{Chi} and Wu \cite[Prop.\ 1.1]{Wu}. We need a map for a
relative group whose projection agrees with a \emph{fixed}
proper map for every test. We give the construction on a
diagram, using Berthelot \cite{Bert} and Beilinson \cite{Beil}.
Only a map into crystalline periods is required. Neither the
surjectivity of this map nor an identification of the entire
relative semistable module enters the argument.

\begin{proposition}\label{close}
Let $k$ be a finite field, $W=W(k)$, $K=W[1/p]$. Take a
projective strictly semistable model over $W$ and a transverse
horizontal union as in \secname{s:spec}. Write
$C=H^d_{\et}(Y_{\bar K},B_{\bar K};\Q_p)$ and
$V=H^d_{\et}(Y_{\bar K};\Q_p)$. There is a $K$-linear
Frobenius-equivariant map
\begin{equation}\label{closedspec}
 H^d_{\rg}(Y_0,B_0/K)\longrightarrow
 \Dcris{}_K(C)=\ker(N\mid\Dst{}_K(C))
\end{equation}
whose composite with projection to $\Dst{}_K(V)$ is the
ordinary projection followed by the proper specialization.
The proper maps are compatible with model pullbacks, products
and unramified extension. Their common Tate normalization
preserves the extending classes used here.
\end{proposition}

\subsection{One finite diagram}

Write $\calY_I$ for the intersection of the cuts indexed by a subset
$I$, with $\calY_\varnothing=\calY$. Give each model its vertical
log structure only. By transversality the inclusions are strict for
these log structures. Write $Z_I$ for the underlying special fibre
and $Z_I^\times$ for that fibre with the induced log structure.
It is proper log smooth of Cartier type over
$s=(\Spec k,\mathbb N\to0)$, by the semistable chart with the
diagonal $\mathbb N\to\mathbb N^r$ and the remaining smooth
coordinates. Since $K$ is unramified, the base log scheme modulo
$p$ is precisely $s$.

For cochains on the diagram use the total fibre
\[
  \mathcal T(C_I)=\operatorname{fib}\left(
   C_\varnothing\to\operatorname{holim}_{I\ne\varnothing} C_I\right).
\]
Its alternating presentation has $C_\varnothing$ in degree zero
and $\bigoplus_{|I|=a}C_I$ in degree $a$. Use derived functors on
diagrams of sheaves, or finite homotopy limits of the cochains,
before passage to homotopy categories. This totalization is exact
and preserves objectwise quasi-isomorphisms. The proper closed cover
computes the usual relative cochains by this total fibre in rigid and
\'etale cohomology, by proper descent or localization in the former
case and the stalk resolution in the latter. No such descent for
ordinary crystalline cohomology on a singular union is required.

For instance, on a common formal affine frame the tubes of a finite
closed cover give an admissible cover of the tube of its union.
Indeed let $J_i$ be the ideals of the $h$ pieces. On the closed
subtube where $|f|^q\le |p|$ for the ideal of the union, the
product of the $h$ maxima of $|g_i|^q$ over generators of the
$J_i$ is at most $|p|$, by the product ideal inclusion.
Thus the $h$ closed subtubes defined with exponent $hq$ cover
it after restriction. These give finite affinoid refinements
on the usual exhaustion as $q\to\infty$. Intersections of the
open tubes are the tubes of intersections. This supplies the
closed-cover calculation also for the proper special strata.

\subsection{A map of cochains on the special side}

Embed all the $Z_I$ into one smooth formal frame
$\mathfrak P=\widehat{\PP}^M_W$ by embedding $Y_0$ in projective
space. Use the same lift of Frobenius throughout, given by Witt
Frobenius and raising the homogeneous coordinates to their $p$-th
powers. Absolute Frobenius preserves all the special members.

For each such $Z$ use the natural comparison
\begin{equation}\label{riglog}
 R\Gamma_{\rg}(Z/K)\longrightarrow R\Gamma_{\rm crys}(Z/W)_{\Q}.
\end{equation}
We specify this map on diagrams.
For proper $Z$ use the de Rham cochains of its open tube
in $\mathfrak P$. On a formal affine $\operatorname{Spf}A$
let $J=(f_1,\ldots,f_b)$ be the ideal cutting out $Z$, including
$p$. Write $D_n$ for the ordinary divided-power envelope modulo
$p^n$, with the canonical divided powers on $p$. Put
$\widehat D=\varprojlim_n D_n$. The projection to the zeroth
neighbourhood in \cite[Prop.\ 4.5, (4.5.1) and Thm.\ 4.7]{Bert}
has the following description. Restrict to the closed domain
$|f_i|^p\le |p|$ for every $i$. Use the algebra map
\begin{equation}\label{tubeformula}
 \big(A\langle T_1,\ldots,T_b\rangle/(pT_i-f_i^p)_i\big)[1/p]
 \longrightarrow \widehat D[1/p],\qquad
 T_i\longmapsto(p-1)!\,\gamma_p(f_i).
\end{equation}
Before inverting $p$, the defining relation holds by the
divided-power identity $p!\gamma_p(f)=f^p$, and restricted series
can be evaluated modulo each $p^n$. The image has differential
$f_i^{p-1}df_i$ in the divided-power connection. Thus tensoring with
the continuous ambient forms gives a map of differential graded
algebras. This is not a de Rham calculation on the singular scheme.

If a frame map takes $f$ to $\sum_j a_jg_j$ in another such ideal,
the substitution for $f^p/p$ is represented integrally by
\[
  \sum_j a_j^p T'_j+
    \sum_{\substack{|\nu|=p\\\nu_j<p\ \forall j}}
         \frac{(p-1)!}{\prod_j \nu_j!}\,a^\nu g^\nu .
\]
Under \eqref{tubeformula} this is $(p-1)!\gamma_p(\sum_j a_jg_j)$
by divided-power addition. In particular no cancellation of $p$
in a singular envelope has been used. This proves independence
of generators and compatibility on overlaps and inclusions.

In particular, let $F$ be the common lift of Frobenius. Write
$F(f_i)=f_i^p+p h_i$ and include $p$ among the generators.
On the closed domain above one has $|F(f_i)|\le |p|$, so the
domain is stable. Use the preceding substitution with
$f_i^p=f_i^{p-1}f_i$ and with $h_i$ as the coefficient of $p$.
The two routes from $T_i$ to the envelope then give the same
element $(p-1)!\gamma_p(F(f_i))$ at each finite level. Together
with pullback on ambient forms this identifies the two semilinear
maps on the de Rham complexes. In Berthelot's notation
\eqref{tubeformula} is the arrow from the tube of index $m=1$
to the completed envelope of index $m-1=0$ in the proof of
\cite[Prop.\ 4.5]{Bert}. Restriction from the open tube followed
by this arrow is projection to the original special scheme in
the system of \cite[Thm.\ 4.7]{Bert}. Thus the Frobenius checked
here is the one on that projection.

For precision about cochains, take a common finite affine cover
with affine intersections. On the closed domains above use affinoid
acyclicity. On the divided-power side the finite-level crystalline
Poincar\'e resolution gives the \v{C}ech complexes
\[
  C_n(Z)=\operatorname{Tot}\check C\big(
       D_n\otimes\Omega^\bullet_n\big),\qquad
           \Omega^\bullet_n=\Omega^\bullet(\mathfrak P_n/W_n)
\]
where $\Omega^\bullet_n$ denotes the sheaves of ambient forms
and the tensor in each degree is over the ambient structure sheaf. The resolution
is functorial here. Its linearized forms on a thickening
$U\hookrightarrow T$ use the envelope of $U$ in
$T\times_{W_n}\mathfrak P_n$ by the graph. The maps of graph
envelopes, the augmentation and the differential are natural
for the maps of embedded schemes and reduction in $n$. Local
smooth lifts used to prove exactness, by contraction in the
divided-power differences of coordinates, are not used in the
maps. On affines this resolution computes the displayed sections
by the crystalline Poincar\'e lemma, as in the computation for
systems in \cite[\S4.7]{Bert}. One may therefore use the resolution
in the derived category of the entire diagram.

The transitions of $C_n$ are termwise surjective. Indeed
$D_{n+1}/p^n=D_n$ by the universal property since the ideal $p^n D_{n+1}$
is stable under the divided powers since $nj-v_p(j!)\ge n$ for
$j\ge1$. Thus its ordinary inverse limit computes the derived
limit. First take that limit, then invert $p$. The fixed radius
in \eqref{tubeformula} is independent of this limit. This gives
the desired cochain map to rational crystalline cochains.
For the proper operations, use product frames and the graph of
a map to compare any two frames. The frame projections give
the intrinsic rigid and crystalline identifications on the two
sides. Finite unramified scalar extension is finite free and
commutes with this construction. No isomorphism between rigid and
ordinary crystalline cohomology on singular $Z$ is required.

\subsection{The geometric pair and the period map}\label{direct}

For each vertex use the model over $\mathcal O_{\bar K}$ with
its vertical log structure, paired with its geometric generic
fibre, in the sense of \cite[\S2.2]{Beil}. In particular
the open in every pair is the \emph{whole} generic fibre
of the corresponding intersection. Each connected piece is
obtained by geometric base change of a semistable pair
over a finite extension. This is the full subcategory of
\cite[\S2.2(c)]{BeilD}. A model morphism induces the required
log morphism because pullback takes a regular function invertible
on the generic open to such a function
\cite[\S3.2]{BeilD}. This covers the product projections and
blowdowns, even when the log morphism is not strict.
Let $P_I$ be its
absolute log-crystalline complex with $p$ inverted. The log
reduction of this geometric pair modulo $p$ has a canonical
map to the ordinary scheme $Z_I$ with trivial log structure.
This uses that the original trait is unramified. It is a map
of log schemes even though the two underlying schemes need
not coincide. By \cite[\S\S1.5, 1.12]{Beil}, use the morphism
of log ringed crystalline topoi on the reductions modulo $p$,
for each coefficient level $p^n$, followed by homotopy
inverse limit. Pullback on absolute crystalline cochains gives
\[
 R\Gamma_{\rm crys}(Z_I/W)[1/p]\longrightarrow P_I .
\]
Indeed at finite level the base $W_n(k)$ is finite \'etale
over $\Z/p^n$. The residual structure on each divided-power
thickening lifts uniquely since the divided-power ideal is nil by
$x^m=m!\gamma_m(x)$ and one can work through finitely
generated nilpotent subideals. These lifts respect the standard
divided powers of $p$ and reduction. This identifies the
absolute scalar convention with the one over $W$, and the
structural Witt action with the one on the period ring.

Put $D_I=R\Gamma_{\et}(Y_{I,\bar K},\Q_p)$. Compose
\eqref{riglog} with this pullback and the crystalline period morphism.
\[
  R\Gamma_{\rg}(Z_I/K)\to
    R\Gamma_{\rm crys}(Z_I/W)[1/p]\to
    P_I\longrightarrow D_I\otimes_{\Q_p}B_{\rm cris}.
\]
The last arrow is the presheaf-to-sheaf morphism of
\cite[\S\S2.2--2.4]{Beil} followed by (3.1.1) there with
scalars extended to $B_{\rm cris}$. Its construction on the
diagram, including the two operator identities before taking
cohomology, is detailed in \secname{diagramperiod} below.
Only a map is needed at this point. It commutes with Frobenius
and Galois transport. The previous pullback has $G_K$-trivial
source and is equivariant because the projections to $Z_I$
are defined over the finite base. All arrows are formed on
the diagram, using finite levels before completion and
inverting $p$.

\subsection{Equivariance on the entire diagram}\label{diagramperiod}

In the derived category of this finite diagram there is
an isomorphism
\[
 P_\bullet\otimes_{B_{\rm cris}^+}^{\mathbf L} B_{\rm cris}
 \ \simeq\ D_\bullet\otimes_{\Q_p} B_{\rm cris}
\]
commuting with coefficient Frobenius and with every $g\in G_K$.
To see the diagram assertion, start with the actual complex of
presheaves on semistable pairs, as in \cite[\S2.3, n.\ 39]{Beil}.
Use the map to its $h$-sheafification followed by derived sections,
then the map to derived $p$-completion. The former map becomes
an equivalence after rationalization on our pairs by
\cite[\S2.5, Prop.\ (i)]{Beil}. For the latter use
\cite[(2.4.1)--(2.4.2)]{Beil}, formed with the structural maps
from constant crystalline coefficients modulo $p^n$, comparison
for torsion coefficients and derived inverse limit. Take completion
on the integral systems before inverting $p$. These are maps of
presheaf complexes or natural comparison zigzags. They commute
with the coefficient Frobenius, since the maps from constants
are structural maps, and with ground-field transport. The
composite is the crystalline period map of
\cite[(3.1.1)]{Beil}, with the indicated equivariances there.
Restrict this construction to the finite diagram, inverting
comparison quasi-isomorphisms in that diagram. The theorem of
\cite[\S3.2]{Beil} after inverting the period tests the resulting
map objectwise, which suffices for an isomorphism of diagrams.
No separate choice of an inverse at each intersection is made.

Here is the operator check for the diagram. Let $\mathcal P_n$
denote the sheafified crystalline complex modulo $p^n$.
The map from the constant coefficient $A_{{\rm crys},n}$ is pullback
of the scalar along the structure map. At presheaf level its value
$u_Z(a)=a\,1_Z$ satisfies
\[
  \Phi_Z u_Z=u_Z\ph_{A},\qquad
  g_Z u_Z=u_{gZ}\,g_{A}.
\]
The first equation follows from absolute Frobenius on the reduction,
the second from transport of the base. Both hold before taking
cohomology, naturally in $Z$. The Frobenius assertion uses the
endomorphism of the coefficient presheaf, with no Frobenius lift
required on the generic fibre. In \cite[\S2.3]{Beil} it is this
constant-to-$\mathcal P_n$ map which is a quasi-isomorphism after
$h$-sheafification. More explicitly, put
$D_{I,n}=R\Gamma_{\et}(Y_{I,\bar K},\Z/p^n)$ and let
$R\Gamma_h$ at vertex $I$ mean sections over $Y_{I,\bar K}$.
The finite-level comparison in \cite[(2.4.1)]{Beil} uses
\[
 R\Gamma_h(\mathcal P_n)
 \ \xleftarrow{\ \sim\ }
 R\Gamma_h(\underline{A_{{\rm crys},n}})
 \ \simeq
 D_{I,n}\otimes_{\Z/p^n}^{\mathbf L} A_{{\rm crys},n}.
\]
The left arrow is induced by $u$ and the right comparison
is the constant-torsion comparison of \cite[\S2.1]{Beil}.
Both are natural for every face and for reduction in $n$.
On the right, Frobenius acts on the last factor and Galois
transport on both factors. In particular the comparison does
not introduce a Frobenius on the generic variety.
Sheafification, derived sections, the unit to completion and
the derived limit preserve the two intertwining equations.
So does inversion of a comparison isomorphism in the category
of diagrams. This gives
$\rho\Phi=(1\otimes\ph_B)\rho$ and
$\rho g=(g_{\rm et}\otimes g_B)\rho$ there, with scalar changes
understood. This is stronger than commutation on individual
cohomology groups, which would not control the action on the
relative group.

\subsection{The relative map and the normalization}
Put $R_I=R\Gamma_{\rg}(Z_I/K)$ and let
$b_I:R_I\to D_I\otimes_{\Q_p}B_{\rm cris}$ be the composite
through ordinary and then geometric log-crystalline cochains
in \secname{direct}. Write $\pi$ for projection to the term
indexed by $\varnothing$ in the alternating presentation. We
obtain a commutative square before taking cohomology,
\[
\begin{array}{ccc}
 \mathcal T R_\bullet
   &\xrightarrow{\ \mathcal T b_\bullet\ }&
 (\mathcal T D_\bullet)\otimes_{\Q_p}B_{\rm cris}\\
 \big\downarrow{\scriptstyle\pi}&&
 \big\downarrow{\scriptstyle\pi\otimes 1}\\
 R_\varnothing&\xrightarrow{\quad b_\varnothing\quad}&
 D_\varnothing\otimes_{\Q_p}B_{\rm cris}.
\end{array}
\]
Indeed $\pi$ is natural for each map of complexes of diagrams,
and the same square survives inversion of each objectwise
quasi-isomorphism. Finite totalization commutes with the
displayed scalar extension. Both operator identities above
therefore hold for the top arrow, and both projections
intertwine the actions. The lower arrow uses only $\calY$
with its vertical log structure. Even if two sets of cuts
use different frames, the product-frame comparison for the
empty vertex identifies their lower arrows with the one
constructed without any cuts.

Take $H^d$ of this square. The rigid source has trivial
$G_K$-action, so equivariance puts the top image in
\[
  (C\otimes_{\Q_p}B_{\rm cris})^{G_K}
    =\Dcris{}_K(C).
\]
In particular no exactness of an invariant functor on a triangle
has been used. The right projection induces the map on periods
of the given $C\to V$. The comparison for the proper vertex
preserves cup products by the map of differential graded
algebras above, pullback on ringed sites, and the multiplicative
period map of \cite[\S\S2.5 and 3.1]{Beil}. Pullback by model
morphisms includes non-strict projections from the resolution
and the blowdown used in \secname{s:prod}. After an unramified
extension the geometric pair is unchanged. The two projections
to the ordinary special fibres commute with base change. On the
period side the invariants extend scalars by the descent in
Lemma~\ref{coord}. This is why the proper maps are fixed across
field enlargements in a test.

For normalization, first take a smooth proper lift over $W$
without cuts. Use its own formal completion as a smooth frame
to calculate the underlying map \eqref{riglog}. The ideal is
$(p)$, the closed domain is the whole generic fibre of the
frame, and the envelope has the prescribed divided powers on
$p$. Thus \eqref{riglog} is the usual smooth identification
via the same de Rham complex. This calculation requires no
global Frobenius lift on the model. The vertical log structure
is pulled back from the trait, so the relative log differentials
are the ordinary ones. On the geometric period thickening
crystalline pullback is base change of this complex, by
crystalline evaluation and base change
\cite[(1.11.1) and (1.18.1)]{Beil}. In particular the map
$b_\varnothing$ after extension to $B_{\rm cris}$ is the
smooth good-reduction comparison in the conventions of
\cite[\S2.5(i), \S\S3.1--3.2 and \S3.3(iii)]{Beil}. It is an isomorphism
there. Taking $G_K$-invariants on cohomology recovers the
crystalline comparison over $K$, since $B_{\rm cris}^{G_K}=K$.
For Proposition~\ref{close} we use this identification to fix
the Tate line.

In particular the projective-line hyperplane has nonzero image.
Its scalar relative to the \'etale hyperplane after the Tate twist
belongs to $\Q_p^\times$ by Frobenius and agrees on unramified
extension. Fix the Tate identification by this scalar and use its
tensor powers on both relative and proper maps. Equivalently
divide specialization in normalized degree $2a$ by its $a$-th power.
Restriction to a linear projective line identifies the
hyperplane generators in degree two on every positive-dimensional
projective space. Pullback thus gives the normalized formula
for relatively very ample bundles. Taking differences supplies
all extending first Chern classes. Apply the splitting principle
on the extending smooth ambient to get the required higher
classes. A nonzero ample power fixes the top trace on a smooth
connected fibre.

For clarity, on the two-branch model of Lemma~\ref{top} take
a relatively very ample bundle $\mathcal L$ with class $L$.
For $t$ large, $\mathcal O(D)\otimes\mathcal L^{\otimes t}$
is again relatively very ample. Subtract the class $tL$ after
pullback. The resulting class specializes to zero on the
generic fibre since the divisor is vertical. After multiplication
by $L^{n-1}$ the restrictions give the two opposite traces
$(-b_0,b_0)$ of Lemma~\ref{top}. Applying the same proper map
to $L^n$ then gives coefficient one on both traces. This
uses no comparison isomorphism on a singular special fibre.
This proves Proposition~\ref{close}.\hfill$\square$

\paragraph{Conclusion of the two-input form.}
On the kernel in \eqref{weightrel}, invert the indicated
weight-$d$ isomorphism, apply \eqref{closedspec} and make
the common Tate twist. The square gives the required lift
to $\ker N_{C_Y}$ with exactly the fixed proper projection.
Proper semistability follows from the semistable comparison
cited in \secname{s:tower}. This proves (S) and completes
the deduction of Theorem~\ref{main} from (I) and (T).

\section{The geometric specialization itself}\label{s:branch}

The diagonal transfer suffices for Theorem~\ref{main}. We now
return to a first model and ask for more. Its local geometric map
$u_X$ lands in $R_X$, whereas the global comparison of
Proposition~\ref{transfer} only uses its projection to a quotient.
A priori maps to the kernel of that quotient could vary freely from
prime to prime.

For a fixed choice of the arithmetic structure, work in the
semisimple category generated by the $W$ after Lemma~\ref{block}.
It contains the recovered category $\calC_0$ as a full subcategory.
We can now use cohomology and cycle maps of all smooth projective
special strata. In normalized degree $n$ put
\[
 K_D=\ker h\cap\ker j_D^*,\qquad K_E=\ker H\cap\ker j_E^*,
 \qquad K^\circ=K_D\oplus K_E .
\]
These are rational subobjects of the respective middle groups.
Use $L_1|_G$ to define $P_G$ for $G=D,E$. Then $K_G\subset P_G$,
and both cut classes kill each of the two spaces. On $D$ we can
equivalently use $\ker h\cap\ker\xi$, by the injectivity of
$j_{D*}$ in degree $n$ on $F_0$.

Write $\mathcal M$ for the matching subspace of
$H^n(D)(m)\oplus H^n(E)(m)$ and
\[
  \mathcal L_\partial=\{(j_{D*}v,-j_{E*}v):
                          v\in H^{n-2}(F_0)(m-1)\}.
\]
It is the radical of the sum form on $\mathcal M$. Put
\[
   \mathcal M_0=\{(d,e)\in\mathcal M:L_1|_D\,d=0\},\qquad
   \mathcal M_{\rm prim}=\mathcal M\cap(P_D\oplus P_E).
\]
In particular $K^\circ\subset\mathcal M_{\rm prim}\subset\mathcal M_0$.

\begin{theorem}[Simultaneous specialization on the entire middle weight]\label{branches}
Assume \textup{(I)} and \textup{(T)}. On every first model of
\secname{s:model}, specialization of the
matching tuples is the realization at every finite place, including
$p$, of a single rational arrow. Its kernel is $\mathcal L_\partial$.
It induces an isometry
\[
   \sigma:\mathcal M/\mathcal L_\partial
                \simeq \mathcal M_0\xrightarrow{\ \sim\ } W.
\]
It identifies $\mathcal M_{\rm prim}$ with the primitive part
of $W$, and $K^\circ$ with $R_X$. In particular
$u_Xg_X^{-1}:A_X\to R_X$ is the realization of one rational
section of $q_X$. For all sufficiently large $d_0$ the forms
on $K^\circ$ and $R_X$ are nondegenerate. No real positivity
input is needed.
\end{theorem}

The middle weight here is the weight $n$ of the special fibre before
twisting. There is no assertion identifying all lower weights of a
singular fibre or all monodromy strings on the generic side.

\subsection{Local isometries before their comparison}

First, $\mathcal M=\mathcal L_\partial\oplus\mathcal M_0$.
Indeed $\mathcal M^\perp=\mathcal L_\partial\subset\mathcal M$
by duality and the opposite normal bundles. The composite
\[
 H^{n-2}(F_0)\xrightarrow{L_1|_{F_0}}H^n(F_0)
              \xrightarrow{j_{D*}}H^{n+2}(D)
\]
is an isomorphism by hard Lefschetz and the dual of the restriction
isomorphism in \secname{s:model}, with twists suppressed. Thus one
can make the $D$ entry primitive by subtracting a unique element
of $\mathcal L_\partial$.

Every local specialization of $\mathcal M$ has image in $W$.
Here one must justify the assertion at $p$ without assuming the
invariant cycle theorem there. In fact
\[
                      J(\mathcal M,(1-w)V)=0 .
\]
To see this, $\mathcal M$ is now a rational object of normalized
weight zero with $N=0$. At $\ell_0$ any arrow to $V$ therefore
lands in $W$ by Lemma~\ref{wt0}. The displayed vanishing is
rational by faithfulness, so holds after every scalar extension.
At any coefficient, the actual specialization is an equivariant
map on the local space, by the finite-level comparisons of
\secname{s:recover} and \eqref{match}. Hence its component in
$(1-w)V$ belongs to this zero space by Lemma~\ref{coord} and
the geometric Hom calculation. We have used local equivariance
here, without presupposing a common rational specialization.

By the two-branch trace in Lemma~\ref{top}, each local map pulls
back the pairing to the sum form. Its restriction to
$\mathcal M_0$ is therefore injective. This space already has
the dimension of $W$, by the auxiliary calculation in
Lemma~\ref{wt0}. Consequently the maps induce isometries
$\sigma_v:\mathcal M_0\to W$ and kill precisely
$\mathcal L_\partial$. On $K^\circ$ both cuts vanish. By
relative lifting the image lies in $R_X$, and equality follows
by dimensions from the unique representatives following
Lemma~\ref{nec} at $\ell_0$.

Let $W_{\rm prim}$ denote the primitive subspace for $L_1|_S$.
Its complement in $W$ is the space of $H z$ with
$z\in H^{n-2}(P)$, by weak and hard Lefschetz on the smooth
generic model. These two summands are rational. Indeed the
displayed ambient classes come from extending algebraic cycles
and give arrows from the unit into $W$, with a perfect
pairing. To compute the geometric specialization on this complement,
restrict the extending classes to the two
branches and project along $\mathcal L_\partial$ to $\mathcal M_0$.

We have $\sigma_v^{-1}W_{\rm prim}=\mathcal M_{\rm prim}$.
The inclusion from right to left follows by the projection
formula on the two branches. Conversely let $(d,e)\in\mathcal M_0$
specialize to a primitive class. Test $L_1|_E\,e$ first against the
restrictions from $H^{n-2}(P)$. The pairings on $S$ and $D$
are both zero, so the pairings on $E$ vanish. For the other
tests $j_{E*}H^{n-4}(F_0)$ the result follows from matching
and $L_1|_D\,d=0$. These span all the tests by \secname{s:model}.
Thus $e\in P_E$, as required.

\subsection{The two pairings}
First check nondegeneracy at $\ell_0$. On $D$, the orthogonal of
$K_D$ is the sum of the images of $\xi,h$ on $H^{n-2}(D)$.
Adjoining $b^*P_X$ to this sum gives precisely the restriction
of $H^n(\calU)$, by the bundle formula, weak Lefschetz below
degree $n$ and the Lefschetz decomposition on $X$. The restriction
has perfect pairing, by hard Lefschetz for $A^c$ on $\calU$.
The added summand is orthogonal and perfect by degree one.
This proves the assertion on $D$.

On $E$ the orthogonal of $K_E$ is spanned by the two lists
\[
  j_{E*}H^{n-2}(F_0), \qquad
          (Hz)|_E\quad(z\in H^{n-2}(P)).
\]
Indeed, multiplication by $H$ on the other generators of
$H^{n-2}(E)$ contributes to the first list. Lift the boundary
arguments to $T$ by weak Lefschetz. Their pairing is
\[
        -\int_T \xi A^c xy .
\]
Since $\xi^c=0$ on $T$, integration against $\xi$ is just
extraction of the coefficient of $\xi^{c-2}$ followed by
integration on $X$. Thus this block, up to sign, is the Lefschetz
pairing in degree $n-2$ with the $c$th power of the ample class
$\xi+\delta h$ on $X\times\PP^{c-2}$, now using the projective
hyperplane for $\xi$. The bases agree in this degree and the
block is perfect.

For the full matrix use boundary classes
$\delta^{-i-1}\xi^i x_i$, with $x_i$ in fixed bases of
$H^{n-2-2i}(X)$. In the first block a term indexed by $i,j$
uses the power $\delta^{i+j+2}$ before rescaling. In the
cross block the integral on $T$ against the pullback of
$i^*(Hz)$ uses the power $\delta^{i+1}$. Both blocks are
therefore constant. Here $i^*$ denotes restriction along the
original embedding. The remaining block is
\[
 d_0^c\int_P H^{c+2}zz'
           -\int_X i^*(Hz)i^*(Hz')
\]
by constancy of degrees on the model, with the $D$ contribution
computed by degree one. The leading pairing is perfect by hard
Lefschetz on $P$. The determinant of the full matrix has nonzero
leading coefficient, so the pairings on the orthogonal and on
$K_E$ are perfect for all sufficiently large $d_0$. The calculations
depend on the divisor classes alone. Since the spaces and forms
are recovered rationally on the special side, nondegeneracy holds
at every coefficient.

\subsection{A rational class on just one branch}\label{s:anchor}

We will need a second model with a rational marker supported on
its $D$ branch alone. This is stronger than knowing $w_X$, whose
specified representative has two entries. Use for the moment a
model with $d_0$ sufficiently large for the preceding pairing
argument. For $k=(d,e)\in K^\circ$ put $t(k)=b_*d\in P_X$.
We claim that at every coefficient
\begin{equation}\label{qbranch}
                    q_X\sigma_v(k)=g_Xt(k).
\end{equation}
For two copies of $X$ the forward proof of
Proposition~\ref{test} works on the whole space
$K^\circ\otimes K^\circ$. Both entries of each tuple restrict
to zero on the boundary and are killed by both cuts, and the
pushforward on the distinguished component is $t\otimes t$.
The tensors have semisimple linear Frobenius by the recovered
special theory. Thus for the diagonal, the kernel of the form
$\int_X t(k)t(k')$ on the tensor product maps into the kernel
of $F_\Delta$. Their scales agree by evaluating at the
square of the tuple $(b^*\eta,y|_E)$, which specializes to $w_X$
and has $t$-value $\eta$. It follows that
\[
        F_\Delta(\sigma_v(k),\sigma_v(k'))
                          =\int_X t(k)t(k').
\]
Set $k'=(b^*x,0)$ and use the perfect pairing of
Proposition~\ref{transfer}. This proves \eqref{qbranch}.

Consequently $u_Xg_X^{-1}$ is the adjoint of $q_X$ at every
place. Indeed the two-branch pairing of $\sigma_v(k)$ with
$u_X x$ is $\int_D d\,b^*x=\int_X t(k)x$. The rational
pairings on $A_X$ and $R_X$ are perfect, the latter by the local
isometry on $K^\circ$ and the preceding calculation of its form.
The adjoint is therefore a single rational arrow. In particular
$u_X(\eta)$ is rational since $g_X\eta=q_Xw_X$. The extra
largeness assumption was needed here only to construct this
auxiliary arrow.

\subsection{Testing a primitive tuple with a nonzero boundary}

Return to the given first model, with the original ampleness
conditions. Fix a branch $G=D$ or $E$. Use
Proposition~\ref{ref} to take a reference model $B_2:X_2\to G$
with $B_2^*P_G\subset P_{X_2}$ and a primitive reference
$\eta_2$. Take a second first degeneration, for $X_2$, with
degree large enough for \secname{s:anchor}. Use indices $1,2$
for the two degenerations. In the first slot use all of
$W_{1,{\rm prim}}$, and in the second use $A_2$ with the
rational inclusion $u_{X_2}g_2^{-1}$ into $R_2$. Their product
is a rational subobject of the normalized generic middle.

For a cycle $z\in\CH^n(G\times X_2)_\Q$ write $L_z$ for integration
against $z$. The local functional to be recovered is
\begin{equation}\label{branchtest}
        \lambda_{z,v}(\sigma_v(k),g_2x)
                    =L_z(k_G\boxtimes x),\qquad
        k\in\mathcal M_{\rm prim},\quad x\in P_{X_2}.
\end{equation}
First the cycle test will detect its kernel. The point of the
one-branch auxiliary arrow is that the two entries of $k$ need
only match on the boundary. Their boundary values may be nonzero.

\paragraph{Choice of vertical and horizontal classes.}
Resolve the product as in \secname{s:prod}, using the branch
$E_2$ for the blowup centres. In this two-factor case one may
just blow up $D_1\times E_2$ in the product. The two charts in
\secname{s:prod} are already regular strict semistable.
The relatively ample tautological bundle for this blowup is
given by a vertical divisor supported over $E_2$. In particular
it is trivial off the components lying over $E_2$. For the
polarization $L$ use that divisor plus a sufficiently large
multiple of $L_{1,1}+L_{1,2}$. The representative for a pure
tensor is the product of $k$ and $(b_2^*x,0)$, pulled back to
the resolution. This means the product in special cohomology,
or equivalently the matching tuple of products. Every component
over $E_2$ has zero entry. On all other components the vertical
divisor kills the entry by restriction to the intersections
with those zero components and the projection formula. Hence
$L,L_{1,1},H_2$ kill the representative on every component.
There is no need to impose the class $H_1$.

Take the centre of Lemma~\ref{center} on the component $C_G$
over $G\times D_2$, with its map $b_G:C_G\to G\times X_2$
of degree one. On the final blowup take the four classes
\[
        M,\quad M+f^*L,\quad M+f^*L_{1,1},\quad M+f^*H_2
\]
for the horizontal cuts, with $M$ as in \secname{s:prod}.
All are ample. Denote the subobject defined by the lift
criterion for this test by $K_z^G$. If the functional
\eqref{branchtest} vanishes, the representative restricts to
zero on the centre, as in Proposition~\ref{test}. Hence after
the last blowup the new exceptional entry is zero, all four
cuts vanish and we have the forward inclusion
\[
                         \ker\lambda_{z,v}\ \subseteq\ (K_z^G)_v .
\]
This is an inclusion on the full kernel in the tensor product,
by linearity, Frobenius stability and the equivariant lifting
argument of that proposition.

\paragraph{The converse at the auxiliary prime.}
There is a useful way to exploit the boundary matching instead
of trying to make it zero. At $\ell_0$ let $a$ be the original
product representative, extended linearly, and $a'$ a representative
provided by Lemmas~\ref{lift} and \ref{nec} on the final model
for a member of $K_z^G$. Write $t'=a'-f^*a$. The two equations
on $Q$ give $a'_Q=0$ by Proposition~\ref{test}. For
$A=D_1,E_1$ push the entry of $t'$ on the component over
$A\times D_2$ down to $A\times X_2$, calling the result $v_A$.
The two equations for $L_{1,1}$ and $H_2$ imply
\[
                           v_A\in P_A\otimes P_{X_2}
\]
by the multidegree argument of Proposition~\ref{test}.
For any $(d,e)\in\mathcal M$ and $\gamma\in P_{X_2}$ pair
$t'$ with the pullback of the product of $(d,e)$ and
$(b_2^*\gamma,0)$. These test classes need only match.
Their entries over $E_2$ vanish, and on $Q$ both entries
in the pairing are pulled back from the centre, so the top
product vanishes there. Since $t'$ specializes to zero,
the sum-of-traces argument gives
\[
  \int_{D_1\times X_2}v_{D_1}(d\boxtimes\gamma)
       +\int_{E_1\times X_2}v_{E_1}(e\boxtimes\gamma)=0.
\]
Thus contracting the pair of $v_A$ with $\gamma$ gives an element
of $\mathcal M^\perp=\mathcal L_\partial$ whose first entry is
primitive. Such an element is zero by the isomorphism at the
start of the proof. Perfectness on $P_{X_2}$ gives $v_A=0$ on
both branches. On the chosen component the same blowup
calculation as in Proposition~\ref{test} writes $a'_{C'_G}$
as pullback of a class $\tilde a$ with $L\tilde a=0$ and
$\tilde a|_Z=0$. Since $v_G=0$, its pushforward under $b_G$
equals that of $a_{C_G}$. The centre formula gives
$\lambda_{z,\ell_0}=0$ on the tested member, proving equality
of the two kernels at $\ell_0$.

\paragraph{Calibrating the test.}
Use the rational marker $w_X\otimes g_2\eta_2$, represented by
the tuple $(y_D,y_E)=(b^*\eta,y|_E)$ in the first factor and
$(b_2^*\eta_2,0)$ in the second. Its evaluation is
$L_z(y_G\boxtimes\eta_2)$. There is an algebraic class $r_G$
pairing nontrivially with $y_G$. For $D$ use $y_D$ itself.
For $E$ the pullback of $y$ to $\widehat P=\operatorname{Bl}_X P$
is nonzero since $i^*y=\eta\ne0$. Restriction of $H^n(\widehat P)$
to $E$ is injective with perfect pairing on its image by hard
Lefschetz for the $c$ cutting classes. The exceptional part of
this image pairs to zero with $y_E$ by transverse Gysin and
$j_E^*y_E=0$. Thus an ambient class from $H^n(P)$ pairs
nontrivially with $y_E$. Use a member of the rational algebraic
basis of that space. Its pairing is a rational intersection
number independent of the place.

For nonzero evaluation on the marker use the one-dimensional
quotient by $K_z^G$ as in \secname{s:recover}. The forward
inclusion gives precisely \eqref{branchtest} at all places
by subtracting a multiple of the marker. In the zero case
add and subtract the test $r_G\boxtimes\eta_2$, keeping the
same models and marker. This shift is essential for the
transpose graph of $B_2$, whose unshifted evaluation is zero
because $B_2^*y_G$ is orthogonal to $\eta_2$.

\begin{proof}[Conclusion of Theorem~\ref{branches}]
Take that transpose graph, and precompose in the second slot
with the recovered pullback $B_2^*:P_G\to P_{X_2}$, where
$P_{X_2}$ is represented by $A_2$. Duality by the primitive
pairing on $G$ gives a rational map
$\rho_G:W_{1,{\rm prim}}\to P_G$. At every finite place,
\[
  \langle\rho_G\sigma_v(k),\alpha\rangle_G
       =\int_{X_2} B_2^*k_G\,B_2^*\alpha
       =\langle k_G,\alpha\rangle_G
           \qquad(\alpha\in P_G).
\]
Thus $(\rho_D,\rho_E)$ is the actual inverse of the local
specialization on the primitive part. Its image is
$\mathcal M_{\rm prim}$ by faithfulness. Together with the already
identified ambient part this gives the assertion on $\mathcal M_0$,
hence on all matching classes. On $K^\circ$ the image is $R_X$
and composition with $(b^*,0)$ gives the asserted rational section.
\end{proof}

\begin{corollary}\label{allkernels}
Assume \textup{(I)} and \textup{(T)}. For first models as in
\secname{s:model}, the test
$K_z=\ker\lambda_z$ of Proposition~\ref{test} holds on the
\emph{whole} product at every coefficient, using the actual
geometric projections on $R_{X_i}$
$T_{X_i}=b_{i*}\operatorname{pr}_{D_i}\sigma_i^{-1}$.
\end{corollary}
\begin{proof}
These projections are rational by Theorem~\ref{branches}
and the recovery of cycle maps. The proposed right side
is therefore the kernel of a rational functional. Both sides
are rational subobjects and they agree at $\ell_0$.
\end{proof}

\section{Positive forms in the same global theory}\label{s:positive}

There is a strengthening with one additional real comparison. The
first step, which can be read independently of \secname{s:branch},
uses a rational adjoint section to test positivity on maps from the
unit. The second uses two copies of a suitable label to pass from
the unit to every label.

\paragraph{(H) The real comparison on the first models.}
For each proper first model, on every sufficiently large level of
the chosen tower, assume that the signed middle form
$(-1)^m\int_S xy$ is positive definite on the rational local invariant
vectors of the normalized generic primitive middle. One can equivalently
use the sum of those traces on the induced system. On invariant
vectors this is $[F_j:\Q]$ times the form in one coordinate.
Only these pure systems, with the same rational structures as in
(I), are involved.

Theorem~\ref{positive} below assumes (H) directly. We explain
separately how the pure-column and conjugation assertions
cited below would supply it for the particular realization
of (I) in \secname{s:dep}. These are additional comparisons.
The abstract hypotheses (I) and (T) alone specify no such
complex conjugation.

Here is the scalar comparison explicitly. At level $j$ let
$V$ be the induced primitive system of the smooth proper
characteristic-zero model. Write $Q^\Sigma:V\otimes V\to\unit$ for
its signed pairing summed over embeddings. It is a global arrow.
For instance on the induced top group invert the map given by
the top power of the polarization from the degree-zero algebra,
then take the trace of that algebra and multiply by the degree
on one connected fibre. This computes the sum of geometric traces.
Use the prolongation and the single arithmetic tower providing
this realization of (I). By the column argument in
\secname{s:dep}, or
\cite[Lemma 7.2]{Chen}, the rational vectors here are the actual
pure columns of \cite[XIII, Thm.\ 78.1]{OA}. Let $\kappa$ denote
their complex comparison. For $x,y\in I(V)$ let $Q_j(x,y)$ be
the rational value in one marked coordinate. Then
\begin{align*}
 f_j Q_j(x,y)
   &=\kappa_{\unit}\big(I(Q^\Sigma)(xy)\big)\\
   &=Q^\Sigma_B\big(\kappa_V(x),\kappa_V(y)\big).
\end{align*}
The first equality follows from the equal summands at a finite
place and preservation of the unit. The second uses both
naturality for the global arrow $Q^\Sigma$ and compatibility with
the product of columns in \cite[XIII, Thm.\ 79.1]{OA}.
Thus the scalar is the intersection pairing on the same vectors.
No identification of unrelated quadratic spaces is needed.

For the conjugation assertion we use \cite[Lemma 8.1]{Chen}
on this induced primitive system. The inputs specific to that
lemma are the smooth projective middle degree, primitive kernel,
summed trace above and common tower, as in \cite[(7.1)]{Chen}.
Our $S$ is a smooth complete intersection and both generic
cut polarizations are positive multiples of the same ample
class. The calculation uses no mixed relative term. It applies
after reinducing at a higher level, with the primitive kernel
taken component by component. It identifies scalar conjugation
on the column space with $C_{\rm W}\sigma$, where $C_{\rm W}$
is the Hodge Weil operator and $\sigma$ is scalar conjugation
in Betti coordinates. The linear action of Galois complex
conjugation is a different operator. Hence for a real column
with image $x$ we have $x=C_{\rm W}\bar x$. The classical
Hodge--Riemann relations give the required positivity of the
pairing of $x$ with $C_{\rm W}\bar x$. The sign in degree $2m$ is
$(-1)^{(2m)(2m-1)/2}=(-1)^m$, and the Tate twist leaves the Hodge
index difference unchanged.

Finite comparisons alone would be insufficient. For example
$\langle1,1,1,1\rangle$ and its negative are isometric over every
$\Q_\ell$ but have opposite real signatures. At odd primes
$-1$ is a sum of two squares modulo $\ell$ by intersecting the
two sets of size $(\ell+1)/2$, and the solution lifts. At $2$
use $-1=1+1+4+(-7)$ and $-7\in\Q_2^{\times2}$. Multiplication
by a quaternion of norm $-1$ gives the isometry. This is why
the scalar and conjugation steps are both needed.

\begin{theorem}\label{positive}
Under the hypotheses of Theorem~\ref{main} and (H), choose the
orientation of the real Tate line by $H^1(E)$ as below. The real
localization of the \emph{same} global Weil theory satisfies, on
every smooth projective $d$-fold and for every integral ample $h$,
\begin{equation}\label{sign}
 (-1)^{\lfloor i/2\rfloor}\int_X v\,(Jv)\,h^{d-i}>0
 \quad\text{for }0\ne v\in
   \ker\big(h^{d-i+1}:H^i(X)_\C\to H^{2d-i+2}(X)_\C\big),\quad i\le d .
\end{equation}
Here $J$ is the antilinear operator in the real localization. The
inequality is on the underlying complex realization with values
expressed in the chosen generator of $\TT_\C^i$.
\end{theorem}

For comparison, Milne \cite[Thm.\ 3.9]{MilT} obtains the
sign on primitive rational Tate classes from a good theory
of such classes. Under the different assumption (H), the
inequality here concerns every primitive vector in the complex
realization, including in odd degree. We do not assume that
these vectors come from cycles.

\begin{proof}
For a normalized even object write $D(A)=J(\unit,A)$ for the
rational arrows from the unit in \eqref{J}. In this expression $J$
denotes the arrow spaces, as distinct from the real operator in
\eqref{sign}. After the equivalence of \secname{s:glue}, $D(A)$
is the full space of Kottwitz arrows from the unit on the recovered
objects. We can also apply $D$ in the larger category generated by
the $W$ of Lemma~\ref{block}.

\paragraph{First step.}
Take an even-dimensional first model as in \secname{s:spec} and
abbreviate $R=R_X$, $A=A_X$, $q=q_X$. The image of $R$ in $V$
is primitive for the generic polarization. Indeed at $\ell_0$ it
comes from relative cohomology and hence restricts to zero on the
first cut. Gysin after restriction gives multiplication by its class.
Primitivity now holds for the rational arrows by faithfulness.
Thus (H) makes the restriction of the signed ambient pairing $Q_S$
to $D(R)$ positive definite, by going to a common finite level for
a basis. 

We give a short argument independent of Theorem~\ref{branches}.
Let $Q_R$ be the restriction of the signed pairing and $Q_A$ the
signed form on $A$ from the diagonal test. At $\ell_0$ the linear
map $s=u_Xg_X^{-1}$ is an equivariant section of $q$ and satisfies
\[
 Q_R(a,u_X x)=(-1)^m\int_D a_D b^*x
              =(-1)^m\int_X (T_X a)x
              =Q_A(q a,g_X x).
\]
Here we used the unique factor representative, Lemma~\ref{top}
and the actual scale of the diagonal. By Lemma~\ref{coord} the
section is a local point of the rational arrow space from $A$ to
$R$. The equations in a variable $\tau$ in this space
\[
      q\tau=1,\qquad
      Q_R\circ(1\otimes\tau)=Q_A\circ(q\otimes 1)
\]
are linear over $\Q$. They have a rational solution since they
have one at $\ell_0$. Precomposing the second with
$\tau\otimes1$ shows that this solution is an isometry, without
having to invert $Q_R$. Restriction to arrows from the unit
proves positive definiteness on $D(A)$. For the first
models, Theorem~\ref{branches} additionally identifies the
same geometric section at all places. Removing the extra primitive
direction by Proposition~\ref{ref} gives the sign on $D$ of the
original primitive middle, for every polarization. For dimension
zero the conclusion holds directly.

\paragraph{Second step.}
For an even-dimensional primitive middle $P$ of normalized degree
let $Q$ be its signed pairing. In the complex fibre write $P_\lambda$
for its character space. The pairing is zero off opposite labels and
perfect between opposite labels. Conjugation takes $\lambda$ to
$-\lambda$. Thus $Q(v,Jw)$ is a nondegenerate Hermitian form on
each $P_\lambda$, with different labels orthogonal.
The complexification of $D(P)$ is the entire zero-label subspace,
since a map from the unit in the split category is an arbitrary
vector of label zero. On it $Q(v,Jv)>0$ for every nonzero $v$ by
the first step.

Now let $v\ne0$ have label $\lambda$. Set $\mu=-\lambda/2$ in
$\Lambda$. By Lemma~\ref{realizelabel} there is an even-dimensional primitive
middle $P'$ with a nonzero $\mu$-space. Choose
$z\in P'_\mu$ with $Q'(z,Jz)\ne0$, possible by nondegeneracy and
Hermitian polarization. The tensor
\[
                            v\otimes z\otimes z
\]
is nonzero of label zero. By K\"unneth it belongs to the primitive
middle of the triple product for the sum of the polarizations,
since each separate ample operator kills it. All three degrees
are even. The signed pairing on this product restricts to
$Q\otimes Q'\otimes Q'$, with no interchange sign. The first
step on that product now yields
\[
                    0<Q(v,Jv)\,Q'(z,Jz)^2 .
\]
This proves the assertion on every label. In particular there was
no need to choose a sign on $P'$ in advance.

\paragraph{Odd degrees and padding.}
Orient $\TT$ at infinity by the real generator
$t=\beta(e,Je)$ for any $0\ne e\in H^1(E)_\C$.
The vectors $e,Je$ are independent since $J^2=-1$.
Moreover $Jt=\beta(Je,-e)=t$. Replacing $e$ by $a e+b Je$
multiplies $t$ by $|a|^2+|b|^2$. For an odd-dimensional middle
primitive $v$ of degree $i$, the product $v\otimes e$ is primitive
middle on $X\times E$ for the sum polarization. The interchange
of the two odd terms in its pairing gives a minus sign, and
$-(-1)^{(i+1)/2}=(-1)^{\lfloor i/2\rfloor}$. Positivity already
proved in the even middle therefore gives \eqref{sign} for this
odd middle.

Finally put $s=d-i$. Formula~\eqref{pad} with $i$ there replaced
by $i/2$ when even, or with the same alternating polynomial on
an odd input, sends $v$ to a middle primitive on $X\times\PP^s$.
In the pairing the coefficient of $t_{\PP}^s$ is
$(-1)^s(s+1)\int_X v(Jv)h^s$, where $t_{\PP}$ is the hyperplane
class. The two powers of the projective hyperplane are even,
and $J$ respects their classes with the orientation above. Since
$\lfloor(i+2s)/2\rfloor=\lfloor i/2\rfloor+s$, the total sign is
the one in \eqref{sign}. This proves the theorem.
\end{proof}

This argument gives a sign on the whole primitive space in the
specified real theory, and in particular on primitive rational
cycle classes in that theory. It proves neither algebraicity of all
maps from the unit nor a primitive lift for a class which is
primitive only modulo numerical equivalence.

\section{Integral lattices and rational Tate classes}\label{s:integral}

Here is a separate application. The comparison with a prescribed
lattice is important even when one has already compared vector
spaces. For example, the identity on $\Q_\ell$, considered from
$\ell\Z_\ell$ to $\Z_\ell$, has residual rank zero.

\paragraph{(L) Integrality of invariant columns.}
For a pure proper tensor word used in the proof, with its Artin
coordinates and duals, assume that each fixed vector of $I$ in (I)
is integral at all sufficiently large $\ell\ne p$ in a fixed Betti
lattice under the ordinary comparison. It is enough to use such
vectors in ambient words, extending arrows on global summands by
their global projectors. This is the integrality part of the
\href{\ar/XXIX/paper.tex\#L18431-L18475}{local residual proposition
in \cite[XXIX, \S44]{OA}} for global coefficients at the fixed
place $p$. We need compatibility with the same $I$ as before.
We use neither the identification of residual invariants nor the
residual cohomology in degrees one and two in that proposition.
A change between two fixed rational lattices affects only finitely
many primes.

\begin{theorem}\label{integral}
Assume the parts of (I) and (T) away from $p$, and (L).
Fix a finite diagram of normalized even objects of smooth projectives
over $\overline{\F}_p$ and rational arrows in the recovered category,
allowing tensor words and direct sums. Fix also the finite list of
bases and correspondence matrices in the assertions below. In the actual geometric
\'etale lattices the following hold outside a finite set of primes.
\begin{enumerate}
\item the arrows are integral, with saturated images and kernels,
and their ranks after reduction are their common rational ranks,
\item each such chosen rational basis of arrows from the unit to any one of these
objects gives a basis of the lattice in its Tate space.
\end{enumerate}
The rank statement also applies to fixed matrices of rational
Chow correspondences on prescribed degrees, including odd degrees,
with the corresponding twists. The exceptional set can depend
on the entire finite diagram.
\end{theorem}

\begin{proof}
The construction through \secname{s:recover} requires only the
away-from-$p$ comparisons for this assertion. Every rational arrow
in the category generated by the $W$ can be written between
ambient proper words by including its target and retracting to its
source. In fact each $W$ is the image of the rational idempotent
of Lemma~\ref{block}, and the remaining splittings exist in the
semisimple category. Choose finite presentations for the objects
and include all their projectors. Use representatives at one common
level in \eqref{J}. Each extended map is then an invariant vector
in a pure proper Hom system. The equal-coordinate projector is the
diagonal of a finite \'etale algebra. Apply (L) to the maps, including
the idempotents. Integral Betti--\'etale comparison on the smooth
proper characteristic-zero varieties identifies the ambient lattices
with the usual ones for large $\ell$. Passing to the marked coordinate
takes a direct summand of the sum over embeddings. In this way the
presentations give lattices on the summands. Adding comparison arrows
between any two fixed presentations makes their lattices agree outside
a finite set.

\paragraph{The primitive lattice.}
For a first model write $A^\circ$ for the image lattice just obtained
on $A=A_X$ and $P^\circ$ for the actual primitive lattice on $X$.
In particular $\beta_X$ is integral on $A^\circ$. We claim that
\begin{equation}\label{lattice}
                         g_X(P^\circ)=A^\circ .
\end{equation}
Use torsion freeness and hard Lefschetz modulo $\ell$ for the fixed
smooth projectives involved, for all sufficiently large $\ell$
\cite{Gab,Katz}. We can take very ample multiples and discard the prime
divisors of the multipliers. The middle pairing is unimodular by
duality, and its restriction to $hH^{n-2}(X,\Z_\ell)$ is unimodular
by hard Lefschetz for $h^2$. Thus the primitive orthogonal complement
$P^\circ$ is a perfect summand, with twists understood.

For $x\in P^\circ$, the tuple $(b^*x,0)$ matches on $F_0$ integrally,
since it does rationally and the target of restriction is torsion-free.
Lift it by the integral closed-cover sequence. Apply the integral
map from the constant sheaf on the special fibre to nearby cycles,
using proper base change and passing to $\Z_\ell$ coefficients.
This gives a vector in the geometric generic lattice. It is not
necessary to choose this lift Frobenius equivariantly.

More precisely take a retraction $r:W\to R_X$ and a section
$A\to R_X$ of $q_X$. With $w:V\to W$ the projector, use
$c=q_X r w$ and let $i:A\to V$ be the section followed by the
inclusions. Then $ci=1$. Take $A^\circ=c(V^\circ)$, including
$ic$ and $\beta_X(c\otimes c)$ in the finite list for (L).
After applying $c$ to the specialization, the lift ambiguity
vanishes over $\Q_\ell$. Indeed it comes from $H^{n-1}(F_0)(m)$
of weight $-1$, whereas $A$ has weight zero by the already proved
rational equivariant isomorphism $g_X$ in
Proposition~\ref{transfer}. The specialization and $c$ commute
with a common Frobenius power. The result is therefore the same
as for the weight-zero lift, namely $c\,u_X x=g_X x$. This proves
$g_X(P^\circ)\subset A^\circ$.

By Proposition~\ref{transfer} the left side is a full unimodular
lattice for $\beta_X$. Integrality on the right places $A^\circ$
inside the dual of the left side, which equals that side. This proves
\eqref{lattice}. In particular the proof has required no integral
choice of a Frobenius-equivariant splitting of the closed-cover sequence.

\paragraph{Back to ordinary cohomology.}
Discard also the denominators of the reference vector and the primes
in its nonzero norm. The complement of that vector in \eqref{eqref}
is the pullback of the original primitive lattice. Indeed both
$B^*$ and $B_*$ are integral and $B_*B^*=1$, so the rational
identification and the integral inverse give the claim.
Formula~\eqref{pad} and extraction of the coefficient of $t^s$ are
integral by K\"unneth. The Lefschetz decompositions are integral too.
For example in degree $i\le d$ solve for the part $hu$ by applying
$h^{d-i+1}$ and inverting $h^{d-i+2}$ in degree $i-2$, then iterate.
Degrees above the middle follow by hard Lefschetz. All the indicated
operations take place on a finite list. Thus the presentation
lattices are the actual geometric lattices.

Given any prescribed arrow $a$, add a rational $b$ with $aba=a$.
Both are integral for large $\ell$. The idempotents $ab$ and
$1-ba$ then split off its image and kernel integrally, with the
same splittings after reduction. Rational ranks agree by taking
the categorical trace of $ab$. A basis of arrows from the unit
is one map from a sum of units, injective with image the entire
Tate space over $\Q_\ell$ by Lemma~\ref{coord} and
Proposition~\ref{transfer}. Its image lattice is therefore the
intersection with that space. For fixed matrices of correspondences
the even case follows from \secname{s:recover}. In the odd case
tensor with $H^1(E)$ and use the degree-one projector on the
elliptic factor of each product. This is a geometric even block
with an integral projector and integral K\"unneth decomposition
at large $\ell$. Tensoring with a free rank-two module doubles
both ranks and detects saturation. A correspondence of any even
degree preserves parity, so this treats all the blocks.
\end{proof}

For a fixed finite-field model and a fixed power of its Frobenius
one may include the corresponding normalized Frobenius minus the
identity in the diagram. This controls the fixed space for that
power after reduction. Taking the union over \emph{all} powers
after reduction would instead give every vector on an invertible
finite-field module.

\begin{corollary}\label{milne}
Under the hypotheses of Theorem~\ref{main} and (L), the arrows
from the unit give a theory of rational Tate classes on all smooth
projective varieties over $\overline{\F}_p$ in the sense of
\cite[Def.\ 2.1]{MilT}. Assuming also the rational Hodge conjecture
for CM abelian varieties as asserted in \cite{CM}, the theory is
good in the sense of \cite[Def.\ 3.1]{MilT}. In that case it
is the unique good theory on this class of varieties for the
fixed prime, place and realization conventions.
\end{corollary}

\begin{proof}
Use the images of $J(\unit,H^{2r}(X)(r))$ under all comparisons
together. Theorem~\ref{integral} places these tuples in the restricted
product away from $p$. At $p$ use the crystalline component. A single
realization is faithful. Multiplication and the pullbacks and
pushforwards for morphisms are rational by the cycle tests.
All algebraic cycles, in particular divisors, are included. These
are (R1) and (R2) and the graded algebra requirement.

For (R4), extending the rational arrows to $\Q_\ell$ gives the full
union of fixed spaces over finite extensions at $\ell\ne p$ by
Lemma~\ref{coord}. At $p$ we obtain exactly
\[
  \bigcup_j\{v\in H^{2r}_{\mathrm{cris}}(X_j/K_j)(r):\ph v=v\}
\]
over $\Q_p$, where $X_j$ denotes the base change to the residue
field of $K_j$ of a fixed model at an initial level. Indeed take
the semilinear fixed space in Lemma~\ref{coord} before scalar
extension, and use the comparison $g_X$ and the geometric operations
of \secname{s:recover}, all defined at finite levels. Any other
model becomes isomorphic with its prescribed marking at a common
finite extension. This is the union in \cite[p.\ 3]{MilT}. Taking
all slope-zero vectors over the completed infinite field in place
of this union would not suffice.

For (R3) the extra input \cite{CM} represents each rational Hodge
class on a CM abelian variety over $\overline{\Q}$ by an algebraic
cycle after extension to $\C$. To take the cycle over
$\overline{\Q}$, spread its finitely many components over a smooth
connected parameter variety over $\overline{\Q}$, shrink for
flatness, and take an algebraic point. In the constant smooth proper
family the cohomology class is constant, by compatibility of cycle
classes with restriction to fibres. The Betti class determines its
other components by comparison. After finite extension take a good projective model of the
abelian variety at the chosen place, with the cycle defined on the
generic fibre. This extension can be ramified. The good reduction
and specialization used here are those of
\cite[\S3, p.\ 16]{MilT}. At primes away from $p$ use smooth
proper base change. At $p$ the source in Milne's specialization
is \emph{de Rham} cohomology. It is compared after scalar extension
with the crystalline cohomology of the special fibre. For a finite
local field $L$ with residue field $k$ this is the functorial
Berthelot--Ogus comparison
\[
  H^*_{\rm dR}(\calA_L/L)
    \simeq H^*_{\rm cris}(\calA_k/W(k))[1/p]
                   \otimes_{W(k)[1/p]}L
\]
on the smooth proper model $\calA$. It preserves products
and the first Chern class of a line bundle on the model, including
on its flag bundles \cite{BO,MP}. This comparison is separate
from the unramified construction in \secname{s:period}.

For each cycle component take the horizontal closure. Its structure
sheaf is flat over the valuation ring and has a finite locally free
resolution on the regular projective model. The same resolution
restricts to both fibres, since flatness removes higher Tor. In
codimension $r$ the degree-$r$ Chern character of this sheaf gives
the fundamental cycle with its multiplicities on each fibre
\cite[Chs.\ 15, 18]{Ful}. Splitting on flag bundles, whose pullbacks
are injective, gives compatibility of the Chern characters with the
comparisons just specified. Hence the specialized tuple is exactly
the class of the special cycle, also at $p$ where the equality can
be checked after faithful scalar extension. It belongs to our
rational algebra by the cycle tests. This proves (R3).

With (R3) established, apply Milne's uniqueness theorem
\cite[Thm.\ 3.3]{MilT} to the class of all smooth projective
varieties, keeping the specialization data fixed. The same
argument on restriction identifies our rational subalgebras
with any good theory on the class generated by abelian
varieties and projective spaces.
\end{proof}

This uniqueness concerns the rational Tate subalgebras. It
does not identify the entire cohomology functor or its
comparison isomorphisms. To separate the abelian precedents,
\cite[Cor.\ 6.3]{MS} fixes a good theory on products of abelian
varieties and projective spaces and places specializations
of rational Hodge classes in that theory, even beyond CM
type. With the extra CM theorem, \cite[Cor.\ 6.4]{MS} gives
a single algebraic representative in all the stated realizations.
For the Tate conjecture on abelian varieties over finite
fields away from $p$, see also \cite[Cor.\ 8.3]{CM}. Our
argument for (R3) uses only CM specialization. The extension
to arbitrary smooth projective $X$ concerns (R1), (R2) and
(R4).

The algebraicity of all these rational Tate classes on arbitrary
varieties is a different question. Neither (L) nor the additional
CM result is used to construct the global coefficient theory.

\subsection{A second proof of the rank statement using positive forms}

For geometric matrices the full integral hypothesis (L) can be
replaced by the real input (H). The point is to construct a
generalized inverse by operations known to preserve the geometric
lattices outside a finite set.

\begin{proposition}\label{inverse}
Assume the hypotheses of Theorem~\ref{positive}, without assuming
(L). For a finite list of matrices of rational correspondences, the
ranks agree at all rational coefficients, and agree with the residual
ranks at every sufficiently large $\ell\ne p$. The same holds for
expressions obtained from the even matrices by sums, tensor products,
composition, Lefschetz decompositions and inversion of the hard
Lefschetz isomorphisms. No algebraicity of the last inverses is needed.
\end{proposition}
\begin{proof}
Use first the normalized even spaces. Make the Lefschetz summands
orthogonal and put on each the signed primitive form of its source,
transported by the corresponding Lefschetz power. These are rational
forms in our category. By Theorem~\ref{positive} they are positive
definite on the underlying real spaces. Sums and tensor products
have the same property. By the integral Lefschetz argument above
these forms are unimodular in the actual lattices for large $\ell$.
For a primitive degree $i\le d$ this follows by using the form with
$h^{d-i}$ and splitting off $hH^{i-2}$ by the isomorphism with
$h^{d-i+2}$.

Write $a^*$ for the adjoint of a prescribed arrow $a$ for these
forms. It is rational. Both $a$ and $a^*$ are integral in the
geometric lattices for large $\ell$ by the construction of $a$,
compatibility of integral cycle actions, and unimodularity.
Set $T=a^*a$. Its characteristic polynomial is rational, computed
for example by the traces of its exterior powers. Every fibre
functor gives the same polynomial. Write it as $X^e f(X)$ with
$f(0)\ne0$. Choose $b(X)\in\Q[X]$ such that
$Xb(X)\equiv1\bmod f(X)$, taking zero when $f=1$.

On the real fibre $T$ is self-adjoint with nonnegative spectrum
and $\ker T=\ker a$. Thus $b(T)T$ is identity on the nonzero
eigenspaces and zero on the kernel. Faithfulness gives the rational
identity
\[
                        a\,b(T)a^*a=a .
\]
After also excluding the denominators of $b$, this is a generalized
inverse over the integral lattices. It gives the splittings used in
Theorem~\ref{integral}. The odd correspondence blocks reduce to
the even case by the elliptic factor as before.
\end{proof}

Equivalently, if $r$ is the common rank, the ideal of minors of
\emph{order $r$} is the unit ideal at the good primes, with the
usual convention for $r=0$. One cannot use full-size minors for
a rank-deficient square matrix since $\operatorname{diag}(1,0)$ already
has zero determinant and a saturated rank-one image. The proof
does not give integrality of a nongeometric rational arrow for
which no integral formula is given. That distinction is why we
used (L) for the adelic assertion.

\section{Arithmetic inputs and limits of the claim}\label{s:dep}

The following identifies the relevant assertions in the version
of \cite{OA} pinned in the bibliography. The references to source
lines are part of the dependency record, since labels may change.
We interpret the asserted results on a single arithmetic tower at
an admissible price. We do not independently construct that tower.

\begin{inputbridge}
Fix an admissible Euclidean tensor price over $\Q$. Assume
the simultaneous realization, descent and rational local
arrow assertions of \cite[XXIX, Thms.\ 9.2, 42.1 and 43.1]{OA},
with their stated comparisons on one arithmetic tower and
the chosen prolongation at $p$. Then \textup{(I)} holds on
$\mathcal D_p$. Assume further, at one $\ell_0\ne p$, either
\begin{enumerate}
\item the perfect invariant evaluation of
\cite[XIII, Lemma 77.1]{OA} for the weight-zero equal-coordinate
endomorphism systems of the first models at every level, or
\item the weight and Weil semisimplicity assertions of
\cite[V, Cor.\ 52.4 and XIII, Prop.\ 3.1]{OA} for the generic
first models.
\end{enumerate}
Then \textup{(T)} holds as well. In particular these assertions
together with Proposition~\ref{close} imply the conclusion of
Theorem~\ref{main}.
\end{inputbridge}

\begin{proof}
The arithmetic tower here supplies all the coefficient systems
at once. It is distinct from the geometric tower $F_j$ of
\secname{s:tower}. In fact we may take the systems of
\emph{every} pair as systems over $\Q$ from the outset.
\href{\ar/XXIX/paper.tex\#L3004-L3104}{XXIX, the system definition and Theorem 9.2}
assert simultaneous realization, including the usual systems of
algebraic pairs with Tate twists over number fields. Its fullness
on global Hom after scalar extension suffices for the geometric
arrows used here when equipped with the ordinary comparisons.
Indeed a rational Betti matrix for a geometric operation that lies
after scalar extension in the indicated Hom space already lies in
the rational subspace. This follows by passing to the rational
quotient. The ordinary comparison of the matrix at one prime is
Galois equivariant. This applies to the diagonal of an Artin algebra
as well as to the maps of pairs. These global maps are distinct from
the larger collection of local arrows in \eqref{J}.

For example, $\HH_{\calA_j}(U,C)$ is the image in
$U^\vee\otimes C$ of the separability projector from
$\calA_j\otimes\calA_j$. This projector and the module
actions are global by the same argument. The resulting
summand commutes with realization by exactness. Precomposition
is contraction with the dual of the source map, and
postcomposition is contraction with the target map. Both
respect the projector for $\calA_j$-linear arrows. Under
$F_j\subset F_{j'}$ these operations extend by the algebra
map $\calA_j\to\calA_{j'}$ and the new projector. In geometric
coordinates this repeats each entry at its extensions and
retains only equal coordinates. This description uses only
global maps before passing to the local invariant spaces.

\emph{The local arrows and the string argument.}
We first use the local arrow theorem for (I) and give the
argument for (T) under the second alternative.
\begin{enumerate}
\item On the systems of Theorem 9.2 use
\href{\ar/XXIX/paper.tex\#L17804-L17914}{XXIX, Theorem 43.1}.
The claimed rational arrows admit composition, duality and
tensor product, with the given global maps and finite-place
comparisons. The Weil--Deligne intertwiners are the rational
$I_p(X^\vee\otimes Y)$. They are stable under these operations
by the tensor and dual rules at one faithful realization.
In detail, for any of the operations, project its rational
values to the quotient of the local arrow space by the
Weil--Deligne subspace. At one coefficient the quotient
map on those values is zero by the intertwining equations,
so it is zero over $\Q$. The same argument applies to
composition with the global projectors and to the transition
maps just described. Taking $X=\unit$, and using the stated
equality with the ordinary invariant spaces, gives (I), with their specific
coefficient-$p$ convention in
\href{\ar/XXIX/paper.tex\#L15282-L15293}{XXIX}. We only use
these intertwiners. Their identification at $p$ includes the
descent on semistable periods, not merely arbitrary matrices
preserving numerical slopes.
\item For the second alternative in (T), combine
\href{\ar/V/paper.tex\#L43710-L43720}{V, Corollary 52.4}
with the Weil semisimplicity assertion of
\href{\ar/XIII/paper.tex\#L1057-L1081}{XIII, Proposition 3.1}.
Apply them to the smooth proper generic first models. Their
local actions have unipotent inertia. Over geometric scalars,
after taking a sufficiently divisible Frobenius power,
decompose into monodromy strings centred at zero in the
normalized degree. These strings are obtained by choosing
homogeneous Jordan generators for the semisimple Frobenius
power and using the centred weight formula. A string of
length $r+1$ has successive weights $r,r-2,\ldots,-r$.
A commuting map into a shorter string has no image for
the top. In a longer string the only possible image of
the top has more than $r$ steps remaining, whereas $N^{r+1}$
must kill it. Thus the commutant is a product of matrix
algebras, indexed by length and top eigenvalue. Its trace
pairing is the direct sum of the matrix trace pairings
multiplied by the respective positive lengths. It is
nondegenerate. On increasing the power the only mergers
of blocks come from root-of-unity ratios. There are finitely
many on each model, and the unramified tower absorbs them.
This proves (T).
\end{enumerate}

\emph{Descent to the actual spaces in (I).}
See \href{\ar/XXIX/paper.tex\#L15282-L15293}{XXIX on the local
spaces}, \href{\ar/XXIX/paper.tex\#L15957-L15983}{the meaning
and uniqueness of descent},
\href{\ar/XXIX/paper.tex\#L16148-L16173}{the available columns}
and \href{\ar/XXIX/paper.tex\#L17530-L17560}{Theorem 42.1}.
The two local spaces in the first reference are \eqref{invs}.
Descent here must identify their actual ordinary multiplicity spaces.
A basis from descent consists of available columns. Conversely
an available column acts by an arithmetic arrow from the scalar space,
ordinary at the finite primes. Uniqueness and the ordinary comparison
then make that column rational in the descended space. Closure of
available columns under tensoring and coefficient maps, and of maps
under composition and transposition, gives the operations in (I).
In particular these are common rational operations on the index
spaces. Having the same dimension at every prime would leave this
step unproved.

\emph{The first alternative for (T).}
For each level use
$\underline{\End}_{\calA_j}(V_j)$ as a pure weight-zero coefficient.
It is the equal-coordinate summand of the proper endomorphism system.
Use the invariant evaluation asserted in
\href{\ar/XIII/paper.tex\#L35363-L35399}{XIII, Lemma 77.1}.
The system is self-dual by the sum of matrix traces over coordinates.
On invariant endomorphisms this form is $f_j$ times the form in
\eqref{traceinput} at level $j$, by transitivity. Thus perfect
evaluation at $\ell_0$ gives precisely (T). Indeed, under
the identification at the marked embedding the endomorphism
spaces increase with $j$ inside one finite-dimensional
algebra. They stabilize, and the factor $f_j$ at any such
stage is nonzero. This also shows why the assertion is
needed only at one auxiliary prime.
\end{proof}

For the existence assertion concerning an admissible price,
see the \href{\ar/guide/guide.tex\#L215-L225}{tensor-price
paragraph of the guide}. The argument just given is conditional
on the listed assertions. It does not derive their common tower
by comparing choices made separately for individual varieties.

\paragraph{Checking that the pure columns are the same.}
In \href{\ar/XXIX/paper.tex\#L17095-L17126}{XXIX, the weight-zero
case of the pure local theorem}, the columns of
\href{\ar/XIII/paper.tex\#L36015-L36041}{XIII, Theorem 78.1} and
\href{\ar/XIII/paper.tex\#L36728-L36765}{Theorem 79.1}
are used to give available columns spanning the ordinary local
invariants. A common minus sign in the boundary convention has
no effect on availability, since it is closed under rational
linear combinations. Since they are rationally independent at one coefficient
prime and already have full dimension, they give the same rational
space $I$ as in (I). This is the compatibility needed for (H).
The separate real assertion about conjugation is indicated in
\secname{s:positive}. Perfect evaluation for (T) alone does not
prove that assertion.

\paragraph{The lattice assertion.}
In \href{\ar/XXIX/paper.tex\#L18334-L18346}{the conventions of
XXIX, \S44}, $L$ is explicitly a lattice in the rational Betti
space $B(V)$ and $L_\ell=L\otimes\Z_\ell$. This point matters.
A collection of unrelated local lattices, for example
$\ell^{-1}\Z_\ell$ at each prime in a rational line, would not
suffice. The
\href{\ar/XXIX/paper.tex\#L18431-L18475}{local residual proposition}
gives a basis of $L_\ell^{G_p}$ from any fixed rational basis
of the invariant space, for all sufficiently large $\ell$.
Expressing one fixed column in that basis proves (L). The
ordinary comparison and the global coefficient in this statement
are those used for (I), with the same prolonged place. No
identification of other families of local lattices is needed.
We keep (L) separate since rational comparisons alone give no
control on denominators.

\paragraph{Scope.}

The direct arithmetic assumptions here do not include a common
rational monodromy operator on every mixed system, semisimplicity
of all mixed local Weil actions, a full arithmetic classification
of all maps preserving labels, or an integral comparison theorem.
This is a statement about the deduction, not an assertion that the
proofs in \cite{OA} avoid other deep inputs. Theorem~\ref{main} uses
neither (H) nor (L). Theorem~\ref{positive} and
Proposition~\ref{inverse} add (H), while Theorem~\ref{integral}
and Corollary~\ref{milne} use (L). The latter corollary
uses \cite{CM} for goodness and uniqueness. The exceptional
sets in \secname{s:integral} concern fixed diagrams. No claim
about torsion in a varying family is needed for these deductions.

\section{One neighbourhood for all coefficient primes}\label{s:disc}

We now turn to a different question about changing the field of
definition. In this section and the next two, $K/\Q_p$ is finite,
$\bar K$ is an algebraic closure, $C$ is its completion and
$G_K=\Gal(\bar K/K)$. No arithmetic tensor curve result or
hypothesis of Theorem~\ref{main} is used here.

For a geometric cohomology group in degree $i$ we keep the following
data, denoted collectively by $\mathcal R_b^i$, with $b$ any
fixed nonnegative integer.
\begin{enumerate}
\item For every $m\ge 1$ prime to $p$, keep cohomology with
$\Z/m$ coefficients and its $G_K$-action. Include all the
$\Z_\ell$- and $\Q_\ell$-groups, $\ell\ne p$.
\item Keep the $G_K$-modules with $\Z/p^a$ coefficients for
$1\le a\le b$.
\item At the rational $p$-adic place keep $D_{\rm pst}$ of the
$\Q_p$-group, with Frobenius, monodromy and semilinear descent
action, forgetting the Hodge filtration. We use Fontaine's
convention, taking the union of semistable periods over the finite
extensions in $\bar K$.
\end{enumerate}
In particular the first entry includes the actual finite Galois
modules, also for composite $m$. No semisimplification is made.
We retain the usual changes of coefficients within these lists.

\begin{theorem}[Uniform transport]\label{disc}
Let $S$ be a smooth $K$-variety, $s\in S(K)$ and $X\to S$ smooth
proper. There is a closed coordinate polydisc $D$ about $s$ in
$S^{\rm an}$ of positive radii such that for every $t\in D(K)$
there are simultaneous isomorphisms
\[
             \mathcal R_b^i(X_s)\ \simeq\ \mathcal R_b^i(X_t)
             \qquad\text{for all }i.
\]
Use one disc for finitely many families. The transports respect
pullback by morphisms over the base, cup and exterior products,
units and trace in fixed relative dimension, and compose on the disc.
Over each finite extension $K'/K$ the same assertion holds with
both points in $D(K')$, using the corresponding local group and
restriction on rational points.
\end{theorem}

For a fixed coefficient compare Kisin \cite[Thm.\ 5.1]{Kis}
and Betts--Stix \cite[Thm.\ 3.3]{BS}. Kisin gives a rank
uniformity statement in characteristic zero. In the proof of
\cite[Prop.\ 5.2]{Kis} the order bound uses the $p$-part of
$|\operatorname{GL}_r(\F_\ell)|$. This bound is independent of
the congruence level at fixed $\ell$. Already for $r=1$ the
numbers $v_p(\ell-1)$ are unbounded as $\ell$ varies. We use
instead K.~Ito's uniform geometric neighbourhood
\cite[Cor.\ 4.11]{ItU}. The lemma below passes from that
neighbourhood of one fibre to simultaneous transport over
a disc with its Galois action. In \secname{s:strata} we
retain the arrows of a finite diagram, so that one arithmetic
specialization in \secname{s:number} works for all its data.

\begin{lemma}[From a tube to a whole family]\label{tube}
Let $f:X\to S$ be proper over a neighbourhood of $s$. Suppose
$R^if_*(\Z/m)$ is locally constant constructible there for every
$i$ and $m$ prime to $p$, on the same algebraic neighbourhood.
Then one $D$ works for the first entry. On $D_C$ every one of
these sheaves is constant.
\end{lemma}

\begin{proof}
Shrink to a quasi-projective neighbourhood of $s$ and compactify
the base over $K$. Extend $f$ to a proper map $\bar f:\bar X\to
\bar S$ with $\bar X$ proper over $K$, using compactification
over $\bar S$ and then taking the closure of $X$. Over the old
base the open immersion into a separated compactification is
proper, hence closed, so no extra point remains over that base.

Apply \cite[Cor.\ 4.11]{ItU} to $X_s\hookrightarrow\bar X$.
There is an open $V\subset\bar X^{\rm an}$ containing $X_s^{\rm an}$
such that for every $i$ and every $m$ prime to $p$ restriction
induces an isomorphism
\[
 H^i(V_C,\Z/m)\longrightarrow H^i((X_s^{\rm an})_C,\Z/m).
\]
Here and below we use the adic spaces of \cite{ItU}. The proper
map $\bar f^{\rm an}$ is closed. Remove the image of the
complement of $V$ and take a small closed coordinate polydisc
$D$ about the rational point $s$ in what remains. This is possible
by the analytic inverse function theorem and the neighbourhood
basis of a rational point. In particular $f^{-1}(D)\subset V$,
where inverse image refers to analytification.

Write $\mathcal L$ for the analytic pullback of $R^if_*(\Z/m)$
to $D_C$. By proper comparison and base change
\cite[Thms.\ 3.7.2 and 3.8.1]{Hub}, it is the analytic higher
direct image there and its fibres are the usual geometric groups.
The restriction just considered factors as
\[
 H^i(V_C,\Z/m)\ \longrightarrow\
 H^i(f^{-1}(D)_C,\Z/m)\ \longrightarrow\
 H^0(D_C,\mathcal L)\ \xrightarrow{\ {\rm ev}_s\ }\mathcal L_s .
\]
The middle arrow is the edge map. Thus evaluation is surjective.
It is injective since $D_C$ is connected and $\mathcal L$ is
locally constant. A map from the constant sheaf of these sections
to $\mathcal L$ which is an isomorphism at $s$ is one everywhere.
We have used no assertion of invariance of $H^i$ under arbitrary
shrinking of $V$.

The transport is $\operatorname{ev}_t\operatorname{ev}_s^{-1}$ on
sections of $\mathcal L$. All the sheaves on $D_C$ come by pullback
from $D$. The descent action on sections makes evaluation at a
$K'$-point $G_{K'}$-equivariant. This gives the full action at the
points, even though the neighbourhood comparison itself was geometric.
The formula also proves naturality, compatibility with restriction
of the local group and the composition law. Inverse limit in
$\ell^a$ and inverting $\ell$ give the other stated coefficients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{disc}]
Smooth proper base change supplies the hypothesis of
Lemma~\ref{tube}. For the finitely many levels at $p$ shrink
again. A finite locally constant sheaf becomes constant
geometrically on a small disc. Indeed, trivialize its fibre on
a finite extension, then invert its finite \'etale trivializing
cover near a point above the centre. Take a smaller radius in
$|K^\times|$. There are only finitely many relevant degrees.

At $p$ with rational coefficients use \cite[Thm.\ 3.3]{BS}.
On a sufficiently small disc the Gauss--Manin connections in
the finitely many degrees have full bases of horizontal sections.
The transport of unfiltered periods is characterized after
comparison over $B_{\rm dR}$ by horizontal transport. It is
therefore compatible with arrows and products by naturality of
the comparison. The same characterization after base extension
proves the assertion for $K'$ and compatibility on restriction.
Equivalently use \cite[Thm.\ 6.1 and Rem.\ 6.3]{Betts}.
For trace use the relative trace comparison and its horizontality
on top degree, summing over geometric components.
At finite levels all the indicated operations are morphisms of
local systems, so evaluation already intertwines them.
\end{proof}

\section{Singular fibres and finite diagrams}\label{s:strata}

Here is a form which also works for open varieties and mixed
cohomology. A stratum always carries its reduced structure.
Generic base change is performed on that stratum itself.

\begin{theorem}[Uniformity along strata]\label{strata}
Let $S$ be of finite type over a characteristic-zero field $k$
and let a finite diagram of separated finite type $S$-schemes
be given. Include finitely many of the following constructions.
\begin{enumerate}
\item Ordinary cohomology and pullbacks, closed pairs and triples
with their exact sequences, cup and exterior products.
\item Compact supports with proper pullback, extension by zero
for opens, exterior products, localization and the natural map
to ordinary cohomology.
\item The total cohomology of a bounded complex of finite direct
sums of schemes, its maps and connecting arrows. Here one works
in the integral linearization before applying contravariant
cochains. Composites giving zero do so by actual equalities of
maps with coefficients collected. Rational coefficients in the
matrices are allowed for rational realizations.
\end{enumerate}
There is a finite stratification by smooth locally closed
$k$-schemes, independent of coefficient and precision, with
the following property. For any embedding $k\hookrightarrow K$
as above, each $K$-point of a stratum has a closed coordinate
polydisc \emph{in that stratum} on which all the conclusions
of Theorem~\ref{disc} about $\mathcal R_b^i$ hold for the
specified groups and operations. The radius can depend on the
point, the diagram and $b$.
\end{theorem}

\begin{proof}
\emph{Choosing the strata.}
It is enough by Noetherian induction to work over a dense smooth
open of an integral base. We record why one open works for all
finite coefficients. Write $\Lambda=\Z/n$, with $n$ arbitrary.
We will obtain complexes with locally constant constructible
cohomology and with formation commuting with passage to geometric
fibres, for every $n$. After extending the ground field we use
the same construction. Finiteness of the list and the dimension
bounds below are independent of $n$.

For a smooth proper family the assertion is smooth proper base
change. The following two reductions show that after shrinking
the base we can use only finitely many such families, Tate
twists, shifts and exact triangles.
\begin{enumerate}
\item On a smooth quasi-projective generic fibre choose a smooth
projective compactification with strict normal crossings boundary
by resolution in characteristic zero \cite{Hir}. Spread the
compactification, its labelled divisors and intersections over
a dense open, retaining smoothness of the strata and transversality
over the base. Remove the divisors one at a time. At each step
the divisor in the current open is smooth over the base, and is
itself the complement of earlier cuts in the corresponding proper
divisor. For a smooth divisor $i$ with open complement $j$ the
triangle
\[
  i_*\Lambda(-1)[-2]\longrightarrow\Lambda
       \longrightarrow Rj_*\Lambda\longrightarrow
\]
is the relative purity triangle \cite[Exp.\ XVI, \S3]{SGA}.
It restricts to the corresponding triangle on a geometric fibre.
In codimension one this compatibility also follows from the
Kummer boundary of a local equation, which remains a parameter
on the fibres. Apply derived direct image to the base and induct
also on the intersections. A smooth quasi-projective generic
fibre here may first be spread with its chosen open immersion.
\item In general discard nilpotents on the generic fibre and take a
proper resolution $Y\to X$ with $Y$ smooth quasi-projective, an
isomorphism over a dense open meeting every component. Use
Chow's lemma before resolution if needed. Let $Z$ be the reduced
complement, $E$ its reduced inverse image. The triangle of
ordinary cochains on the base has terms
\[
        C(X)\longrightarrow C(Y)\oplus C(Z)
             \longrightarrow C(E)\longrightarrow ,
        \qquad C(X)=Rf_{X*}\Lambda .
\]
Before pushforward this follows by checking geometric stalks
on $X$ and using proper base change. The two boundary terms
$Z,E$ have lower dimension on the generic fibre. Spread this
finite induction, keeping the proper maps, open isomorphisms
and reduced closed sets up to nilpotents. The triangles commute
with restriction to fibres by their construction. Nilpotent
thickenings have the same \'etale site.
\end{enumerate}
All choices were made over a function field and involve finite
presentations. In particular a generic isomorphism, the
factorizations above and equalities of prescribed open complements
hold on some common dense open. For nilpotents retain the ideal
inclusions and powers witnessing equality of radicals. Taking
derived direct images and using the comparison maps to fibres
in the triangles proves the base-change assertion by induction.
The long exact sequences give local constancy, since finite
locally constant sheaves are closed under subquotients by
morphisms between them and extensions. The same proof works
over each new base field, without shrinking again.

Compact supports are computed on a proper compactification
relative to the base, by the fibre of restriction to the closed
boundary. For a proper arrow take the graph compactification
over one for the target. For an open immersion take nested
boundaries. Common proper dominations compare choices by
excision. Thus these operations, pairs and triples are also
computed on finite diagrams with the base-change property.
For (3) use the filtration by complex degree, or iterate
cones on the finite diagram. Pullbacks, products, maps of
diagrams and boundaries are defined before taking cohomology,
and the base-change maps respect them. More explicitly, one
may use cochains functorial on the site, with total differential
given by the alternating convention. Apply derived direct image
to the whole finite complex. Stupid truncation reduces the
base-change assertion to its individual terms. This avoids
choosing splittings of the resulting long exact sequences.
There is one finite degree range by the smooth proper bound
and the finitely many shifts and cones.

\emph{Prime-to-$p$ transport.}
Choose a common disc given by Lemma~\ref{tube} for the smooth
proper terms. The Tate twists are geometrically constant.
Over $D_C$ the class of complexes with constant finite
prime-to-$p$ cohomology sheaves is closed under the triangles
above. To see the only extension issue, for $\ell\ne p$ we have
\[
 H^1(D_C,\F_\ell)=0 .
\]
Indeed apply \cite[Thm.\ 4.9]{ItU} to the origin in affine space
over $\mathcal O_C$. A sufficiently small closed tube is a
polydisc and has the prime-to-$p$ cohomology of the origin.
Rescaling identifies it with the given polydisc. Alternatively
one can use Kummer theory on the Tate algebra. An extension of
two constant finite $\ell$-primary sheaves has geometric
monodromy in the additive group of homomorphisms from the
quotient to the subobject. This finite $\ell$-group has no
nontrivial image of the geometric fundamental group by the
vanishing above. Kernels and cokernels between constant
sheaves are constant. Decompose a general finite coefficient
into its primary parts. Evaluation on sections now applies to
the pullbacks of the algebraic cohomology sheaves themselves,
so gives all the maps on the actual groups. This step uses
proper analytic comparison only on the initial proper terms.

\emph{The two assertions at $p$.}
Trivialize the finitely many requested finite levels geometrically
as in Theorem~\ref{disc}. For rational $p$-adic cohomology the
preceding algebraic construction for all $n=p^a$ gives lisse
$\Q_p$-sheaves. In detail the fibres are inverse systems of
finite modules with continuous fundamental group action. The
limits are finitely generated over $\Z_p$ by ordinary finiteness
and comparison in characteristic zero (also by the triangles above).
The finite systems have vanishing $\lim^1$ in each degree.
The limit lattice modulo torsion, tensored with $\Q_p$, thus
gives the claimed local system. These assertions also apply to
total complexes. One can clear denominators in a rational
differential by rescaling the terms successively in the bounded
complex, then clear denominators in maps before rationalizing.

The fibre of each of these local systems at the centre is de Rham.
One must check this for the entire cohomology under consideration,
since an arbitrary extension of de Rham representations need
not be de Rham. Use Beilinson's equivariant period morphism
\cite[(3.5.5) and Thm.\ 3.6]{BeilD}. For a finite diagram use its
construction by maps of complexes of presheaves and derived
sections in \cite[\S\S3.4--3.5]{BeilD}. The maps, including
the intermediate quasi-isomorphisms, are natural before passage
to cohomology. Thus the comparison with $B_{\rm dR}$ coefficients
can be totalized on a finite diagram, just as in the simplicial
descent step of the proof of that theorem. For (3) evaluate the
presheaves on each term, extend additively to the matrices and
then totalize. The two sides are compared by a zigzag of
objectwise quasi-isomorphisms after scalar extension. Over $K$
the de Rham complex before extending scalars has trivial Galois
action. This proves admissibility on the resulting groups,
including the relative groups computing compact supports.

Restrict to a closed coordinate polydisc around the centre.
Liu--Zhu \cite[Thm.\ 3.9(ii)--(v)]{LZ} now gives de Rham local
systems in the relative sense with their functorial filtered
connections. Shrink to a common disc on which each connection
has a full basis of horizontal sections. Indeed, trivialize on
an initial disc with coordinates $t_i$ centred at the chosen point.
The commuting covariant derivatives $\nabla_i$ are bounded
operators there in the Gauss norm. For each member $e$ of the
frame the series
\[
          \sum_{\nu\in\mathbb N^d}
          \frac{(-t)^\nu}{\nu!}\,\nabla^\nu e
\]
converges on a smaller disc since $|\nu!|^{-1}\le
p^{|\nu|/(p-1)}$. Termwise differentiation gives zero covariant
derivative and the values at the centre are the original frame.
Shrink once more to retain invertibility. Apply
\cite[Thm.\ 6.1 and Rem.\ 6.3]{Betts}. Tensor naturality gives
compatibility with the maps between these sheaves, including
connecting maps and products. Pullback of the connections and
the characterization by horizontal transport give the same
compatibility on field extensions as in Theorem~\ref{disc}.
\end{proof}

One cannot omit the restriction to strata. For example, in the
finite family $z^2=t$ over the line the dimension of geometric
$H^0$ drops from two to one at zero. No choice of a smaller
ambient disc removes that jump.

\section{Arithmetic models at one or several places}\label{s:number}

An arithmetic model here is a variety over a number field
whose base change at a specified place has the prescribed
\emph{cohomological data}. The original variety need not descend.

\begin{theorem}[One arithmetic diagram]\label{onemodel}
Let $X$ be a finite diagram over $K$, with the operations in
Theorem~\ref{strata}, and fix $b$. There are a number field
$F\subset K$ dense in $K$ and an $F$-diagram $Y$ with
isomorphisms of all the specified data
\[
               \mathcal R_b^i(X)\ \simeq\ \mathcal R_b^i(Y_K).
\]
The same $Y$ works in every degree at every coefficient in the
list, and after restriction to every finite extension of $K$.
It can be chosen arbitrarily close on any given finite
presentation, fixing algebraic constants. Smoothness, properness
and specified projective embeddings can be retained when present.
\end{theorem}

\begin{proof}
Choose a dense number subfield $F_0\subset K$. For example,
approximate the minimal polynomial of a primitive element of
$K/\Q_p$ by one over $\Q$. Hensel's and Krasner's lemmas give a
nearby algebraic root generating $K$ over $\Q_p$.
Adjoin all the specified algebraic constants. Spread the diagram
over a finitely generated $F_0$-subalgebra $A\subset K$ using
one occurrence of each repeated coefficient. This includes the
chosen maps and their equalities, open and closed conditions,
and the operations, with their chosen compactifications if needed.
Finite presentation and shrinking the generic open retain the
indicated geometric properties. The $K$-point $s$ given by
inclusion lies over the generic point of $\Spec A$.
Thus we may work on a smooth dense open contained in the
generic stratum of Theorem~\ref{strata}. In particular the
prescribed identities are retained even if the original
presentation lay on a discriminant locus.

In \'etale coordinates over $F_0$ approximate the coordinates
of $s$ by elements of $F_0$ and use the analytic inverse chart
through $s$. The resulting points in the disc are algebraic
over $F_0$, since the fibres of an \'etale chart are
zero-dimensional of finite type. Take one of them meeting all
the prescribed neighbourhood conditions. Its field of definition
in $K$ contains $F_0$ and has the desired completion. Apply
Theorem~\ref{strata} on the disc.
\end{proof}

The proof of \href{\ar/V/paper.tex\#L43769-L43830}{\cite{OA}, V,
Cor.\ 52.4} chooses an arithmetic fibre after specifying a
\emph{finite} list of coefficient primes. The comparison in
\href{\ar/VI/paper.tex\#L74214-L74242}{\cite{OA}, VI, Rem.\ 113.4}
uses two positions at a time. Here the choice of fibre works before
any finite list of prime-to-$p$ coefficients is specified. In particular a finite exceptional set depending on
$Y$ can now be used as a single exceptional set for $X$.
This strengthens that approximation step. It does not improve
the list of primes in the rational weight statement of V,
which already includes every coefficient prime.

\paragraph{Several base places.}
One can also prescribe finitely many local problems in a
common family. This varies the residue characteristic as well
as the coefficient. It is important to specify the compatibility
condition on the parameters.

\begin{theorem}[Simultaneous local conditions]\label{manyplaces}
Let $S$ be smooth and geometrically integral over a number
field $E$ and let a finite diagram of smooth proper families
on $S$ be given. More generally use a smooth geometrically
integral stratum of Theorem~\ref{strata}. For each of finitely
many finite places $v$ give a nonempty finite list
\[
      (K_{vi}/E_v,\ s_{vi}\in S(K_{vi}),\ b_{vi})
\]
with $K_{vi}/E_v$ finite. There exist a finite extension $F/E$
and one $s_*\in S(F)$ such that at \emph{every} place $w$ of
$F$ over a listed $v$ there is an $E_v$-identification
$F_w\simeq K_{vi}$ for a listed index $i$ and the fibre at
$s_*$ has the same $\mathcal R_{b_{vi}}^*$ as the fibre at
$s_{vi}$. Every index occurs. The local parameters can be
required to lie in prescribed neighbourhoods. One can take
$F$ linearly disjoint over $E$ from a prescribed finite extension.
When there is just one entry $K_{v1}=E_v$ at each $v$, one can
take $F/E$ Galois, split completely at those places.
\end{theorem}

\begin{proof}
Choose open neighbourhoods around the listed points small
enough for the transports. The local residue prime plays the
role of $p$ in each. Enlarge the field to be avoided to a
finite Galois extension $M/E$. In the last case the result is
immediate from the Moret--Bailly theorem in the form
\cite[Prop.\ 3.1.1]{BLGGT}, taking both ground fields there
equal to $E$ and taking the local extensions to be trivial.

In general put $d_v=\sum_i[K_{vi}:E_v]$ and take $d$ divisible
by all $d_v$. Over $E_v$ form the product of $d/d_v$ copies of
the indicated list of fields, a degree-$d$ \'etale algebra.
It is presented by a monic separable polynomial, using distinct
translates of primitive elements for repeated factors.
Weak approximation of the coefficients, with one additional
Eisenstein condition at a place unramified in $M$, gives a field
$E'/E$ of degree $d$ with precisely these completed algebras.
Indeed the separable factorization type with the specified
fields persists by Hensel and Krasner. The polynomial is still
Eisenstein over $M$ at a place over the additional place,
so $E'$ is disjoint from $M$. Each chosen factor now has its
own place of $E'$ and a chosen identification. Apply the last
case over $E'$ to $S_{E'}$ at all these places, avoiding $ME'$.
The resulting $F/E'$ is split there and disjoint from $ME'$
over $E'$. The degree formula gives disjointness of $F$ and $M$
over $E$. Each lift of each factor satisfies the prescribed
condition. No normality of $F/E$ is required in this case.
\end{proof}

\paragraph{Why the bound at the residue prime is necessary.}
Take $K=\Q_p$ and Tate curves of parameters $q=pu$,
$u\in 1+p^2\Z_p$. Their rational Tate modules are extensions of
$\Q_p$ by $\Q_p(1)$ classified by the Kummer classes of $q$
\cite{TateK}. Indeed compatible roots of $q$ lift the quotient
generator in the multiplicative uniformization. These nonsplit
extensions are isomorphic as representations only if the
extension lines coincide, since the cyclotomic subline is
intrinsic. In valuation and logarithm coordinates the lines are
spanned by $(1,\log u)$, all different. The same distinction
holds on dualizing to $H^1$.

There are only countably many number-field varieties with
embeddings of their fields in $\Q_p$. Thus even existence for
one arbitrary input fails if one demands the full rational
$p$-adic representation. Matching the actual modules modulo
$p^a$ for all $a$ would also be too strong for elliptic curves.
Even separately chosen isomorphisms at every level yield a
compatible chain by finite branching, using reduction on the
free Tate lattices. Rationalization would contradict the same
example. Theorem~\ref{onemodel} lets $b$ be arbitrarily large
\emph{before} the choice of $Y$.

\section{How many digits of inertia determine monodromy?}\label{s:digits}

The arithmetic model preserves all levels away from $p$. We now
ask how much of one such tower is enough after ramification.
This is a local calculation, independent of all the conditional
inputs in the paper.

Fix a uniformizer $\pi$ of $K$, compatible roots of $\pi$ and a
basis of $\Z_\ell(1)$, where $\ell\ne p$. Write $c_\pi$ for the
scalar Kummer cocycle. Let $T$ be a free $\Z_\ell$-module of rank
$r$ with continuous $G_K$-action $\rho$ and quasi-unipotent
inertia. On a sufficiently small open inertia group write
\[
  \rho(g)=\exp(c_\pi(g)D),\qquad
  R(w)=\exp(-c_\pi(w)D)\rho(w)\quad(w\in W_K).
\]
Here $D$ is the nilpotent logarithm normalized using $\pi$.
The Weil representation $R$ has finite inertia and
$R(w)D R(w)^{-1}=\chi_\ell(w)D$ by the usual monodromy
construction \cite[\S8]{DelWD}. On inertia $R$ commutes with
$D$. Changing the basis restores the Tate input of $D$.
If $p$ itself is used instead of $\pi$, the corresponding
logarithm is $D/e(K/\Q_p)$. We keep $\pi$ when passing to
a finite extension $L/K$, of ramification index $e=e(L/K)$.
Set $a=v_\ell(e)$ and $T_m=T/\ell^mT$.
For intertwiners in this section one can take $r$ to be a
common upper bound for both ranks.

\begin{theorem}[Precision in the large prime range]\label{digit}
Suppose $\ell>r+1$. Then $D$ is integral. For every $L/K$ as
above and every $n\ge1$, the $G_L$-module $T_{n+a}$ determines
on $T_n$ the reduction of $D$ and the reduction of $R|_{W_L}$,
functorially for intertwining maps at the given precision.
For $a\ge1$ the bound $n+a$ is optimal in this sense even for
elliptic curves. For $n=1$, level $a$ can fail even to determine
the rank of the reduced operator.
\end{theorem}

\begin{proof}
Choose $\sigma\in I_L$ with tame $\ell$-coordinate one relative
to a uniformizer of $L$. Then $c_\pi(\sigma)=e$, since units
have compatible prime-to-$p$ roots over the maximal unramified
extension. The order of $R(I_K)$ is prime to $\ell$, since a
matrix of exact order $\ell$ over $\Q_\ell$ would require
dimension at least $\ell-1$ by the cyclotomic polynomial.
For $K$ itself take such an element $\tau\in I_K$ and let $h$
be the order of $R(\tau)$. Then
\[
         D=h^{-1}\log(\rho(\tau)^h)
\]
is integral. The logarithm of the unipotent matrix is a
polynomial of degree at most $r-1$, with denominators units
at $\ell$. The same holds for exponentiation of $D$.
Consequently $R$ preserves the lattice.

In the finite cyclic group generated by $\rho(\sigma)$ on
$T_{n+a}$ take its $\ell$-primary component $U$. The commuting
factors $R(\sigma)$ and $\exp(eD)$ have orders prime to $\ell$
and a power of $\ell$, respectively, on that module. For the
second assertion use the binomial theorem in characteristic
$\ell$ and the congruence kernel. Thus $U=\exp(eD)$ at this level.
With $u=e/\ell^a$ the answer is
\begin{equation}\label{digitformula}
 D\bmod\ell^n=u^{-1}\frac{\log U}{\ell^a}\bmod\ell^n .
\end{equation}
The division is the canonical inverse to multiplication by
$\ell^a$ from $T_n$ to $\ell^aT_{n+a}$. The formula factors
through $T_n$ on the source as well. This also explains why no
choice of lift of the finite matrix affects the answer. The
formula for $R$ now recovers it on $W_L$. To compare two
representations, take the primary component by a single exponent
on the two cyclic groups, using the Chinese remainder theorem.
All steps then commute with an intertwining map.

\paragraph{Sharpness for maps.}
Take the Tate curve of parameter $\pi$ and a compatible
root $\pi^{1/\ell^a}$. Put $L=K(\pi^{1/\ell^a})$, so $e=\ell^a$
by Eisenstein. Its Tate module has matrices
\[
       \rho(g)=\begin{pmatrix}\chi_\ell(g)&c_\pi(g)\\0&1\end{pmatrix},
       \qquad D=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
On $G_L$ the upper-right entries are multiples of $\ell^a$.
The diagonal matrix $\operatorname{diag}(1+\ell^{n-1},1)$
therefore gives an automorphism at level $n+a-1$, but its
reduction to level $n$ does not commute with $D$. One can
also use the determinant-one matrix with reciprocal second
entry, since $\ell>3$. Hence no recovery natural for the
available automorphisms is possible at that level.

\paragraph{Sharpness even for distinguishing two objects.}
Take also an elliptic curve over $K$ with good reduction.
First make a finite unramified extension trivializing its
$\ell^a$-torsion and $\mu_{\ell^a}$, then adjoin
$\pi^{1/\ell^a}$. The ramification index is still $\ell^a$.
The two full $G_L$-modules at level $a$ are both trivial of
rank two. The first monodromy operator has rank one and the
second is zero. Dualizing gives the same distinction for $H^1$.
\end{proof}

For example, take $K=\Q_7$, $\pi=7$, $\ell=5$, $a=2$ and
the good curve $y^2=x^3-x$, of discriminant $64$. After the
unramified step and adjoining $7^{1/25}$, the two inertia
matrices at the indicated generator, in suitable bases of
the Tate modules, are
\[
       \begin{pmatrix}1&0\\0&1\end{pmatrix},
       \qquad
       \begin{pmatrix}1&25\\0&1\end{pmatrix}.
\]
They agree modulo $25$. Modulo $125$ the coefficient of $5^2$
in the upper-right entry is $0$ or $1$. A change of generator
can multiply the nonzero answer by a unit. The invariant is
the rank of the resulting operator, not the chosen matrix entry.

\subsection{When the first digit vanishes}\label{s:vanish}

The coefficient of an individual matrix entry depends on the
basis. The first possible operator in \eqref{digitformula} is
intrinsic up to the Tate coordinate. If $a>0$, it can also be
read as $(U-1)/\ell^a$ modulo $\ell$, up to the unit $u$.
For $a=0$ use the logarithm. In both cases its vanishing is
equivalent to $U=1$ on $T_{a+1}$.

\begin{corollary}[The elliptic curve test]\label{jtest}
Let $E/K$ be an elliptic curve and let $\ell\ne p$.
Here the unipotent part means the characteristic-zero
unipotent factor on inertia, reduced on the lattice. For
$\ell>3$ it is also the primary part $U$ used above.
Normalize $v_K(\pi)=1$. Set
\[
             d_E=\max(0,-v_K(j(E))) ,
             \qquad d_E=0\text{ if }j(E)=0 .
\]
If $d_E=0$, the unipotent part is trivial at all levels.
Otherwise the first level on which it is nontrivial over $L$
is exactly
\begin{equation}\label{jlevel}
                   1+a+v_\ell(d_E).
\end{equation}
In particular the first possible digit is nonzero precisely
when $v_K(j(E))<0$ and $\ell\nmid -v_K(j(E))$.
\end{corollary}
\begin{proof}
These are the classical potential reduction and Tate curve
criteria \cite[VII.5.5, VII.7 and C.14.1]{TateK} with the
normalization of \secname{s:digits}. For integral $j$ the curve has potentially
good reduction and $D=0$. Otherwise it is a quadratic twist,
possibly trivial, of the Tate curve with parameter $q_E\in K$
of valuation $d_E$, by the expansion $j=q_E^{-1}+744+\cdots$.
The quadratic factor does not affect the unipotent part.
The unit in $q_E=\pi^{d_E}u_E$ contributes nothing on inertia.
In the Tate basis $D=d_E E_{12}$, where $E_{12}$ has a single
one in position $(1,2)$. Thus the unipotent factor of
$\rho(\sigma)$ is $1+e d_E E_{12}$, giving
\eqref{jlevel}. The first nonzero scalar in this basis is
$u\,d_E/\ell^{v_\ell(d_E)}$ modulo $\ell$.
\end{proof}

For the example above $j=1728$ on the good curve and $d_E=1$
on the Tate curve. Changing its parameter to $7^5$ makes
$d_E=5$. The entry then vanishes even modulo $125$ and first
appears modulo $625$. Vanishing at one level cannot by itself
certify good reduction. The test only concerns the unipotent
part. A potentially good curve can have nontrivial finite
inertia. In particular at $\ell=2,3$ the primary component
of a finite matrix need not be the reduction of its unipotent
factor. For recovery from torsion alone see
Theorem~\ref{firstcost}. Compare \cite{Prav} for a different question about
reading reduction types from torsion with extra data.

\subsection{The geometric component group}

There is a useful classical way of doing the test in higher
dimension, even at small $\ell\ne p$. Let $A/K$ have semistable
reduction, dimension $g$ and toric rank $t$. Write $\Phi$ for
the \emph{geometric} component group of its N\'eron model.
The rational Tamagawa number alone does not give the data
below. Write $T=T_\ell A$.

\begin{proposition}\label{component}
The nonzero elementary divisors of $D$ on $T$ are
$\ell^{b_1},\ldots,\ell^{b_t}$, up to units, where
\[
               \Phi[\ell^\infty]\simeq
                 \bigoplus_{i=1}^{t}\Z/\ell^{b_i}
\]
with zero exponents allowed. Over $L$ the exponents for
$\rho(\sigma)-1$ are $a+b_i$. In particular the rank of the
first possible digit is
\[
                   t-\dim_{\F_\ell}\Phi[\ell].
\]
\end{proposition}
\begin{proof}
Grothendieck's semistable inertia theorem
\cite[Exp.\ IX, \S\S3, 9]{SGA7} gives
$\rho(g)=1+c_\pi(g)D$ on $I_K$, $D^2=0$. In particular $D$
is integral by evaluating at a tame generator. We recall
the elementary count behind the component group formula.
Over the strict henselization, reduction identifies
$T_m^{I_K}$ with the $\ell^m$-torsion of the geometric special
fibre. Indeed sections extend by the N\'eron property,
smoothness lifts special points, and multiplication by
$\ell^m$ is bijective on the kernel of reduction by Hensel's
lemma. On the connected part multiplication is surjective
on geometric points, with kernel of order $\ell^{m(2g-t)}$,
by the torus and abelian parts. Hence
\[
               |\ker(D:T_m\to T_m)|
                =\ell^{m(2g-t)}|\Phi[\ell^m]|.
\]
If $D$ has rank $s$ and nonzero elementary divisors
$\ell^{c_i}$, the left side has exponent
$m(2g-s)+\sum_i\min(m,c_i)$. Large $m$ gives $s=t$.
First differences in $m$ give equality of the lists of
positive exponents. The extension formula follows from $eD$.
\end{proof}

For a Jacobian take a regular semistable model, after unramified
extension to split the components and nodes. Orient its geometric
dual graph. On the integral cycle lattice use the ordinary edge
dot product. Its rank is $t$ and its Gram matrix presents $\Phi$
by the monodromy pairing \cite[Thm.\ 2.3 and Cor.\ 2.4]{BR}.
Thus the whole first digit vanishes precisely when this Gram
matrix is zero modulo $\ell$.

Here is the same criterion without matrices. Discard bridges
and put two edges together when they belong to the same simple
cycles. For every resulting class count its edges. The criterion
is divisibility of \emph{every} such count by $\ell$.
Indeed a cycle has equal coordinates up to fixed signs on each
class by the two-edge cut equation. Conversely each class is
the intersection of two simple cycles, allowing repetition
\cite[Lemmas 2.3.2 and 3.3.1]{CV}. The dot product of their
oriented cycles is the class size up to sign. This also gives
the criterion modulo every $\ell^m$. A node of thickness $h$
is counted by its chain of $h$ edges in a regular model.
Compare Chiodo's common-circuit divisibility criterion
\cite[Prop.\ 5.4.1 and Cor.\ 5.5.1]{Chiodo}.
These reductions are applications of known geometric results.

\section{Integral precision at small coefficient primes}\label{s:small}

We retain the notation of \secname{s:digits}. Here there is no
lower bound on $\ell\ne p$. For $s\ge1$ put
\[
 c(s)=v_\ell\big(\operatorname{lcm}(1,\ldots,s-1)\big),
 \qquad c(1)=0 .
\]
Thus $c(s)$ for $s>1$ is the largest $k$ with $\ell^k<s$.
The empty least common multiple is one.
In this section functorial recovery is for intertwiners in
a fixed rank $r$, with the same scaling on both sides.
At $\ell=3$, for example, include a rank-two Tate lattice
with uniformizer parameter in its direct sum with two trivial
lines. This is an exact intertwiner, but $c(2)=0$ and $c(4)=1$.
Scaling each side by its own rank would give a nonzero operator
on the source modulo three and zero on the target.

\begin{theorem}\label{smalldigits}
For $r\ge1$ the endomorphism $\ell^{c(r)}D$ of the rational
representation preserves $T$. The exponent is best possible
in rank $r\ge2$ if one ranges over all such lattices.
Put $d=\lceil r/\ell^a\rceil$. For every $n\ge1$ the reduction
of $\ell^{c(r)}D$ on $T_n$ is determined functorially by
$T_m|_{G_L}$ at
\begin{equation}\label{deepdigit}
                  m=n+a+c(2d)-c(r).
\end{equation}
In particular $n+a+1$ always suffices and $n+a$ suffices
when $a>0$. At $a=0$ the additional digit can be necessary,
even for arbitrarily large $n$ if the rank can vary.
This assertion is for the scaled logarithm alone.
\end{theorem}

\begin{lemma}\label{logbound}
Let $X$ be an integral square matrix with $X^s=0$ modulo
$\ell$. The series $\log(1+X)$ converges and
$\ell^{c(s)}\log(1+X)$ is integral. If $Y$ is another such
matrix and $f$ is an integral rectangular matrix satisfying
$Xf-fY=0\bmod\ell^m$, then
\[
 \log(1+X)f-f\log(1+Y)
       \ \in\ \ell^{m-c(2s)}\operatorname{Mat}(\Z_\ell).
\]
\end{lemma}
\begin{proof}
The $i$th term has valuation at least
$\lfloor i/s\rfloor-v_\ell(i)$, which tends to infinity and
is at least $-c(s)$. Indeed if $v_\ell(i)=c(s)+j$ with
$j\ge1$, then $i\ge s\ell^{j-1}$ and $\ell^{j-1}\ge j$.
For the second assertion use the first on
\[
 \begin{pmatrix}X&(Xf-fY)/\ell^m\\0&Y\end{pmatrix}.
\]
It has nilpotence index at most $2s$ after reduction.
The corresponding off-diagonal block of the logarithm of
one plus this matrix is the claimed difference divided by
$\ell^m$, by the telescoping formula for powers.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{smalldigits}]
Inside $I_L$ take a generator $\sigma$ of a pro-$\ell$ Sylow
subgroup, normalized by $t_{\ell,L}(\sigma)=1$. This subgroup
maps isomorphically to the $\ell$-component of the tame quotient
since the kernel is pro-prime-to-$\ell$. It lies in a pro-$\ell$
Sylow subgroup of $I_K$. On that group $t_{\ell,K}$ is also an
isomorphism, so $\sigma=\tau^e$ for the similarly normalized
generator $\tau$ there. These assertions follow from Sylow
theory on the finite quotients and compactness. Equivalently
one may take the $\ell$-part of the procyclic subgroup generated
by an element of tame coordinate one, then extend the subgroup
to a Sylow subgroup in $I_K$.

The matrix $\rho(\tau)$ is unipotent modulo $\ell$. Its
convergent logarithm is $D$. To see this, raise to an
$\ell$-power killing the finite inertial part and use the
polynomial logarithm of the resulting unipotent matrix.
The convergent logarithm of a positive integral power is that
power times the logarithm, by the one-variable series identity
on the open unit disc, applied to the topologically nilpotent
matrix $\rho(\tau)-1$. This proves integrality with the
stated exponent by Lemma~\ref{logbound}.

Now $\log\rho(\sigma)=eD$. Moreover $(\rho(\sigma)-1)^d=0$
modulo $\ell$, since taking the $\ell^a$-th power in
characteristic $\ell$ raises the nilpotent part to that power.
For an intertwiner modulo $\ell^m$ lift its matrix arbitrarily
and apply the second part of Lemma~\ref{logbound} with $s=d$.
After multiplication by $\ell^{c(r)}/e$ the difference is
zero modulo $\ell^n$. This proves functorial recovery, including
independence of the lift used to calculate the series. In
particular one can compute the matrix by a finite truncation
using the valuation bound in that lemma. The formula has
$m\ge n$ since $r-1<\ell^a d$. We have $c(2r)\le c(r)+1$.
If $a>0$, then $2d-1\le r$ and strict inequality holds for
even $r$. Equality for odd $r>1$ can occur only for $\ell=2$,
when $r$ is not a power of $\ell$. Thus $c(2d)\le c(r)$,
also for $r=1$.

\paragraph{Sharp denominator.}
Use the free rank-$r$ module $\Z_\ell[x]/(x^r)$. Write $z=1+x$.
Let $g$ act by substitution $z\mapsto z^{\chi_\ell(g)}$
followed by multiplication by $z^{c_\pi(g)}$. Binomial
series define the action and the cocycle identity is the
representation law. The logarithm on inertia is multiplication
by $\log(1+x)$. Its coefficient of $x^{\ell^{c(r)}}$ has
valuation $-c(r)$. These examples are abstract local lattices.
We do not claim they are all individual geometric cohomology groups.

\paragraph{A lost digit at every depth.}
Take $L=K$, $r=\ell^n$, $s=\ell^{n-1}$ and compare the two rings
\[
 A_0=\Z_\ell[x]/(x^r),\qquad
 A_1=\Z_\ell[x]/\big(((1+x)^\ell-1)^s\big).
\]
Both carry the preceding action. In $A_1$, $x$ is nilpotent
modulo $\ell$, so the binomial series converge and substitution
by a unit power preserves the relation. Inertia is quasi-unipotent.
The two monic relations agree modulo $\ell^n$ by iterated
powering of congruences, starting with
$(1+x)^\ell-1\equiv x^\ell\bmod\ell$.
Thus the identity in the power bases identifies the full
$G_K$-modules at level $n$.

On $1$ the scaled logarithm is $\ell^{n-1}\log(1+x)$.
In $A_1$ put $w=(1+x)^\ell-1$. Since $w^s=0$, over $\Q_\ell$
we have
\[
  \ell^{n-1}\log(1+x)
     =\ell^{n-2}\log(1+w)
     =\ell^{n-2}\sum_{j=1}^{s-1}(-1)^{j-1}w^j/j .
\]
This polynomial has degree at most $\ell(s-1)=r-\ell$ in
$x$, and is zero if $n=1$. Its coefficient of $x^{r-1}$
therefore vanishes. In $A_0$ that coefficient is
$(-1)^{r-2}\ell^{n-1}/(r-1)$, of valuation $n-1$.
The identification at level $n$ fails to intertwine the scaled
logarithms modulo $\ell^n$. This proves the claimed necessity.
\end{proof}

\subsection{The exact cost of deciding vanishing}\label{s:cost}

One can give a sharp answer in every rank if the question is
whether the first digit of the integral operator is zero.
In this paragraph $r\ge2$,
\[
 c=c(r),\qquad h=\ell^c,\qquad P=\ell h,\qquad
           \Delta=hD,\qquad h<r\le P .
\]
Choose $\sigma$ as in the proof of Theorem~\ref{smalldigits}
and set $B=\rho(\sigma)$. Thus $B=\rho(\tau)^e$ with
$e=\ell^a u$ and $u$ a unit.

\begin{theorem}[First digit in every rank]\label{firstcost}
Among all quasi-unipotent local lattices of rank $r$, the
least positive level $m$ at which $T_m|_{G_L}$ always determines
whether $\Delta=0\bmod\ell$ is
\begin{equation}\label{firstcosteq}
 m_*=
 \begin{cases}
  1, & a\le c,\quad r<(\ell-1)h,\\
  2, & a\le c,\quad r\ge(\ell-1)h,\\
  1+a-c,&a>c .
 \end{cases}
\end{equation}
This same level determines the entire first digit functorially.
Sharpness is uniform over fields and extensions of the
specified ramification valuation. The examples below work
over any $K$ with an appropriate $L$.

There is also a test at every depth $n\ge1$. Put
\[
 b=\begin{cases}
     \max(a,c),& r<(\ell-1)h,\\
     \max(a,c+1),&r\ge(\ell-1)h,
    \end{cases}
 \quad M=n+b-c,\quad V=B^{\ell^{b-a}}.
\]
Then $\Delta=0\bmod\ell^n$ if and only if $V=1\bmod\ell^M$,
with one additional possibility at $\ell=2$, namely
$V=-1\bmod 2^M$. Thus a power test suffices. We discuss optimality at
higher levels below.
\end{theorem}
\begin{proof}
Over $\Q_\ell$ the primitive roots of unity of order
$\ell^j$, $j\ge1$, occur in full orbits of size
$\phi_j=(\ell-1)\ell^{j-1}$, by Eisenstein after translation.
Only $\ell$-power orders occur for $\rho(\tau)$.
Hence $V$ is unipotent except possibly when
$\ell=2$, $r=P$ and $b=c+1$ with an orbit of order $2P$.
It fills the dimension, so $\Delta=0$ and $V=-1$.
In the unipotent case $\log V=\ell^{b-c}u\Delta$.
On nilpotent matrices divisible by $\ell^j$ with $j\ge1$ both
$\log(1+X)$ and $\exp(X)-1$ preserve divisibility by $\ell^j$,
including at $2$, by $v_\ell(i!),v_\ell(i)\le i-1$.
This proves the test. A unipotent $V$ cannot be $-1\bmod4$,
since the nilpotent $(V-1)/2$ would reduce to the identity.
Here $M\ge2$ at $\ell=2$.

For the full operator at the stated level, when $a>c$
use \eqref{deepdigit} with $d=1$. When $a\le c$ and $m_*=2$,
$V=1+\ell Z$ since $\rho(\tau)$ is unipotent modulo $\ell$
and $P\ge r$. Directly from the series,
\[
 u\Delta\equiv\ell^{-1}\log V\equiv
 \begin{cases}
       Z & \ell>2,\\
       Z-Z^2 & \ell=2
 \end{cases}
 \pmod{\ell}.
\]
Computing $Z$ modulo $\ell$ uses only level two.

In the remaining case $\ell$ is odd, $a\le c$ and
$r<(\ell-1)h$. Write $X=\rho(\tau)^u-1$. Its characteristic
polynomial is a product of $x$ and translated cyclotomic
polynomials $\Phi_{\ell^j}(1+x)$ with $j\le c$. Each such
factor is $x^{\phi_j}$ modulo $\ell$. Modulo $\ell^2$ the
difference from $x^r$ can therefore contain only terms of
degree at least $r-h$, all divisible by $\ell$.
By Cayley--Hamilton, multiplication by $X^{P-r}$ gives
$X^P=0\bmod\ell^2$, since $P-h>r$ and $X^r=0\bmod\ell$.
Consequently every term of index $i\ge P$ in $h\log(1+X)$
is zero modulo $\ell$. Indeed if $t=\lfloor i/P\rfloor\ge1$,
its valuation is at least $2t-1-\lfloor\log_\ell t\rfloor$.
Below $P$ only the multiples of $h$ can contribute. Thus
\[
 u\Delta\equiv\sum_{j=1}^{\ell-1}
            \frac{(-1)^{j-1}}{j}(\bar B-1)^{j\ell^{c-a}}
             \pmod{\ell},
\]
using $\bar X^h=(\bar B-1)^{\ell^{c-a}}$. All the displayed
recipes commute with maps at the specified level.

\paragraph{Lower bounds.}
If $a\le c$ and $r\ge(\ell-1)h$, for odd $\ell$ compare
the two actions from the proof of Theorem~\ref{smalldigits}
on the quotients by
\[
             x^{(\ell-1)h},\qquad \Phi_P(1+x).
\]
At $\ell=2$ use $x^{h+1}$ and $x\Phi_P(1+x)$ instead.
The second relation in each pair divides $(1+x)^P-1$,
so unit substitutions preserve it and the logarithm is zero.
The two relations are identical modulo $\ell$. Hence the
full actions agree there. On the first ring the coefficient
of $x^h$ in $\Delta(1)$ is a unit.
Add trivial summands to reach rank $r$.

For $a>c$ use the same unipotent construction with relation
$x^{h+1}$ and take $L=K(\pi^{1/\ell^a})$.
Compare the action with the one given by the same substitutions
\emph{without} the multiplication by $z^{c_\pi(g)}$.
On $G_L$ this multiplication is the identity modulo
$\ell^{a-c}$, since $\ell^a\mid c_\pi(g)$ and
$v_\ell\binom{c_\pi(g)}{i}\ge a-v_\ell(i)\ge a-c$ for
$1\le i\le h$. Inertia on the substitution action is trivial.
Again the scaled logarithms differ already modulo $\ell$,
and trivial summands fill the remaining dimension.
\end{proof}

For instance at $\ell=5$ over the original field, rank three
requires only level one. Rank four can require level two.
Here the competing finite action is the cyclotomic one of
degree four. This ambiguity at small primes is distinct from
the loss caused by ramification in the elliptic example.

\subsection{Higher digits and the distinction between maps and objects}
\label{s:depth}

For $n\ge1$ let $m_0(n)$ be the least positive precision
deciding vanishing of $\Delta$ modulo $\ell^n$ for all such
lattices with $r,\ell,a$ fixed. Let $m_f(n)$ be the least
precision $m\ge n$ giving functorial recovery at depth $n$.
For the latter every intertwiner at level $m$ must intertwine
the answers upon reduction to level $n$.

\begin{theorem}\label{deeper}
With the notation of Theorem~\ref{firstcost}, put
$J=n+\max(0,a-c)$. Then
\[
                        J\le m_0(n)\le n+b-c .
\]
Thus $m_0(n)=J$ if $a>c$ or $r<(\ell-1)h$.
If $a>c$, then $m_f(n)=J$. If $a\le c$ and $r\ge(\ell-1)h$,
then $m_f(n)=n+1$ for every $n$.

In rank two the exact answer for deciding vanishing is
\[
 m_0(n)=\begin{cases}
  2 & n=1,\ a=0,\ \ell\in\{2,3\},\\
  n+a & \text{otherwise}.
 \end{cases}
\]
In particular at the two small primes, with $a=0$ and $n\ge2$,
deciding vanishing costs one digit less than functorial recovery.
\end{theorem}
\begin{proof}
The upper bound for $m_0(n)$ was proved above. For the lower
bound use the rank $h+1$ lattice
\[
           \Z_\ell[z]/(z^h-1)\ \oplus\ \Z_\ell v .
\]
Let $A$ act by multiplication by $z$ on the first summand
and send $v$ to $v+\delta\cdot1$. For $t\in\Z_\ell$ write
$S_t(z)=(z^t-1)/(z-1)$, defined by the binomial series
\emph{before} passing to the quotient. This converges since
$z-1$ is nilpotent modulo $\ell$. Thus $A^t v=v+\delta S_t(z)$.
For $w\in\Z_\ell^\times$ let $C_w$ fix $v$ and send $f(z)$ to
$S_w(z)f(z^w)$ on the first summand. The identities
$C_w C_{w'}=C_{ww'}$ and $C_w A=A^w C_w$ follow first for
positive integral powers and then by continuity. Hence
$g\mapsto A^{c_\pi(g)}C_{\chi_\ell(g)}$ is a representation.
It is quasi-unipotent on inertia. Since $A^h$ acts trivially
on the first summand and sends $v$ to $v+\delta S_h(z)$, we get
\[
                    \Delta(v)=\delta(1+z+\cdots+z^{h-1}).
\]
Compare $\delta=0$ and $\delta=\ell^{n-1}$, adding trivial
summands. Take $L=K(\pi^{1/\ell^a})$. On $G_L$ the two actions
agree modulo $\ell^{J-1}$. Indeed if $a>c$, then
$S_t=(t/h)S_h$ in the quotient for $t\in\ell^a\Z_\ell$.
When $J=1$ the lower bound is automatic. This proves it in
every case.

For $a>c$ use \eqref{deepdigit} with $d=1$. For $a\le c$ and
$r\ge(\ell-1)h$ the matrix $V$ of Theorem~\ref{firstcost} is
$1$ modulo $\ell$ and $\log V=\ell u\Delta$, also in the
exceptional case $V=-1$. The logarithm on this congruence
subgroup preserves the precision of intertwining maps.
In the difference of terms of index $i$ there are $i-1$
factors divisible by $\ell$, absorbing the denominator $i$,
by telescoping. Thus $n+1$ suffices. For necessity take the
level-one pair of that theorem. Multiplying a lift of its
identification by $\ell^{n-1}$ gives an intertwiner modulo
$\ell^n$ which does not intertwine the scaled logarithms
modulo $\ell^n$.

It remains to decide vanishing in rank two when $a=0$,
$\ell=2,3$ and $n\ge2$. Here $c=0$. If $B$ has distinct
eigenvalues it has finite order and $D=0$. For $\ell=3$ this
case has trace $-1$ whereas a repeated root gives trace $2$.
These are distinguished modulo $9$. For $\ell=2$ distinct
roots give trace zero (either opposite signs or primitive
fourth roots), whereas a repeated root gives $2$ or $-2$,
distinguished from zero modulo $4$. In the repeated case
$B=\epsilon(1+uD)$, with $D^2=0$, where $\epsilon=1$ for
$\ell=3$ and $\epsilon=\pm1$ for $\ell=2$. Test whether $B$
is one of these scalar matrices modulo $\ell^n$. The wrong
sign cannot give a false positive, as $1+uD$ cannot be
$-1$ modulo $4$. This proves the formula.
\end{proof}

\subsection{Sharpness on Tate modules of abelian varieties}\label{s:gsharp}

The loss in these estimates occurs in geometry. We first
record a way of measuring it at arbitrary reduction.
Let $A/K$ have dimension $g$, take $r=2g$, and choose a
finite extension $M/K$ of semistable reduction. Set
$w=v_\ell(e(M/K))$. If $b_1,\ldots,b_t$ are the exponents
in Proposition~\ref{component} \emph{over $M$}, the nonzero
elementary divisors of $\Delta$ over $K$ have exponents
\begin{equation}\label{basechanged}
                            c+b_i-w \qquad (1\le i\le t).
\end{equation}
Indeed, using a uniformizer of $M$ in place of $\pi$ gives
$D_M=e(M/K)D$ by restriction to small inertia. This also proves
independence of $M$. The exponents in \eqref{basechanged} are
nonnegative by Theorem~\ref{smalldigits}. The first digit
vanishes if and only if every one is positive, with an empty
list allowed.

\begin{theorem}\label{abelsharp}
Fix $\ell$ and $g\ge1$. Work uniformly over finite extensions
of $p$-adic fields, $p\ne\ell$. For the examples one may fix
any $p>3$ different from $\ell$ and allow the field to vary.
\begin{enumerate}
\item The least nonnegative $j$ making $\ell^jD$ integral on
every $T_\ell A$ is
$c=c(2g)=\lfloor\log_\ell(2g-1)\rfloor$.
\item The lower bound $J$ in Theorem~\ref{deeper} still
holds if both lattices must be Tate modules of abelian
varieties of dimension $g$. They can even be chosen with
one potentially good and the other of potential toric rank one.
\item At $\ell=2,3$ the full first-digit bound
\eqref{firstcosteq} is sharp in this geometric class.
For $g=h=\ell^c$ and $a\le c$ the level-one ambiguity can
be realized on principally polarized examples, retaining the
pairings modulo $\ell$. The two first digits then have ranks
$0$ and $h$.
\end{enumerate}
\end{theorem}

The extremal examples in (1)--(2) allow isogenies that change
the integral lattice. No bound on a polarization degree is
imposed there. These questions differ from realizing the
finite monodromy group \cite{SZ,Philip} or prescribing
semisimplified residual inertial characters \cite{Tao}. We use
the classical cyclotomic action on a hyperelliptic Jacobian.
Our precision question concerns the unipotent logarithm on
the actual lattice.

\begin{proof}
\emph{Realization of the two lattices.}
We explain which rational tame actions suffice. Work over an
initial local field with the required prime-to-$p$ roots of
unity. For an integer $m\ge3$ prime to $p$, the Jacobian of
$y^2=x^m-1$ has good reduction. The automorphism multiplying
$x$ by a primitive $m$-th root acts on its rational Tate
module with all nontrivial $m$-th roots as eigenvalues once,
except that $-1$ is omitted when $m$ is even. Indeed the
regular differentials $x^{i-1}dx/y$ for
$1\le i\le\lfloor(m-1)/2\rfloor$ give one half and their
conjugates the other, by characteristic-zero comparison
on this algebraic model. For even $m=2$ take the zero factor.
Twist by this automorphism using the tame cyclic extension
obtained by adjoining an $m$-th root of $\pi$. By good reduction,
inertia then acts by this cyclic group, with the displayed
eigenvalues at a generator. Reversing the generator has no
effect on the list.

Use $m=h$ when $h>1$. If $h$ is even add a good elliptic
curve twisted by the ramified quadratic character, to supply
two copies of $-1$. Add one more elliptic curve, either good
or the Tate curve with parameter $\pi$. For $h=1$ use just
this last curve. Thus on a rational summand of dimension $h+1$
we have all the $h$-th roots once and a second copy of $1$.
At $1$ there is either a trivial plane or one nontrivial
unipotent block. For even $h$ a spare sign line remains.
The total ranks $h+1$ for odd $h$ and $h+2$ for even $h$
are the smallest even ranks greater than $h$. Fill the
remaining even dimension by good elliptic curves.

Since $z^h-1$ is separable in characteristic zero, the two
rational actions on the indicated summand are exactly the
rational types in the proof of Theorem~\ref{deeper} with
$\delta=0$ and $\delta=\ell^{n-1}$. In the second case the
nontrivial block follows also from $A^h v-v=\delta S_h$ in
that construction. Transport the indicated lattices onto
these representations of inertia, choosing any common
lattices on the padding. Inertia here factors through its
tame $\Z_\ell$-quotient.

Here is why one can use these lattices for the full local
action. Choose a Frobenius lift fixing the compatible
$\ell$-power roots of $\pi$, by adjusting by inertia.
Given any finite precision, after a common finite unramified
extension the corresponding power stabilizes both chosen
lattices and acts as the identity modulo that precision. Indeed the
image of the local group is compact and these congruences
give an open subgroup of the product of general linear
groups. The uniformizer and normalized inertia are unchanged.
Each stable lattice is realized by an isogeny over this field.
Scale it to contain the original lattice. Its quotient by the
original lattice is a finite stable subgroup of
$V_\ell A/T_\ell A=A[\ell^\infty](\bar K)$. Quotienting
the variety by it gives exactly the desired lattice under
the rational identification, by functoriality of this
description of torsion \cite[p.\ 135, Lemma 2.1]{MilAV}.

Take precision at least $\max(1,J-1)$, call the new base
field $K$ and put
$L=K(\pi^{1/\ell^a})$. The chosen power of Frobenius belongs
to $G_L$ and generates the unramified quotient topologically.
The calculation with $S_t$ in Theorem~\ref{deeper} gives
identical full actions modulo $\ell^{J-1}$ when $J>1$,
while $\Delta$ vanishes on one lattice and has a value of
valuation $n-1$ on the other. Taking $n=1$ realizes the
sharp denominator, also when the bound $J=1$ is automatic.
This proves (1)--(2).

\emph{The extra digit at two and three.}
Only $a\le c$ and $2g\ge(\ell-1)h$ need another lower bound.
First take $g=h$, put $F=K(\pi^{1/h})$ and choose $K$
containing the $4h$-th and $3h$-th roots of unity when these
are prime to $p$, as we may for $p>3$. Over $F$ compare the
Tate curve of parameter $\pi^{1/h}$ with a twist of a good
elliptic curve. At $2$ twist $y^2=x^3-x$ by a tame character
of order four acting through the order-four automorphism.
At $3$ twist $y^2=x^3+1$ by a tame character of order three
acting on $x$. Use roots of the uniformizer of $F$ to make
these twists.

The inertia generator of $F$ acts in the finite cases with
polynomial $z^2+1$ or $z^2+z+1$ respectively. The lattice
is free of rank one over the corresponding ring of integers,
since this is a ramified quadratic discrete valuation ring
(the polynomial translated by $1$ is Eisenstein). Therefore
the reduction is a single nontrivial unipotent block of size
two, just as on the Tate curve. They can be matched
symplectically. At $2$ every invertible matrix in dimension
two over $\F_2$ preserves the standard form. At $3$, complete
a fixed vector to a symplectic basis in each space. The
nonzero off-diagonal entries agree after inverting the
twisting character if necessary.

Take the two restrictions of scalars to $K$. They have
principal polarizations by descent of the product
polarizations. The Tate modules are induced, by the product
description after separable base change. On inertia the $h$
summands are cycled by $\tau$, with closing action that of
$\tau^h$ over $F$. Transport the symplectic identification
around the cycle, using that inertia has trivial cyclotomic
character at $\ell\ne p$. The closing actions agree modulo
$\ell$, giving a paired identification there. A common
unramified extension as above makes this an identification
for the whole group. Yet $hD$ has rank $h$ modulo $\ell$
on the first variety and is zero on the second, by taking
the logarithm over $F$. Restricting to $G_L$ preserves the
identification. Adding common good factors handles $g>h$,
in particular all the remaining dimensions in this case
at $3$.

Finally suppose $\ell=2$ and $h<2g<2h$. Here $h\ge4$.
Use the lattice with $\delta=1$ above, including the spare
sign line. Its action modulo $2$ consists of one block of
size $h+1$ and one of size one. Indeed $v$ is cyclic on
the first summand together with its extra line, with relation
$(z-1)(z^h-1)$. For the finite alternative use
\[
           \Z_2[z]/\big((z-1)\Phi_{2h}(z)\big)
              \ \oplus\ \Z_2
\]
with trivial last summand. This has the same reduction, since
$\Phi_{2h}=z^h+1$. Its rational type is realized by a good
elliptic curve and the primitive $2h$-part of the twisted
Jacobian for $m=2h$. Concretely take the image of
$1-\alpha^h$ on that Jacobian for the order-$2h$ automorphism
$\alpha$. It descends through the twist and selects precisely
the odd characters, all primitive since $2h$ is a power of
two. Apply the same lattice and unramified-extension argument
and pad as needed. This finishes (3).
\end{proof}

\paragraph{A Jacobian without a change of lattice.}
For odd $\ell$ and $h=\ell^c$, the least possible genus
$(h+1)/2$ for a nonzero operator with this denominator occurs over $\Q_p$ for
any odd prime $p\ne\ell$. Take the smooth projective curve
with affine equation
\begin{equation}\label{explicitjac}
                   Y^2=(X^h-p^2)(X^2-p^5).
\end{equation}
The factors are separable with disjoint roots by valuation.
Over $t^h=p$ put $X=t^2x$, $Y=t^{h+2}y$. Then
\[
                  y^2=(x^h-1)(x^2-t^{5h-4}).
\]
The usual chart at infinity, with $z=1/x$ and
$w=y z^{(h+3)/2}$, has equation
$w^2=z(1-z^h)(1-t^{5h-4}z^2)$ and is smooth at infinity.
The special fibre is geometrically irreducible, with
normalization given by $(y/x)^2=x^h-1$. There is just one
node at the origin. After taking a square root of the unit
$x^h-1$ in the strict henselization, its equation is
$uv=t^{5h-4}$ up to a unit. Resolution gives a single cycle
of length $5h-4$ in the dual graph. Its pairing is
$[5h-4]$, a unit at $\ell$ (also for $h=1$).
Proposition~\ref{component} now gives one unit divisor for
$D_{\Q_p(t)}=hD$. Thus the Jacobian itself requires the
full denominator. For background on reduction and graphs
of hyperelliptic curves see \cite{DDMM}.

\section{Two routes to torsion weight--monodromy}\label{s:torsion}

One can lose a monodromy string on reducing modulo $\ell$.
For example $D e_1=D e_2=0$, $D e_3=e_1$,
$D e_4=e_2+\ell e_3$ gives a saturated image, but
$D^2 e_4=\ell e_1$. Thus even a rank theorem for the first
power does not suffice as a test on a single module.

Let $X/K$ be smooth proper, $q$ the residue cardinality and $i$
a cohomological degree. Let $M$ be the monodromy filtration
centred at zero, using \cite[\S3]{Tor} with finite coefficients.
Thus $D$ lowers the index by two and the $j$th power
identifies opposite grades for $j\ge0$, with the appropriate
Tate input. A root of weight $w$ has absolute value $q^{w/2}$
at every complex embedding.

\ifdim\dimexpr\pagegoal-\pagetotal\relax<6\baselineskip\newpage\fi
\begin{theorem}\label{torsion}
Each of the following sets of assumptions suffices independently.
\begin{enumerate}
\item[\textup{(a)}] For smooth proper varieties over number
fields at places over $p$, assume rational weight--monodromy
at every $\ell\ne p$ and the arithmetic rank hypothesis
\textup{(B)} below.
\item[\textup{(b)}] Assume \textup{(I)}, \textup{(T)} and either
\textup{(H)} or the conjunction of \textup{(L)} and
\textup{(W)} below.
\end{enumerate}
Then for all sufficiently large $\ell\ne p$ the lattice
$T=H^i_{\et}(X_{\bar K},\Z_\ell)$ is free, the logarithm $D$
of \secname{s:digits} preserves it, and \emph{every} $D^j$
has saturated image. The filtration on the lattice reduces to
the actual monodromy filtration on $H^i_{\et}(X_{\bar K},\F_\ell)$.
For every $j$ there is a nonzero monic $P_j\in\Z[t]$, independent
of $\ell$ and of the Frobenius lift, with all roots of weight
$i+j$, such that
\begin{equation}\label{itoresult}
     P_j(\Phi)=0
     \quad\text{on}\quad
     \operatorname{gr}_j^M H^i_{\et}(X_{\bar K},\F_\ell)
\end{equation}
for every lift $\Phi$ of geometric Frobenius.
The exceptional set and polynomials may be chosen uniformly
on any compact subset of $S(K)$ for a smooth proper family
over a smooth $K$-variety $S$. The same holds for finitely
many such families.
\end{theorem}

This is a conditional deduction of K.~Ito's conjecture
\cite[Conjs.\ 1.1 and 3.4, Def.\ 2.5]{Tor} in mixed characteristic,
with an additional assertion over compact sets. We distinguish
it from the rational weight theorem and from the known cases
in \cite[Thm.\ 1.3]{Tor}. Ito himself uses uniform geometric
tubes in a case involving toric complete intersections
\cite[\S1]{Tor}. Here the tube replaces an arbitrary local
variety by a single arithmetic one. In route (a) the reduction
of \cite[Prop.\ 3.9(iii)]{Tor} still requires the rational
weight statement and control of the ranks. The model supplies
a common choice on which to impose both conditions.

\paragraph{(B) Arithmetic ranks.}
For a smooth proper $Y/F$ over a number field, form the induced
cohomology by viewing it as a $\Q$-scheme. Use a fixed
prolongation of $p$ and the monodromy map with Tate input
$\Q_\ell(1)$ normalized by the Kummer class of $p$. For
each power require integrality and preservation of rank on
reduction in the actual Betti comparison lattices, outside a
finite set of $\ell\ne p$ depending on the system. One needs
only exponents up to the Betti number of the induced system.
This is a separate hypothesis on number-field systems. We
do not tacitly extend (L) from the objects of \secname{s:integral}.

\paragraph{(W) A single rational test.}
For one fixed $\ell_0\ne p$ assume the rational weight--monodromy
statement for the smooth projective generic fibres of projective
strictly semistable models over finite extensions of $K$.
It suffices to assume this for the alterations used below.

\subsection{The arithmetic route}

\begin{proof}[Proof of Theorem~\ref{torsion} under \textup{(a)}]
By Theorem~\ref{onemodel} choose one smooth proper $Y/F$
approximating $X$ in all degrees and at all coefficient primes
away from $p$. The same $Y$ gives the comparison of the
integral lattices and their finite coefficients. Thus it is
legitimate to exclude a finite set of primes depending on $Y$.
In particular we have rational weight--monodromy for $X$.

The induced lattice splits as a direct sum over embeddings of
$F$, by the disjoint-union description of the base change.
An open inertia subgroup fixes all the embeddings and acts
unipotently on the individual summands. Taking its logarithm
at an element with nonzero tame coordinate shows that the
normalized operator and its powers are block diagonal. Use
an embedding realizing the chosen completion. That block
inherits both integrality and saturation from (B), since
its cokernel is a direct summand of the whole cokernel.
Changing from the parameter $p$ to $\pi$ multiplies the
operator by the absolute ramification degree of $K$, a unit at
the primes in question after a fixed finite exclusion.

By \cite[Thm.\ 2.3 and \S3.2]{Tor} we can use a common open
inertia subgroup on which the representations are unipotent,
and at large primes the lattices are free and reduce to the
actual residual cohomology. Choose an element $\sigma$ of
this subgroup whose tame coordinates are generators for all
sufficiently large $\ell$. Such an element exists since the
image is open in the product of the tame factors. At these
primes $\rho(\sigma)-1$ is $D$ times a commuting invertible
integral polynomial in $D$, by the exponential formula and
the dimension bound. Every power of $\rho(\sigma)-1$ has
torsion-free cokernel. This is condition (t-f) of
\cite[Lemma 3.7 and Def.\ 3.8]{Tor}. It gives the filtration
assertion and \cite[Prop.\ 3.9(iii)]{Tor} gives
\eqref{itoresult}, including the single polynomial for all
Frobenius lifts. The compactness assertion is proved below.
\end{proof}

\paragraph{Precise proposed arithmetic input.}
For the rational weights use \href{\ar/V/paper.tex\#L43710-L43720}
{\cite{OA}, V, Cor.\ 52.4} only on the arithmetic models. For
(B) take the induced systems of \href{\ar/XXIX/paper.tex\#L3072-L3104}
{XXIX, Thm.\ 9.2} on the same tower. In the notation of
\href{\ar/XXIX/paper.tex\#L17820-L17914}{XXIX, Thm.\ 43.1},
$N:T_{\rm cyc}\otimes V\to V$ is a rational local arrow,
where $T_{\rm cyc}$ denotes the cyclotomic line. It is a
Weil--Deligne intertwiner because the Tate input compensates the
Weil scaling and successive monodromy actions commute after
interchange of the two Tate inputs. Thus the powers belong
to a single finite diagram of rational intertwiners.
The \href{\ar/XXIX/paper.tex\#L18431-L18484}{local residual
proposition of XXIX, \S44} asserts preservation of ranks for
such diagrams, with the
\href{\ar/XXIX/paper.tex\#L18334-L18346}{Betti lattice conventions
of that section}. Any two full rational Betti lattices are
commensurable. Ordinary integral comparison gives precisely
the required geometric lattices outside finitely many primes.
Neither the period argument of \secname{s:period} nor (H)
is used in this route.

\subsection{The geometric route}

We explain the independent deduction from the earlier parts of
the paper. First, the comparison in Theorem~\ref{main} supplies
a single coefficient theory for all smooth projective strata.
Second, the real sign theorem gives (W) by an argument of
Steenbrink and M.~Saito, in the form developed by T.~Ito
\cite[\S5.4, Lemma 5.8 and Rem.\ 5.16]{TI}. We give a dimension
proof of the needed image identities. Third, a single block
matrix for each row map transfers the assertion to torsion.
This third step uses Proposition~\ref{inverse} or
Theorem~\ref{integral}.

\paragraph{The rows.}
For a projective strictly semistable model of relative
dimension $d$ over a finite extension $L/K$, write $Y^{(a)}$
for the disjoint union of the $a$-fold intersections of
the components of its special fibre, with geometric cohomology.
In particular $Y^{(1)}$ is the list of components.
Use the weight spectral sequence \cite{RZ} in the form of
\cite[Thms.\ 4.1--4.3]{Tor}, with our indices on the strata
shifted by one. It has
\begin{equation}\label{rzrow}
 E_1^{v,w}=\bigoplus_{j\ge \max(0,-v)}
 H^{w-2j}(Y^{(v+2j+1)})(-j)
 \quad\Longrightarrow\quad H^{v+w}(X_{\bar K}),
\end{equation}
where $X$ here denotes the generic fibre of the model.
The row maps are alternating restrictions and Gysin maps.
The monodromy arrow with Tate input has bidegree $(2,-2)$.
On the first page its terms are identities on the matching
summands, zero elsewhere. Use a uniformizer of $L$ for this
arrow. After tensoring with a tame generator it is the leading
map of $\sigma-1$ on this filtration. In characteristic zero
it is also the leading map of the logarithm.
The rational sequence degenerates at $E_2$ by weights.

\begin{lemma}[Two centres]\label{twocentres}
Let $A,B$ be finite graded Lefschetz spaces in characteristic
zero, centred at zero, with $L$ of degree two. Assume perfect
pairings between opposite degrees making $L$ self-adjoint.
Let $R:A\to B$ and $G:B\to A$ have degree one, commute with
$L$, and be adjoint for the pairings, up to harmless signs on
graded pieces. Assume $RGR=GRG=0$. In each of $\im R,\im G$
suppose that the submodule generated by its vectors primitive
in the ambient Lefschetz space is nondegenerate. Then
\[
             \ker G\cap\im R=\im RG,\qquad
             \ker R\cap\im G=\im GR .
\]
\end{lemma}
\begin{proof}
Put $I=\im R$ and $I'=\im G$. Decompose $I$ as a sum of
homogeneous cyclic $L$-modules, possible by the graded Jordan
decomposition. A string with degrees $h,h+2,\ldots,z$ has
$0\le h+z\le2$. For the lower bound use injectivity of $L^{-h}$
on $B^h$ when $h<0$. For the upper bound, if $z>1$ then
$A^{z-1}=L^{z-1}A^{1-z}$ by hard Lefschetz. Therefore the top
of the string belongs to $L^{z-1} I$. Projecting to that cyclic
summand shows $(z-h)/2\ge z-1$. The omitted signs of $h$ or
$z$ give the respective inequalities immediately. Thus every
string has centre zero or one.

The centre-zero part $I_0$ is precisely the submodule generated
by the ambient primitives in $I$. Indeed in degree $a\le0$
one tests by $L^{1-a}$. Among strings containing degree $a$
this kills just those starting at $a$ with centre zero.
The number of \emph{dimensions} contributed by the strings
of centre one is consequently
\[
                     \dim I-\dim I_0=\sum_j j\dim I^j .
\]
The same calculation applies to $I'$. Adjointness gives
$\dim I^j=\dim (I')^{1-j}$. It follows that
$\dim I-\dim I_0=\dim I'_0$.
Now the radical of $I$ is $I\cap\ker G$, of dimension at
most $\dim I-\dim I_0$. It contains $RI'$ by $GRG=0$, and
$R$ is injective on $I'_0$ since $\ker R$ is orthogonal to
$I'$ and $I'_0$ is nondegenerate. Both bounds are attained.
Interchanging the spaces gives the other identity.
\end{proof}

The nondegeneracy in this lemma cannot simply be dropped.
Let $A$ have basis $a,La$ in degrees $-1,1$ paired with each
other, and $B$ have a hyperbolic plane $b,b'$ in degree zero.
Take $Ra=b$, $RLa=0$, $Gb=0$, $Gb'=La$. These maps are adjoint
and satisfy even $RG=GR=0$. Yet $b$ belongs to
$\ker G\cap\im R$ and is not in $\im RG$.

\begin{proposition}\label{poswm}
Under the assumptions of Theorem~\ref{positive}, condition
\textup{(W)} holds for every auxiliary prime different from $p$.
\end{proposition}

\begin{proof}
Use a projective strictly semistable model as in \eqref{rzrow}
and a relatively ample line bundle. Let $Y^{(a)}$ be the disjoint
union of the $a$-fold intersections of distinct geometric
components. For consecutive $a,a+1$, take the alternating
restriction $R_a$ and alternating Gysin $G_a$ back, with the
usual incidence signs. In the corresponding cohomology spaces
centre the grading separately by the dimensions of the strata.
Both maps have degree one in these gradings. Tate factors are
understood, and for the real calculation use the chosen
generator to suppress them. The maps commute with the ample
operator and are adjoint by the projection formula. We have
\[
 R_{a+1}R_a=G_aG_{a+1}=0,\qquad
 R_aG_a+G_{a+1}R_{a+1}=0\quad\text{on }H^*(Y^{(a+1)}).
\]
These are the restriction and Gysin identities of the
Rapoport--Zink complex \cite{RZ,TI}. In particular
$R_aG_aR_a=G_aR_aG_a=0$, also at $a=1$.

The Lefschetz decomposition and these identities hold in
the coefficient theory by faithfulness at an \'etale place.
On the complex space of the real localization the images and
the primitive subspaces are stable under $J$. On their
intersection the primitive bilinear pairing is nondegenerate,
since one can test any nonzero vector against its own $J$-image by
\eqref{sign}. On a fixed primitive summand the complete
Lefschetz strings pair perfectly by opposite powers, and
different primitive degrees give orthogonal strings. This
proves exactly the nondegeneracy needed in Lemma~\ref{twocentres}.
It uses no real fixed vectors in odd degree. Apply the lemma.
The equalities of kernels and images, with their twists
restored, pass from the real localization to $\kt$ and then
to any $\ell_0\ne p$ by exactness and faithfulness.

For clarity we include the last row calculation.

Write $\nu$ for the monodromy map of \eqref{rzrow}.

In total degree $i$, for $r\ge1$, the source and target of $\nu^r$ on the first
page, in columns $-r$ and $r$, have the common underlying space
\[
     B=\bigoplus_{j\ge0} B_j,\qquad
     B_j=H^{i-r-2j}(Y^{(r+1+2j)}).
\]

After forgetting the twists the row map is the identity
on these summands in the uniformizer convention. Reversing the
sign convention would have no effect on bijectivity. In the
three-term parts
around these columns the rows have the form
\[
        A\xrightarrow{d} B\xrightarrow{(e,G_r)} C\oplus V,
 \qquad A\oplus U\xrightarrow{(d,R_r)} B\xrightarrow{e} C ,
\]
where the extra arrows meet $B_0$, and $U,V$ are respectively
$H^{i-r}$ and $H^{i-r+2}$ of $Y^{(r)}$. This is the row formula
of \cite[\S5.4, (5.2)]{TI}. If $G_r R_r u=0$, the first
image identity gives $R_r u=R_rG_r z$ for some
$z\in H^{i-r-2}(Y^{(r+1)})$. But
$R_rG_r z=-G_{r+1}R_{r+1}z$ is already in $dA$, since
$R_{r+2}R_{r+1}z=0$. This gives injectivity on row cohomology.
If $eb=0$, then
$R_{r+1}b_0+G_{r+2}b_1=0$. Thus $R_rG_r b_0=0$.
The second identity gives $G_r b_0=G_r R_r u$, so $b-R_r u$
is a preimage cycle. This proves surjectivity.

The weight spectral sequence degenerates at its second page
by purity over the finite residue field. The isomorphisms just
proved identify the centred weight filtration with the
monodromy filtration. This is precisely (W) on the required
models.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{torsion} under \textup{(b)}]
We have (W), either by assumption or by Proposition~\ref{poswm}.
In the former case use Theorem~\ref{integral} and in the latter
Proposition~\ref{inverse}. In either case the ranks of fixed
matrices of rational correspondences between the smooth
projective strata agree at the rational coefficients and
after reduction for all sufficiently large $\ell$. These are
matrices on the actual cohomology groups.

Use first the strictly semistable model of \eqref{rzrow}.
For $r\ge0$ use the $r$th power of the row map from column
$-r$ to $r$ at total degree $i$. To see what it does on
$E_2$, write the two relevant portions of the first page as
\[
  A\xrightarrow{d_0}B\xrightarrow{d_1} C,\qquad
  A'\xrightarrow{d'_0}B'\xrightarrow{d'_1} C',
       \qquad h:B\longrightarrow B'.
\]
Here $h$ denotes that power, with twists restored on one
row so the displayed maps have degree zero after normalization.
The rank on row cohomology is
\begin{equation}\label{blockrank}
 \rk\begin{pmatrix}d_1&0\\h&d'_0\end{pmatrix}
                   -\rk d_1-\rk d'_0 .
\end{equation}
Indeed, project the image to $C$. Its kernel in the image is
$h(\ker d_1)+\im d'_0$ in $B'$. The chain condition
$h(\im d_0)\subseteq\im d'_0$ gives the formula.
The dimensions of the row cohomologies are likewise determined
by ranks. Each block used here is a fixed matrix of geometric
arrows, including the identity on the common summands. Within
a row the cohomological degrees have one parity and the twists
put all terms at one weight. These are precisely the matrices
covered by the rank statements. There are finitely many of them.

At $\ell_0$ all these induced maps are isomorphisms by (W)
and \cite[Rem.\ 4.7]{Tor}. The same holds rationally everywhere
away from $p$ and over $\F_\ell$ at all large primes.
Thus \cite[Lemma 4.8]{Tor} gives the torsion assertion for the
strict model. This use of that lemma includes the large-prime
degeneration result in \cite[Thm.\ 4.3]{Tor}. In particular
one need not identify the cohomology of an arbitrary integral
spectral sequence with its reduction.

For the general case separate the geometric components over a
finite extension, and take projective strictly semistable
alterations after further finite extension \cite[Thm.\ 6.5]{dJ}.
A component of the original generic fibre is a cohomological
summand of its alteration by pullback and trace. Their composite
is multiplication by the degree by the projection formula.
Exclude its prime factors. The splitting respects inertia and
the local Galois action over the alteration field, hence also the
monodromy filtration by its uniqueness on direct sums. The
assertion about the polynomials passes to summands, to the
original field by \cite[Rem.\ 3.5(i)]{Tor}, and to direct sums
by multiplication. If different components use different
extension fields, first apply the same remark back to the
field of definition of all components. This proves
\eqref{itoresult}. By \cite[Prop.\ 3.9(ii) and Lemma 3.7]{Tor}
we get (t-f) and compatibility with reduction. The exponential
calculation in route (a), now read in reverse, gives saturation
for every power of $D$.

Finally each point of the compact parameter set has a
neighbourhood of Theorem~\ref{disc}. The same comparison works
simultaneously for all the integral and residue coefficients.
Take a finite subcover, the union of the exceptional sets and
the product of the finitely many polynomials in a fixed degree
and grade. This proves the compactness assertion for both routes.
\end{proof}

\subsection{What the first digit detects in a family}

\begin{corollary}\label{detect}
Under either route of Theorem~\ref{torsion}, fix a smooth
proper family and a compact subset of $S(K)$ there. Outside
one finite set of $\ell\ne p$, for every fibre over that set
of parameters, every finite $L/K$ and $a=v_\ell(e(L/K))$,
the single level $T_{a+1}|_{G_L}$ determines the entire
rational monodromy Jordan type on $T\otimes\Q_\ell$.
In particular the operator in \eqref{digitformula} at $n=1$
vanishes if and only if rational monodromy vanishes.
\end{corollary}
\begin{proof}
Take $\ell$ also larger than all the ranks plus one, possible
by the same finite cover. By Theorem~\ref{digit} recover
$D\bmod\ell$. The ranks of its powers are the rational ranks
by saturation on the \emph{original} lattice. The number of
strings of length exactly $j\ge1$ is
$r_{j-1}-2r_j+r_{j+1}$, where $r_j=\rk D^j$.
Multiplication by the nonzero integer $e(L/K)$ has no effect
on the rational lengths. No exceptional set depending on $L$
has been introduced.
\end{proof}

No effective universal bound for the excluded primes is claimed.
Without the saturation input the elliptic examples of
\secname{s:vanish} show the danger. For example, in the whole
Tate family even a fixed $\ell$ can have arbitrarily late first
nonzero digit as the parameter tends to zero. The compactness
condition keeps this degeneration outside the argument.

\section{Fixed vectors over all finite local extensions}\label{s:allfields}

The last application combines the saturation of all powers
with Frobenius semisimplicity. It computes a different
invariant from the first digit. Even when that digit is
known, the ramification index need not determine the full
Galois fixed vectors. We adapt the integral calculation of
\cite[Integral, \S\S1--2, 5]{Snapshot} to the relative
normalization of \secname{s:digits}.

Let $\ell>r+1$ and retain $\pi,T,D,R,e,a$ from that section.
Take a lift $g\in W_L$ of geometric Frobenius, write $q_L$
for the residue cardinality and put
\[
  U=T^{R(I_L)},\quad F=R(g)|_U,\quad
  \lambda=q_L^{-1},\qquad
  k=\max\{j\ge0:\pi\in(L^\times)^{\ell^j}\}.
\]
Thus $0\le k\le a$, $FD=\lambda DF$ and $F$ is independent
on $U$ of the lift. The choice of $\pi$ is held fixed in
\emph{both} $R$ and $k$.

\begin{theorem}\label{stringsformula}
Suppose that after a finite unramified extension of the
coefficient ring, $U$ is a direct sum of strings
\begin{equation}\label{stringbasis}
 v_0,\ldots,v_m,\qquad
 Dv_i=v_{i+1},\quad Dv_m=0,\quad Fv_i=\theta\lambda^i v_i ,
\end{equation}
where the first formula for $D$ applies to $i<m$. For each
string take $x_i=v_\ell(\theta\lambda^i-1)$, with
$v_\ell(0)=\infty$, and $d_i=\min(k,x_i)$ for $i<m$.
Associate to this string the list with multiplicities
\begin{equation}\label{fixedlist}
    d_0,\ldots,d_{m-1},\qquad
    x_m+\min\left(a-k,\sum_{i<m}(x_i-d_i)\right).
\end{equation}
For every $s\ge1$ we have, summing over the entries of all lists,
\[
                 T_s^{G_L}\simeq
             \bigoplus_z\Z_\ell/\ell^{\min(s,z)}\Z_\ell .
\]
This is an isomorphism of modules, without a preferred basis.
\end{theorem}

\begin{proof}
On $I_L$ the map $(R,c_\pi)$ has image
$R(I_L)\times e\Z_\ell$. Indeed the first factor has order
prime to $\ell$ and the image of its kernel in the second
has index dividing that order. Averaging over the first
factor and factoring $\exp(eD)-1$ as $eD$ times an invertible
integral polynomial in $D$ gives
\[
 T_s^{I_L}=\ker(eD:U/\ell^s\to U/\ell^s),\qquad
 T_{I_L}= U/eDU .
\]
Since $W_L$ is dense, the fixed vectors in question are the
kernel modulo $\ell^s$ on $U$ of
\[
              \begin{pmatrix}eD\\\exp(c_0D)F-1\end{pmatrix},
              \qquad c_0=c_\pi(g).
\]
Unramified scalar extension preserves the Smith exponents.

For $0\le j\le a$ a chosen $\ell^j$-th root of $\pi$ is
already fixed by inertia. One can choose it fixed also by
$g$ exactly when $c_0\in(\lambda-1)\Z_\ell+\ell^j\Z_\ell$,
by changing the root by a root of unity. Thus if $k=a$,
conjugation by $\exp(uD)$ for a suitable $u\in\Z_\ell$
makes the coefficient in the exponential a multiple of
$\ell^a$. This preserves the first equation and leaves just
$F-1$ on its kernel, since $F$ preserves that kernel.
The exponents in \eqref{fixedlist} follow coordinate by
coordinate. Otherwise $v_\ell(c_0)=k<a$ and
$v_\ell(\lambda-1)>k$.

Work on one string in this latter case. Length one is immediate.
If $x_0\le k$ then every $x_i=x_0$. All entries of the stacked
matrix are divisible by $\ell^{x_0}$, and the lower determinant
has valuation $(m+1)x_0$, as required.
Otherwise every $x_i>k$. Divide the lower block by $\ell^k$
and reduce modulo $\ell$. It is strictly lower triangular
with nonzero first subdiagonal, because its entry $j$ steps
below the diagonal before division is
$c_0^j\theta\lambda^i/j!$ in column $i$. Further subdiagonals
may survive if $k=0$. Thus the first $m$ Smith exponents are $k$.

The last column forces the last lower row in a nonzero
maximal minor and contributes valuation $x_m$. The full
lower determinant has valuation $\sum_i x_i$. Every other
such minor uses an inertia row and has valuation at least
$x_m+a+(m-1)k$. Equality is attained for finite $x_m$ by
using the inertia row supported on column $m-1$ and lower
rows $1,\ldots,m$, numbered from zero. Expand on the last
column and the inertia row, then use the first subdiagonal.
If $x_m=\infty$ the last column vanishes. This proves
\eqref{fixedlist} by subtracting $mk$ from the least valuation
of a maximal minor. Taking the kernel modulo $\ell^s$
truncates the exponents at $s$.
\end{proof}

For the Tate curve with parameter $\pi$, having one more
independent fixed vector modulo $\ell$ than the cyclotomic
line contributes is equivalent to $\pi\in(L^\times)^\ell$.
For example over $\Q_{11}$ take $\ell=5$. The two fields
obtained by adjoining a fifth root of $11$ and of $2\cdot11$
both have ramification index five and residue cardinality
eleven. In the first case the fixed space has dimension two,
in the second dimension one. In fact $2$ is not a fifth
power in $\F_{11}^\times$, so the second field cannot contain
a fifth root of $11$.

\begin{theorem}[Uniformity in the extension]\label{allfields}
Under route \textup{(b)} of Theorem~\ref{torsion},
\eqref{stringbasis} holds on the actual lattices in that
theorem outside a single finite set of $\ell\ne p$ for
\emph{every} finite $L/K$, including those whose ramification
index is divisible by $\ell$. Thus \eqref{fixedlist} applies at
all levels over all those fields. This is uniform on the compact
sets of parameters in Theorem~\ref{torsion}. Under route
\textup{(a)} the same follows if in addition one assumes
Frobenius semisimplicity at the marked place of each arithmetic
model for all sufficiently large coefficient primes.
\end{theorem}
\begin{proof}
It suffices by Theorem~\ref{disc} and compactness to treat one
$X$. Fix a geometric Frobenius lift $\Phi$ over $K$.
Under (b), the first page of \eqref{rzrow} is semisimple for
the linear Frobenius action by Theorem~\ref{main}. So are its
subquotients. In one total degree the different rows have
distinct weights, so the polynomials of Frobenius on the graded
pieces are pairwise coprime. The total cohomology therefore
also has semisimple Frobenius. Use the same alterations and
trace splitting as before. Some positive power of $\Phi$ lies
in each required extension group and acts as a power of a
geometric Frobenius there. In fact, for any lift on a strictly
semistable model the same coprimality argument applies, since
inertia acts trivially on every graded piece. An invertible operator in
characteristic zero with a semisimple positive power is
semisimple. This gives the assertion for $\rho(\Phi)$.
Under (a) use the additional assumption and the comparison of
Theorem~\ref{onemodel}.

The operator $P_0=R(\Phi)$ is rationally conjugate to
$\rho(\Phi)$ by an exponential of a scalar times $D$, since
$\chi_\ell(\Phi)\ne1$. Its eigenvalues belong to a fixed finite
list of algebraic numbers by \cite[Prop.\ 4.9(i)]{Tor}. The
orders of $H=R(I_K)$ are bounded independently of $\ell$ by
the common unipotent inertia subgroup of \cite[\S3.2]{Tor}.
Indeed the finite factor on such a subgroup is unipotent,
hence trivial. Choose an integer $M>0$ such that $P_0^M$
centralizes $H$ and then a common multiple $N$ of the
$M|H|$. These choices can be made from the order bound.

Write $f$ for the residue degree of $L/K$. Then
$R(g)=\gamma P_0^f$ for some $\gamma\in H$.
Consequently
\[
            C=P_0^N,\qquad R(g)^N=C^f.
\]
Indeed the $M$-th power has the form $\gamma'P_0^{fM}$ and
its factors commute. Take a number field splitting the
fixed list for $C$. Discard the ramified coefficient primes,
those dividing $N$ and the finitely many at which any listed
root is a nonunit or distinct listed roots become equal.
Interpolation gives integral eigenspace projectors for $C$.
These preserve $U$ since $C$ centralizes $H$. On a $C$-space
of eigenvalue $\beta$, $F$ satisfies $t^N-\beta^f=0$.
This polynomial has simple roots modulo $\ell$, so another
finite unramified extension gives integral projectors for
$F$ on that space. The splitting field at this last step
may depend on $f$. No distinctness test has been made on
$\beta^f$ for different $\beta$.

Every power of $D$ has saturated image on $T$ by
Theorem~\ref{torsion}, hence on $U$ by averaging.
The joint eigenspaces for $(C,F)$ are carried by $D$ to
the spaces with eigenvalues multiplied respectively by
$q^{-N}$ and $\lambda$. This change of labels is injective.
In $\ker D\cap\im D^i$ take a homogeneous basis of a complement
to $\ker D\cap\im D^{i+1}$. These are saturated inclusions.
Lift each basis vector homogeneously under $D^i$ and use the
lift and its successive translates as a string. The bottom
vectors form a basis of $\ker D$ and remain independent modulo
$\ell$. A relation between the string vectors modulo $\ell$
would, by applying the largest distance to a bottom occurring
in the relation, give a nontrivial relation between bottom
vectors. The number of vectors is the rank by the Jordan
formula over the fraction field. This proves \eqref{stringbasis}
by Nakayama's lemma.
\end{proof}

All exclusions were made before choosing $L$ or $s$.
In particular one may use the geometric route here without
a new semisimplicity assumption on characteristic-zero
varieties. The argument does not assert that cohomological
fixed vectors commute with reduction after arbitrary
ramification. Formula \eqref{fixedlist} describes the failure.

\appendix

\section{Semistable comparison for the relative diagram}\label{s:logextra}

This appendix returns to the model of Proposition~\ref{close}.
Here we give the stronger comparison on the entire relative group
and a second construction of a lift into the monodromy kernel.
No step of Theorem~\ref{main} uses this appendix.

\begin{proposition}\label{semirel}
For the unramified trait and the transverse horizontal union in
Proposition~\ref{close}, $C$ is semistable. The total log-crystalline
cohomology on the standard log point, with its Hyodo--Kato
operators, identifies with $\Dst{}_K(C)$ compatibly with the map
to $\Dst{}_K(V)$. The image of ordinary crystalline cochains
on the diagram is killed on cohomology by the total monodromy.
\end{proposition}

Keep the diagram $Z_I^\times$ of \secname{s:period}. Write $W^0$
for the base with the chart $1\mapsto 0$ and the usual divided
powers on $p$. We use the pullback
\begin{equation}\label{fulllog}
 R\Gamma_{\rm crys}(Z_I/W)_\Q\longrightarrow
 R\Gamma_{\rm logcrys}(Z_I^\times/W^0)_\Q
\end{equation}
given by forgetting the log structures on scheme and base.
It is multiplicative and natural on the diagram by pullback
of crystalline sites. Compose it with \eqref{riglog}.

\subsection{A single crystal and its change of lift}

For each $Z_I^\times\to s$ take the derived direct image
$\mathcal E_I$ of the structure sheaf, a nondegenerate perfect
Frobenius crystal on the absolute log-crystalline site of $s$
by \cite[\S\S1.11, 1.14 and (1.16.1)]{Beil}. Form
\[
                       \mathcal E=\mathcal T(\mathcal E_I)
\]
there, before applying the equivalence with $(\ph,N)$-modules.
The arrows are the pullbacks of structure cochains over the
common base site. Perfection and the crystal base-change equations
persist under finite cones, and the Frobenius is invertible up to
isogeny on both sides of each cone. Thus $\mathcal E$ is again a
nondegenerate perfect Frobenius crystal.

Derived evaluation on the thickenings $(s,W_n^0)$ commutes with
this total fibre. By crystalline evaluation and base change, as in
the proof of \cite[(1.16.2)]{Beil}, its values give the complexes
on the right of \eqref{fulllog} modulo $p^n$, totalized before
inverting $p$. The derived limit in $n$ commutes with the finite
limit. These comparison maps are the base-change maps on the sites
and therefore respect the face maps and the projection to the
absolute vertex.

Apply the equivalence of \cite[\S\S1.15--1.16]{Beil} to
$\mathcal E[1/p]$ and denote the resulting complex by $M$. Evaluation
at $W^0$ with the preferred generator gives the underlying Frobenius
complex of $M$ by \cite[\S1.15, Rem.\ (iv)]{Beil}. Here we apply
the equivalence to one total crystal and to its projection. There
is no requirement on choices of cones of unrelated isomorphisms
in a triangulated category.

Take $u=1+p^2$. There is an automorphism $g_u$ of the compatible
log thickenings $W_n^0$ which is the identity on the rings and
sends the generator $e$ of the zero chart to $ue$ in multiplicative
log notation. It induces the identity on $s$ since $u\equiv1\bmod p$.
It respects the divided powers and becomes the identity on forgetting
the log structure. 

\paragraph{Why the entire image is fixed.}
For clarity distinguish $W$ with trivial log structure, $W^0$
with generator mapping to zero, and $W$ with generator mapping
to $p$. The last is the base of the model. Its reduction modulo
$p$ is also the reduction of $W^0$. The crystal is on the
absolute site over $\operatorname{Spf}\Z_p$ as in
\cite[\S1.12]{Beil}. Evaluate it on the zero-chart thickenings.
For $T_n=(s,W_n^0)$ the maps of data for the sites fit into
\[
\begin{array}{ccc}
 (Z_I^\times,T_n)&\xrightarrow{(1,g_{u,n})}&(Z_I^\times,T_n)\\
 \downarrow&&\downarrow\\
 (Z_I,W_n^{\rm triv})&\xrightarrow{\rm id}&(Z_I,W_n^{\rm triv}).
\end{array}
\]
Indeed postcomposition of the structure map of a log
divided-power thickening with $g_{u,n}$ leaves its underlying
ordinary thickening, structure map and functions unchanged.
The vertical maps forget the log structures. These squares of
sites and structure sheaves commute with the face maps and
reduction in $n$. Thus if $j$ denotes the pullback of
\eqref{fulllog} before rationalization, then $g_u^*j=j$ in
the derived category of the joint diagram. Derived evaluation
of the direct image gives the same action, by functoriality
of evaluation under automorphisms of $T_n$. The equality persists
through $\mathcal T$, derived inverse limit, rationalization
and passage to cohomology.

In the description by the torsor of lifts of the log generator
\cite[(1.15.3) and following remarks]{Beil}, multiplication of a
lift by $u$ translates the additive torsor by $\log u$. On $H^d(M)$
evaluate a twisted vector as a function $v$ on lifts, using
$v(\tau+a)=\exp(aN)v(\tau)$ as in \cite[(1.15.3)]{Beil}.
Evaluation at the transported lift then gives the operator
\[
                         \exp((\log u)N).
\]
Reversing the transport gives its inverse. Since $N$ is nilpotent
and the first term of $\log(1+p^2)$ has valuation two while all
later terms have higher valuation, even for $p=2$, the
fixed space is exactly $\ker N$. Indeed the exponential minus one is
$N$ times an invertible polynomial in $N$. This calculation concerns
the entire total fibre. It is immaterial that $g_u$ need not commute
with the chosen Frobenius lift. Frobenius equivariance of the map
\eqref{fulllog} itself follows from its naturality for the ordinary
and logarithmic Frobenius and the Witt lift on the base.

\subsection{Evaluation over the period thickening}

Evaluate the same $\mathcal E$ on the geometric crystalline
thickening in \cite[\S\S1.17--1.18]{Beil}, after base change from
$s$ to the geometric log special base. This base uses
$\mathcal O_{\bar K}/p$, not only its residue field $\bar k$.
The evaluation formula \cite[(1.18.1)]{Beil} identifies the result
with $\mathcal T$ of the geometric absolute log-crystalline complexes
of the models reduced modulo $p$. Use the same tower of crystalline
period thickenings and the same base change on all vertices. More precisely, if $T_{\rm crys}$ denotes the geometric
crystalline base thickening, the identifications are
\[
 \operatorname{ev}_{T_{\rm crys}}(\mathcal E)[1/p]
 \simeq
 \mathcal T\,R\Gamma_{\rm crys}
 \big(\bar Z^\times_\bullet/T_{\rm crys}\big)[1/p]
 \ \xleftarrow{\ \sim\ }\
 \mathcal T\,R\Gamma_{\rm crys}
 \big(\bar Z^\times_\bullet/\Z_p\big)[1/p].
\]
Here the bars mean log base change to the reduction modulo $p$
of the geometric valuation ring. The first is crystalline
base change for the direct images. The second is absolute
evaluation at the final crystalline base objects of
\cite[(1.17.2), (1.18.1)]{Beil}, interpreted level by level
and then by derived limit. Both maps use the structural action of
$A_{\rm cris}$ and commute with Frobenius, ground-field transport
and restriction to any face.

On the
other hand \cite[(1.15.3)]{Beil} evaluated on the single crystal
$\mathcal E[1/p]$ describes it as the Fontaine--Hyodo--Kato torsor
twist of $M$ over $B_{\rm cris}^+$. Pullback to $B_{\rm st}$ trivializes
the twist with its two operators as in \cite[(1.18.5)]{Beil}.
For example, fix a lift $\tau_0$ and use the coordinate
$z=a_{\tau_0}=\tau_0-\tau_{\rm univ}$ of \cite[\S1.15, Rem.\ (i)]{Beil},
with $N_B z=1$. The inverse of evaluation at the universal lift,
written by evaluating at $\tau_0$, is $\exp(zN_M)$. Differentiation gives
$N_B\exp(zN_M)=\exp(zN_M)N_M$ on constant vectors, which explains
the sum of the two monodromies on the untwisted side. The
construction is $G_K$-equivariant, with trivial action on the
original $M$ over $K$ and the natural action on the period side.

Now use the equivariant comparison of diagrams proved in
\secname{diagramperiod}, which is an isomorphism after inverting
the crystalline period.

Finite totalization on the \'etale side computes
the ordinary relative cochains. Consequently the argument of
\cite[(3.3.1)]{Beil} gives
\[
           H^d(M)\otimes_K B_{\rm st}
                \simeq C\otimes_{\Q_p}B_{\rm st}
\]
with $\ph,N,G_K$, compatibly with the projection to $V$.
On the left $N=N_M\otimes1+1\otimes N_B$, Frobenius acts on
both factors and $G_K$ acts on the period factor. On the right
$N=1\otimes N_B$, Frobenius acts on the period factor and
$G_K$ acts diagonally. One can first compare the torsor twist over $B_{\rm cris}$ and
then extend to $B_{\rm st}$, a polynomial extension. Take invariants
only on cohomology. Since $B_{\rm st}^{G_K}=K$, the displayed
comparison proves semistability and $H^d(M)\simeq\Dst C$, and
likewise at the absolute vertex. All projection maps are induced
by the same projection of diagrams. The fixed-vector calculation above shows that the
image of \eqref{fulllog} in this module is killed by monodromy.
This proves Proposition~\ref{semirel}.\hfill$\square$

\section{When the full integral data agree even at the residue prime}\label{s:fullprime}

The Tate example of \secname{s:number} prevents an unrestricted
strengthening of Theorem~\ref{onemodel} at $p$. For abelian
varieties there is a more precise question. How large is the set
of nearby varieties which keep the \emph{entire} integral
representation at every prime, including $p$? It can have positive
dimension even if all the Weil pairings are specified.
The results in this appendix are independent of (I), (T), (H)
and (L).

Let $K$ be a finite extension of $\Q_p$ of degree $d$ with residue
field $k$ of cardinality $q=p^f$. Let $(A,\lambda)/K$ be a
principally polarized abelian variety of dimension $g\ge1$.
Write $V_pA=T_pA\otimes\Q_p$. We compare the following conditions
on another principally polarized $(B,\mu)/K$.
\begin{enumerate}
\item[\textup{(P)}] $V_pA\simeq V_pB$ as $G_K$-representations.
\item[\textup{(Z)}] For every prime $\ell$, including $p$,
$T_\ell A\simeq T_\ell B$ as $G_K$-modules, preserving the Weil
pairings given by $\lambda,\mu$, with identity on $\Z_\ell(1)$.
\end{enumerate}
The isomorphisms in (Z) may be chosen separately at the primes.
When an isogeny is asserted it is an isogeny of the underlying
abelian varieties. It need not respect the polarizations.

\begin{theorem}[Local isogeny criterion]\label{isogeny}
Suppose $A$ has good reduction $A_0/k$. The following
assertions are equivalent.
\begin{enumerate}
\item Every $B$ satisfying \textup{(P)} is $K$-isogenous to $A$.
\item Every $B$ satisfying \textup{(Z)} is $K$-isogenous to $A$.
\item Reduction induces an equality
\begin{equation}\label{endolift}
                     \End_K^0 A=\End_k^0 A_0 ,
                 \qquad \End^0=\End\otimes\Q .
\end{equation}
\item In the crystalline comparison for $H^1$, the Hodge
subspace $\mathrm{Fil}^1$, after splitting the linear
$q$-Frobenius, is a sum of \emph{whole} eigenspaces.
\end{enumerate}
If the conditions fail, every sufficiently small neighbourhood
of $A$ in the polarized moduli space contains uncountably many
pairwise geometrically non-isogenous varieties satisfying
\textup{(Z)}. If the conditions hold, for every $B$ as in
\textup{(P)} we have in addition
\[
  \Hom_K(A,B)\otimes\Q_p
      \ \simeq\ \Hom_{G_K}(V_pA,V_pB).
\]
\end{theorem}

All endomorphisms on the right of \eqref{endolift} are over
the \emph{given} residue field. Replacing it by an algebraic
closure changes the condition. In (4) use the $K$-linear
extension of $\Phi=\ph^f$ on crystalline cohomology over
$K_0=W(k)[1/p]$, where $\ph$ denotes the semilinear Frobenius.

We first describe the local size in (P) and (Z). We then prove
the criterion. In \secname{s:arithmeticlifts} we apply it to
matching a single global model. For elliptic curves we also
treat bad reduction.

\paragraph{Related work.}
The use of a period map modulo the Frobenius centralizer is
central to Lawrence--Venkatesh \cite[\S\S1, 3]{LV}.
We use the comparison of Betts--Stix
\cite[Thms.\ 2.9 and 3.3, Prop.\ 3.5]{BS}, which works also
away from good reduction. Our interest is in the dimension of
an individual fibre and in retaining the integral polarized
modules at every prime. For elliptic curves over $\Q_p$ with
$p\ge5$, Volkov \cite[Prop.\ 5.6]{Vol} already classifies
when the rational $p$-adic representation determines the
isogeny class, including the potentially multiplicative case.
Volkov also treats realization of rational representations by
abelian varieties over $\Q_p$ under tame hypotheses \cite{VolAb}.
Compare the classifications for potential good reduction
over $\Q_3$ and $\Q_2$ in \cite{Bos,CF}. We will not require a
list of inertial types.

There are also elliptic precedents for the failure of local
reconstruction. See Gregory--Liedtke \cite[Prop.\ A.2 and
Rem.\ A.3]{GL} and the discussion of Serre \cite[Appendix,
A.2.4]{Ser} cited there. For an ordinary special fibre the CM and non-CM lifts
in that example have a nonzero equivariant Hom despite the
absence of an isogeny. Their rational representations are
different, since just one of the extensions splits. The
supersingular examples of Lubin and Tate concern the failure
of surjectivity on endomorphisms. In Theorem~\ref{isogeny},
$(3)\Rightarrow(1)$ uses classical full faithfulness, the
finite-field Tate theorem and Serre--Tate lifting
\cite{TateDiv,WM,ST}. The converse $(2)\Rightarrow(3)$
uses the dimension of a local fibre. When an endomorphism
fails to lift up to isogeny, this gives a family retaining
the integral pairings at every prime at once.

\subsection{The local fibre and its dimension}\label{s:fibre}

Use a fine moduli chart with full auxiliary level at $A$.
All statements about neighbourhoods concern $K$-points in this
chart. A finite level marking keeps track of actual $K$-forms.
One may use the scheme classifying principal polarizations
together with a symplectic identification of the $3$-torsion
with $A[3]$. Over a finite extension this is the usual smooth
quasi-projective fine moduli scheme with level three, and
finite Galois descent gives the stated chart. Only characteristic
zero is used for this level.

Use $H=H^1_{\et}(A_{\bar K},\Q_p)$, the dual of $V_pA$,
and put
\[
 D=D_{\rm pst}(H),\qquad \mathcal E=\End_{\ph,N,G_K}(D),
 \qquad U=H^1_{\rm dR}(A/K),\qquad F=\mathrm{Fil}^1 U .
\]
Endomorphisms of $D$ are linear over $\Q_p^{\rm nr}$. They
act on $U$ by descent after extension to $\bar K$. The
polarization on $H$, with values in $\Q_p(-1)$, gives an
adjoint involution $\dagger$ on $\mathcal E$. It induces the
ordinary symplectic adjoint on $U$ with its Tate line.
Write
\begin{align}
  G&=\{a\in\mathcal E^\times:a^\dagger a=1\}, \nonumber\\
  s(A)&=\rk_{\Q_p}\left(
     \{X\in\mathcal E:X^\dagger=-X\}
      \longrightarrow\Hom_K(F,U/F),\
            X\longmapsto (X|_F\bmod F)\right).
       \label{defect}
\end{align}
Here $G$ is viewed as an algebraic group over $\Q_p$.

\begin{proposition}[Equality of germs]\label{germs}
For arbitrary reduction, conditions \textup{(P)} and
\textup{(Z)} define the same germ at $A$. In period coordinates
it is the germ of $G(\Q_p)F$. It is a $\Q_p$-analytic
submanifold of dimension $s(A)$ inside a space of dimension
$d\,g(g+1)/2$.
\end{proposition}
\begin{proof}
On a small disc, Theorem~\ref{disc} gives the simultaneous
comparison away from $p$, including the Weil pairings, which
are morphisms of local systems. The unfiltered $D$ with
pairing is fixed there. By \cite[Prop.\ 3.5]{BS} the filtration
is given by a map to the Lagrangian Grassmannian of $U$
using horizontal de Rham coordinates. This is a local analytic
isomorphism. Indeed, differentiating the horizontal
trivialization gives the Kodaira--Spencer map. At a principally
polarized abelian variety with full level it identifies the
tangent space with $\mathrm{Sym}^2(F^\vee)$ after fixing the
Tate coordinate \cite[\S2.1.1]{And}. Use the analytic inverse
function theorem, and regard this chart over $\Q_p$ by
restriction of scalars. By full faithfulness of the filtered
comparison \cite[Thm.\ 2.9]{BS}, condition (P) is membership
in $\mathcal E^\times F$.

Here is why on a smaller disc a rational isomorphism suffices
even for the integral pairing at $p$. Fix a basis of the Tate
lattice at $A$. For any prescribed $m$ the paired modules modulo
$p^m$ are identified throughout a sufficiently small disc.
Lift each basis to the nearby lattice. In these bases the
action matrices are congruent to the original ones modulo
$p^m$ \emph{for all} elements of $G_K$. So are the matrices
of the alternating pairings, using one Tate generator.

For a nearby point $B$ consider the linear equations on $P$
\[
                P\rho_A(\gamma)=\rho_B(\gamma)P
                         \qquad(\gamma\in G_K).
\]
At $B=A$ select finitely many independent scalar rows spanning
all rows, and a nonsingular minor on those rows. This minor
remains nonsingular once $m$ is large. At any $B$ satisfying
(P) the rank of the full system equals the original rank,
by composition with an isomorphism. Hence just the selected
rows suffice. Set the free entries equal to those of the
identity and solve for the pivot entries. By continuity of
the inverse of the minor, the solution is arbitrarily close
to the identity for sufficiently large $m$, uniformly on
these points. This includes the case of rank zero.

In particular $P$ is integral invertible, and its adjoint
between the two pairings satisfies $P^\dagger P$ arbitrarily
close to $1$. The operator
\[
                       P(P^\dagger P)^{-1/2}
\]
is integral, equivariant and preserves the pairing. To see
convergence even at $p=2$, arrange $P^\dagger P-1$ divisible
by $p^3$ and use the coefficients
$(-1)^j\binom{2j}{j}/4^j$. The product $P^\dagger P$ commutes
with Galois since both pairings have the same multiplier.
This proves (Z).

Conversely (Z) at $p$ implies membership in $G(\Q_p)F$ by
the comparison of pairings. Such membership implies (P).
This proves all the germ equalities. The algebraic orbit
on the restriction of scalars of the Grassmannian is smooth
and locally closed in characteristic zero. The orbit map
is a submersion onto it, so the orbit on $\Q_p$-points
contains a neighbourhood of $F$ in that smooth subvariety.
Its tangent dimension is \eqref{defect}.
\end{proof}

If $s(A)>0$ this gives uncountably many points in every
neighbourhood. One geometric isogeny class gives at most
countably many geometric moduli points. Indeed the finite
subgroups of the geometric torsion are countable, the
polarizations on each quotient form a subset of a finitely
generated Hom group and the level choices are finite.
A $K$-point of the fine chart is determined by its geometric
point. This proves the claimed supply of non-isogenous varieties
whenever the dimension is positive.

\subsection{Which endomorphisms lift?}\label{s:lifting}

For the next argument allow potential good reduction. Choose
a finite Galois extension $M/K$ over which $A$ has good
reduction, let $\Gamma=\Gal(M/K)$ and write $A_0$ for the
special fibre over $k_M$. Use the natural semilinear descent
action on this fibre, from uniqueness of the abelian scheme
model. For potential good $B$ with good reduction over $M$ put
\[
        L(A,B)=\big(\Hom_{k_M}(A_0,B_0)\otimes\Q\big)^\Gamma .
\]
This notation uses the indicated common $M$. For good
reduction over $K$ take $M=K$.

\begin{lemma}\label{lifts}
There is a natural injection
\begin{equation}\label{injectlocal}
 \Hom_{G_K}(V_pA,V_pB)\ \hookrightarrow\
                         L(A,B)\otimes_{\Q}\Q_p .
\end{equation}
Its intersection with $L(A,B)$ is precisely the reduction of
$\Hom_K(A,B)\otimes\Q$. Also $L(A,B)\otimes\Q_p$ identifies,
contravariantly, with the space of unfiltered maps
$D_B\to D_A$ commuting with $\ph,G_K$. In particular
$L(A,A)\otimes\Q_p$ and $\mathcal E$ are opposite algebras.
\end{lemma}
\begin{proof}
Over $M$, Tate's full faithfulness for $p$-divisible groups
\cite[Thm.\ 4]{TateDiv} extends an integral Tate module map to
the $p$-divisible groups over $\mathcal O_M$. On reduction, the
finite-field Tate theorem at $p$ \cite[I, Thm.\ 6 and III, Thm.\ 1(a)]{WM} identifies
the Hom group of the special $p$-divisible groups with
$\Hom_{k_M}(A_0,B_0)\otimes\Z_p$. These statements are equivariant
for the descent actions.

We explain the intersection assertion, as an arbitrary
$\Q_p$-linear combination of special homomorphisms need not
come from a rational homomorphism. Clear denominators to get
a map of $p$-divisible groups over $\mathcal O_M$ and a special
abelian-variety map inducing its reduction. Serre--Tate
\cite[Thm.\ 1.2.1]{ST} lifts the matching pair uniquely over
each $\mathcal O_M/\mathfrak m_M^n$. The compatible maps
algebraize by formal GAGA, applied to the projective models.
They respect the group laws by uniqueness. The lift descends
on the generic fibre by the same uniqueness. In particular a
map reducing to zero gives a lift of the zero homomorphism.
It is zero by rigidity of abelian-scheme homomorphisms, giving
injectivity. Conversely every homomorphism over $K$ gives a
matching pair. The argument after clearing denominators is
legitimate since the Hom groups of $p$-divisible groups are
torsion free.

For the last assertion compute $D_{\rm cris}$ over $M$ by
$H^1_{\rm cris}$ of the special fibre, with its descent action,
using good reduction. The finite-field Hom calculation gives
the stated comparison by contravariant Dieudonn\'e theory.
Equivalently, on the coefficient field of degree $[k_M:\F_p]$
the space commuting with $\ph$ becomes that commuting with
linear Frobenius by cyclic descent as in Lemma~\ref{coord}.
The dimension is the sum of products of multiplicities at
common eigenvalues, by semisimplicity. It equals the rational
Hom rank by \cite[I, Thm.\ 6 and II, Thm.\ 1]{WM}. The
crystalline map from that space of algebraic homomorphisms is
injective after scalar extension, by the nondegenerate pairing
with reverse homomorphisms given by the trace of composition
and its usual cohomological realization. Take $\Gamma$-invariants.
In this argument we need equality of dimensions and the
unfiltered description. We do not assume that a general
unfiltered map preserves the Hodge filtration.
\end{proof}

\begin{lemma}\label{allpreserve}
Suppose $A$ has potentially good reduction. If every element of
$\mathcal E$ preserves $F$, every $B$ satisfying \textup{(P)}
is $K$-isogenous to $A$ and the Hom assertion of
Theorem~\ref{isogeny} holds. Moreover every element of $L(A,A)$
lifts up to isogeny. Conversely if all of $L(A,A)$ lifts then
$\mathcal E$ preserves $F$.
\end{lemma}
\begin{proof}
Over $M$, $B$ has good reduction by the crystalline criterion
\cite{CI}. A filtered isomorphism supplied by (P) identifies the
space of unfiltered maps with $\mathcal E$. All such maps now
respect the filtrations. Thus by full faithfulness the two
sides of \eqref{injectlocal} have the same dimension. The
intersection assertion lifts every element of $L(A,B)$
rationally. Consequently $\Hom_K(A,B)\otimes\Q_p$ fills the
left side as well. The determinant on this space is nonzero
at an isomorphism, so also at some rational point by density.
Clearing denominators gives an isogeny, since its Tate module
map is rationally invertible. This reasoning also applies to
$A=B$.

For the converse, reduction of $\End_K^0 A$ surjects onto
$L(A,A)$. After tensoring with $\Q_p$ this factors through
\eqref{injectlocal}, so $\dim_{\Q_p}\End_{G_K}(V_pA)=
\dim_{\Q_p}\mathcal E$. Full faithfulness identifies the
former dimension with the dimension of the subalgebra
preserving $F$. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{isogeny}]
Take $M=K$. After extending coefficients to an algebraically
closed field and choosing an embedding of the unramified
coefficient field, $\mathcal E$ acts as the full centralizer
of the semisimple linear Frobenius $\Phi=\ph^f$. This follows
by the cyclic descent just used. Its involution is the symplectic
adjoint and $\Phi$ has multiplier $q$. The centralizer is the
product of the full matrix algebras of the eigenspaces.
This proves the equivalence of (3) and (4) by
Lemma~\ref{allpreserve}, since the subspaces invariant under
the full product are exactly sums of whole eigenspaces.

We show that this algebra is generated by its skew elements
and the identity. Opposite eigenspaces for $\alpha$ and
$q/\alpha$ are in perfect duality. On a distinct pair, skew
elements include $(X,-X^t)$ for every matrix $X$, supported
on that pair alone. Squaring $(1,-1)$ gives the identity of
the pair and taking half-sums separates the two projections.
Thus both matrix algebras are generated. A self-paired
eigenspace is symplectic. The rank-one operators
$v\langle v,-\rangle$ on it are skew. Products of two give
multiples of $v\langle w,-\rangle$ with nonzero multiplier
when $\langle v,w\rangle\ne0$. Such pairs span all rank-one
operators by linearity in $w$ for fixed nonzero $v$. This
generates the full block. Generation descends by faithful
extension of scalars.

It follows that $s(A)=0$ exactly when the entire algebra
preserves $F$. In that case Lemma~\ref{allpreserve} gives (1),
and (1) implies (2). In the other case Proposition~\ref{germs}
and the countability argument following it contradict (2).
This proves all assertions.
\end{proof}

In particular a repeated Frobenius eigenvalue requires attention.
Having a Frobenius-stable Hodge subspace would allow an arbitrary
subspace of its eigenspace. Condition (4) permits only the entire
eigenspace or zero.

\subsection{Which local data occur over number fields?}\label{s:arithmeticlifts}

Call a point of the chart \emph{arithmetically matched} if
there is a principally polarized abelian variety over a number
field embedded densely in $K$ whose base change satisfies
\textup{(Z)} with that point. This is a question about the
entire integral Galois action with the pairings, including at
the residue prime. It does not require the varieties to be
isomorphic. We measure Hausdorff dimension for the maximum
metric on local coordinates, using $|p|=p^{-1}$ on $K$.
Thus $K$ has dimension $d$.

\begin{theorem}\label{matchdimension}
On a sufficiently small period chart let
\[
  n=g(g+1)/2,\qquad
  s_{\rm max}=\max_{F'}\dim(G\cdot F'),
\]
where the maximum is on the restriction of scalars of the
Lagrangian Grassmannian and the unfiltered data are held fixed.
In every nonempty open subset of the chart the arithmetically
matched points are dense and have Hausdorff dimension exactly
$s_{\rm max}$. If $s_{\rm max}<dn$ they have measure zero.
At every point with $s(A)=dn$ there is an arithmetic match
arbitrarily close to that point.
\end{theorem}
\begin{proof}
The chart with level structure can be defined over a number
field dense in $K$. Here are details accounting for the twist
of the level structure. Put $K_{\rm alg}=K\cap\overline\Q$
in a fixed algebraic closure. A finite Galois extension $M/K$
splitting the paired level structure is generated over $K$ by
algebraic numbers, by Krasner's lemma and density as in
Theorem~\ref{onemodel}. Its Galois group acts faithfully on
$M\cap\overline\Q$ with fixed field $K_{\rm alg}$. Hence the
level scheme and its pairing descend to $K_{\rm alg}$ by
Galois descent, then to a number field by finite presentation.
Include a dense number subfield. Smoothness and \'etale
coordinates give a dense set of algebraic points in the chart
by the same inverse function argument as before.

The unfiltered modules are identified isometrically by
horizontal transport. This fixes $G$ on the disc. The locus of
maximum rank in \eqref{defect} is Zariski open and dense, by
the minor test on the geometrically integral restriction of
scalars. It meets every analytic open subset by smooth local
coordinates. Take an algebraic point in this locus inside the
given open set. Its germ of matches by Proposition~\ref{germs}
has dimension $s_{\rm max}$ and consists entirely of
arithmetically matched points. This proves the lower bound,
as well as the last assertion whenever the orbit is open.

For the other direction there are countably many number-field
objects with embeddings in $K$. For any one of them the local
points matching it belong to one orbit on the period chart,
by comparison of the polarized filtered modules. Each orbit
has dimension at most $s_{\rm max}$. A smooth analytic manifold
of dimension $a$ over $\Q_p$ has Hausdorff dimension $a$ in
such coordinates. Indeed on a countable cover by small balls
it is a graph with bounded derivatives and is bi-Lipschitz
to balls in $\Q_p^a$ by projection. The latter dimension
follows by counting residue balls and using Haar measure.
The assertion follows by countable stability of Hausdorff
dimension. Lower-dimensional analytic submanifolds have
zero ambient Haar measure by the same calculation.
\end{proof}

\begin{corollary}[Two opposite cases]\label{scalarregular}
Suppose $A$ has good reduction.
\begin{enumerate}
\item If $\Phi$ has distinct eigenvalues, then
$s_{\rm max}=g$. For $g\ge2$ or $d\ge2$ the matched set has
measure zero.
\item If $\Phi$ is scalar, $d$ is even. When $d=2$ every
such $A$ admits an arbitrarily close arithmetic match.
When $d\ge4$ we have $s_{\rm max}=g(2g+1)<dn$.
\end{enumerate}
\end{corollary}
\begin{proof}
Over an algebraic closure, after separate choices of symplectic
coordinates, the action is the diagonal action on $d$ copies
of the Lagrangian Grassmannian. Indeed, on the $K_0$-space
of crystalline cohomology, powers of Frobenius identify the
actions at different embeddings of $K_0$ by symplectic
similitudes. Each embedding of
$K$ over the same embedding of $K_0$ uses that same action.

For distinct eigenvalues none can be self-paired, since its
eigenspace would be symplectic of dimension one. In a split
symplectic basis $G$ is the $g$-dimensional diagonal torus.
The graph of the identity between complementary coordinate
Lagrangians has finite stabilizer, since each diagonal parameter
squares to one. This proves the first assertion.

If $\Phi$ is scalar, its eigenvalue is $\pm\sqrt q$, rational
by the trace. Hence $f$ is even and $G$ becomes the full
symplectic group after splitting. For $d=2$ the field $K$
is unramified quadratic. The two Lagrangians for the period
point, identified on one factor, are $F$ and $\ph F$, since
$\ph^2$ is scalar. If $F\cap\ph F$ were nonzero it would be
$\ph$-stable of Hodge number equal to its dimension and
Newton number half its dimension. This contradicts weak
admissibility. Complementary pairs form an open orbit, so
Theorem~\ref{matchdimension} applies at the point itself.

For $d\ge4$ choose a complementary pair first, then the
graphs of the identity and of a diagonal matrix with distinct
entries. The stabilizer of the pair is a general linear group.
The first graph cuts it down to the orthogonal group and the
second to a finite group of diagonal signs. Thus the maximum
dimension is $\dim\operatorname{Sp}_{2g}=g(2g+1)$, strictly
less than $dn$.
\end{proof}

For example, take a supersingular elliptic curve over $\F_p$
with $p>3$ and trace zero, and take its $g$-fold product
over $\F_{p^2}$ with the product polarization. The linear
Frobenius is $-p$ by the degree-two characteristic polynomial.
Every principally polarized good lift over the unramified
quadratic field therefore admits an arithmetic match at
\emph{all} primes. This is a statement about every lift, not
just the product lifts.

\subsection{Elliptic curves over arbitrary finite extensions}\label{s:elllocal}

\begin{corollary}\label{ellisog}
Let $E/K$ be an elliptic curve with any reduction. Set
$e_0=\dim_{\Q_p}\mathcal E$ and
$e_1=\dim_{\Q_p}\End_{G_K}(V_p E)$. Then
\[
                        s(E)=e_0-e_1 .
\]
An elliptic curve satisfying \textup{(P)} with $E$ must be
$K$-isogenous to $E$ if and only if $s(E)=0$. The same
criterion holds for the assertion with \textup{(Z)}. For
$s(E)=0$ an arithmetic match exists exactly when $j(E)$ is
algebraic over $\Q$. In particular every elliptic curve over
$\Q_p$ with good reduction admits an arithmetic match.
\end{corollary}
\begin{proof}
In dimension two the symplectic adjoint is
$X^\dagger=\tr(X)1-X$. The trace lies in $\Q_p$ by descent.
Thus the unfiltered algebra is the sum of its skew subspace and
the scalars. Full faithfulness identifies the subalgebra
preserving the line with the opposite of the filtered
endomorphism algebra. This gives the dimension formula.
Proposition~\ref{germs} and Lemma~\ref{allpreserve} give the
two isogeny criteria in the potentially good case.

In the potentially multiplicative case $N$ has rank one,
and over a semistable extension the linear Frobenius has
two distinct eigenvalues linked by $N$. Commuting with
both operators forces a scalar, so $s(E)=0$. A curve satisfying
(P) has the same quadratic splitting character, obtained on
the cyclotomic subline of the twisted Tate representation.
After removing this character the Kummer classes of the two
Tate parameters are proportional in
$H^1(K,\Q_p(1))$. Their nonzero valuations force the ratio to
be rational. After clearing denominators the corresponding
powers differ by a root of unity, since the kernel of
$K^\times\to H^1(K,\Q_p(1))$ is torsion by the local
multiplicative group decomposition. Raising once more gives
equal positive powers. The Tate uniformizations therefore
supply an isogeny over $K$, and twisting back preserves it.
This is the classical isogeny argument, as in
\cite[Rem.\ 2.10 and Prop.\ 5.6]{Vol}.

For $s(E)=0$ an arithmetic match forces $j(E)$ algebraic
by isogeny. Indeed finite subgroups of a curve defined over
$\overline\Q$ are defined over $\overline\Q$. Conversely if
$j(E)$ is algebraic then $E$ itself is defined, up to
$K$-isomorphism, over a number subfield of $K$. Write it in
short form with coefficients $a,b$. If $ab\ne0$, then
$a^3/b^2$ is algebraic. Choose $t\in K^{\times 2}$ with
$t b/a$ algebraic by density and openness of the squares.
The isomorphic short form with coefficients $t^2a,t^3b$
has algebraic coefficients. When a coefficient vanishes use
openness of fourth or sixth powers. One can include a dense
number subfield.

Finally over $\Q_p$ with good reduction, $\Phi$ has distinct
eigenvalues since its trace is integral and $4p$ is not a
square. Therefore $e_0=2$. If $s(E)=1$ use the open orbit of
Theorem~\ref{matchdimension}. If $s(E)=0$, all the rational
special endomorphisms lift. In particular $E$ has complex
multiplication, so its $j$-invariant is algebraic by the
theorem of complex multiplication \cite[Ch.\ II]{SilAdv}.
\end{proof}

More explicitly, on an elliptic chart with potentially good
reduction there are three possibilities for $\mathcal E$.
It is a scalar algebra, a quadratic \'etale algebra or a
quaternion division algebra. Indeed by Lemma~\ref{lifts} it
comes from taking the fixed algebra in the special
endomorphisms. Before taking invariants the rational algebra
over $\Q$ is either an imaginary quadratic field or the
quaternion algebra ramified at $p$ and infinity, by the
finite-field endomorphism theorem \cite{HT,WM}. Any proper
nonscalar subalgebra of the latter is quadratic, by the
division property and the dimension formula for vector
spaces over a division algebra.

The maximum dimensions of the matched set are respectively
$0,1,\min(d,3)$. For the quadratic case the split action on
the projective line is by a one-dimensional torus modulo
scalars. In the quaternion case $G$ becomes $\mathrm{SL}_2$
and the action is diagonal on $d$ copies of the projective
line after splitting. Three distinct points have finite common
stabilizer. To see the diagonal description with descent, the
action of $\mathcal E$ on $U$ is faithful after extension
to $K$, since the descent comparison recovers the action on
$D$ after extension to $\bar K$. The split two-dimensional
matrix representation is unique up to basis. The quadratic
action likewise has both characters with multiplicity one.
For good reduction and $d=2$ this recovers in particular the
contrast between distinct and scalar Frobenius.
The primes $2$ and $3$ require no change in these statements.

The density statement concerns the collection of arithmetic
matches, which can run through different number fields.
It does not assert that a specified non-open orbit meets the
algebraic points. In the scalar-endomorphism case the isogeny
criterion identifies the matched points individually.

\subsection{One rational curve at several places}\label{s:localglobal}

\begin{corollary}\label{qmany}
Let $S$ be a finite set of rational primes. For every $p\in S$
fix an elliptic curve $E_p/\Q_p$ of arbitrary reduction.
Exactly one of the following alternatives holds.
\begin{enumerate}
\item All $s(E_p)$ are positive. There are infinitely many
pairwise geometrically non-isogenous non-CM elliptic curves
over $\Q$ satisfying \textup{(Z)} with $E_p$ over $\Q_p$ for
every $p\in S$. One may impose arbitrary neighbourhoods of
the given Weierstrass equations.
\item Some $s(E_p)$ is zero. Even with only \textup{(P)} at
the specified primes, the set of rational curves realizing
these conditions is empty or lies in one geometric isogeny class.
\end{enumerate}
The first case includes any list of non-CM curves with good
reduction.
\end{corollary}
\begin{proof}
In dimension one over $\Q_p$, positive $s$ gives an open germ
by Proposition~\ref{germs}. This yields open sets of coefficients
of smooth short Weierstrass equations. Indeed, the level marking
at the centre extends to a local analytic section of a finite
\'etale scheme of symplectic identifications, even for $p=3$.
The resulting map of coefficient neighbourhoods to the fine
moduli chart is continuous. General equations can likewise
be used, as the change to short form is continuous.

At each step choose a fresh prime $r>3$ outside $S$ where all
curves chosen so far have good reduction. Impose also an open
condition $v_r(j)<0$, possible for example on a Tate curve.
Weak approximation of the coefficients over $\Q$ gives the
next curve. Its $j$ is not integral, so it has no complex
multiplication. Potential good reduction is preserved by
geometric isogeny, by the inertia criterion after finite
extension. This separates the new curve from all previous ones.
For the other case apply Corollary~\ref{ellisog} at one rigid
place. An isogeny between rational curves over $\overline{\Q}_p$
gives one over $\overline{\Q}$ by algebraicity of the finite
kernel and of the $j$-invariant of the quotient. Finally, good
reduction with $s=0$ forces complex multiplication over $\Q_p$
by the proof of that corollary.
\end{proof}

All representations here are restricted to the specified
local Galois groups. No isomorphism as representations of
$\Gal(\overline{\Q}/\Q)$ is asserted.

\subsection{An explicit calculation in a residue disc}\label{s:gmlocal}

For a fixed special fibre we can avoid period coordinates on
the generic fibre. The following is an application of classical
deformation theory. Its precision concerns the \emph{equation
of the curve}, whereas \secname{s:cost} concerns the precision
of a \emph{given representation}.

\begin{proposition}\label{resdisc}
Let $p$ be odd. Fix an elliptic curve $C/\F_p$ and consider
good elliptic lifts to $\Z_p$ with special fibre identified
with $C$. Isomorphisms in \textup{(Z)} need not induce the
chosen identification.
\begin{enumerate}
\item If $C$ is supersingular then every two such lifts
satisfy \textup{(Z)} with one another.
\item If $C$ is ordinary there is a deformation coordinate
$z\in p\Z_p$ in which two lifts satisfy \textup{(Z)} with one
another precisely if both coordinates are zero, or both are
nonzero and their ratio belongs to $(\Z_p^\times)^2$.
Thus for $z\ne0$, its valuation and the square class of its
first nonzero digit suffice. Among congruences of marked
lifts, level $1+v_p(z)$ is sufficient and sharp. At $z=0$
no finite level suffices.
\end{enumerate}
\end{proposition}
\begin{proof}
Away from $p$ the claim follows from smooth proper base change
and the pairing on the common special fibre. At $p$ put
$H=C[p^\infty]$. Use Grothendieck--Messing theory
\cite{GM} with the canonical divided powers on $p\Z_p$,
topologically nilpotent since $p>2$. In the covariant
convention let $M$ be the free rank-two crystal evaluated
on $\Z_p\to\F_p$. A deformation is given by lifting the
kernel line of $M/pM\to\operatorname{Lie} H$. A map of the
special groups lifts precisely when it takes the corresponding
lifted line into the other, and the lift is unique. One can
work successively modulo $p^m$ and pass to the limit.
Serre--Tate theory \cite{ST} identifies these deformations
with those of the marked elliptic curve. They algebraize since
the zero section supplies a compatible relatively ample divisor.
Congruence of lifted lines modulo $p^m$ is therefore precisely
isomorphism of the marked deformations over $\Z/p^m$.

An isomorphism at $p$ in (Z) extends by \cite[Thm.\ 4]{TateDiv}
to a polarized isomorphism of the $p$-divisible groups, hence
reduces to a polarized automorphism of $H$. Conversely a
polarized automorphism of $H$ matching the lines lifts with
its inverse, and respects the polarizations by uniqueness
applied to the maps to the dual. Write $\pi$ for the
$p$-Frobenius of $C$, also acting on $H$ and $M$, and
$t=p+1-\#C(\F_p)$. Then
\[
    \pi^2-t\pi+p=0,\qquad \pi^\dagger=t-\pi .
\]
On $M$ its determinant is $p$. For example, the characteristic
polynomial is the usual one by the finite-field Dieudonn\'e
description. The differential of $\pi$ vanishes, so the
special kernel line is the image of $\pi$ modulo $p$.

Suppose $p\mid t$. Modulo $p$, $\pi$ is nonzero nilpotent
of rank one. Take $u$ such that $u,\pi u$ form a basis.
Every lifted line has the form $\langle\pi u+p y u\rangle$
with $y\in\Z_p$. For $x=y/(1+ty)$,
\[
           (1-x\pi)\pi u=(1-tx)\pi u+pxu.
\]
This generates the required line. The multiplier of $1-x\pi$
on $H$ is $1-tx+p x^2$, which has a square root in $\Z_p^\times$
since it is $1$ modulo $p$. Dividing by that root preserves
the line and the polarization. Composition proves (1).

Suppose $p\nmid t$. The two roots of the characteristic
polynomial are integral and distinct modulo $p$. Choose
eigenvectors $u_1,u_2$ forming an integral basis, with $u_1$
in the unit eigenspace. The lifted lines are
$\langle u_1+zu_2\rangle$, $z\in p\Z_p$. Every endomorphism
of $H$ over $\F_p$ commutes with $\pi$. The centralizer on
$M$ consists of the diagonal operators and all are realized
by $\Z_p[\pi]$, by the two integral spectral projectors.
The action is faithful by Dieudonn\'e theory. The adjoint
interchanges the projectors, so the polarized automorphisms
are exactly $\operatorname{diag}(a,a^{-1})$ for $a\in\Z_p^\times$.
They send $z$ to $a^{-2}z$, which proves the criterion.

For $b=v_p(z)<\infty$ the congruence modulo $p^{b+1}$
determines the valuation and leading unit modulo $p$, hence
the square class by Hensel's lemma. Multiplication by a
nonsquare unit leaves the congruence modulo $p^b$ unchanged
and changes the class. The zero line parameter can be
approximated to any finite precision by nonzero ones.
\end{proof}

\ifdim\dimexpr\pagegoal-\pagetotal\relax<10\baselineskip\newpage\fi
\begin{example}\label{explicitfamily}
Take any finite set $S$ of primes $p\equiv3\bmod 4$, and
put $M=\prod_{p\in S}p$. For every integer $b$ divisible by $M$,
\[
            E_b:\ y^2=x^3-x+b,\qquad
            j(E_b)=\frac{6912}{4-27b^2},
\]
satisfies \textup{(Z)} with $E_0$ at every place in $S$.
Indeed the special fibre there is nonsingular and of trace
zero, by pairing $x$ with $-x$ in the quadratic character
sum. Apply Proposition~\ref{resdisc}. In particular $E_0$ and
$E_7$ have paired isomorphic integral Tate modules at all
coefficient primes upon restriction to $\Gal(\overline{\Q}_7/\Q_7)$.
Yet $j(E_7)=-6912/1319$ is not integral, whereas $j(E_0)=1728$.

For an infinite list take $b_1=M$ and
\[
          b_{n+1}=M\prod_{i=1}^{n}(27b_i^2-4).
\]
Each $b_i$ is odd. The positive integers $27b_i^2-4>1$ are
prime to $6$ and pairwise coprime, since a prime of one
divides every subsequent $b_j$. At any prime of one denominator
that curve fails potential good reduction while all the others
have potential good reduction. Hence the curves are pairwise
geometrically non-isogenous. None is geometrically isogenous
to $E_0$. This example needs neither the period map nor a
conditional arithmetic comparison.
\end{example}

\paragraph{Provenance and assistance.}
This manuscript develops earlier working drafts \cite{Notes,Snapshot}.
OpenAI models used through ChatGPT, Codex and the OpenAI API
provided substantial assistance in devising arguments, drafting the
text, checking calculations, searching the literature and testing
proposed proofs. Anthropic's Claude also assisted with the
literature review and criticism of an earlier draft.
Computational examples in the project archive
illustrate particular steps and failure cases. This manuscript
presents written proofs. No formal verification of its general
theorems is claimed. The arithmetic preprints are external
inputs, as specified above.

\clearpage
\phantomsection

\end{document}